\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1in,top=1in,bottom=1in,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!38!black,citecolor=blue!38!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Duality, Cardinality and the Logarithmic Boundary},pdfauthor={Fengyou Sun},pdfsubject={Duality, Cardinality and the Logarithmic Boundary}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\en}{\mathcal E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\mathfrak c}
\newcommand{\oD}{\overline D}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\av}{avg}
\DeclareMathOperator{\esssup}{ess\,sup}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Orb}{Orb}
\allowdisplaybreaks[1]
\title[Duality, cardinality and the logarithmic boundary]{Beyond the Halo Conjecture: Duality, Cardinality and the Logarithmic Boundary}
\author{Fengyou Sun}
\date{}
\subjclass[2020]{Primary 42B25. Secondary 28A15, 46E30}
\keywords{Halo conjecture, differentiation bases, convex duality, cardinality, logarithmic growth, dimensional lifting}
\begin{document}
\raggedbottom
\begin{abstract}
For a homothety-invariant Busemann--Feller density basis in Euclidean space, either the maximal operator has weak type $(1,1)$ or the halo grows at least as fast as $t\log t$. We characterize the attainable doubling halo orders with nondecreasing ratio to $t$. At every admissible superlinear order in this class we construct a basis that fails to differentiate the class defined by its halo. In particular, among the orders $t(1+\log t)^\beta$ with $\beta>0$, precisely those with $\beta\ge1$ occur. For translation-invariant bases with finite halo we express the largest local differentiation error by finite mixtures of averages. For each target of two-sided power growth with lower exponent greater than one we construct a full-support product law on sequences of dyadic interval unions. A conull set of sequences shares a dense $G_\delta$ set of divergent inputs in the corresponding nonnegative Orlicz cone, simultaneously for all infinite subsequences. We also count the distinct halos and analytical equivalence classes of each sign, determine the growth of critical products, and construct negative bases whose proper linear images differentiate locally integrable functions.
\end{abstract}
\maketitle

\section{The question and the main results}

How much can a region collect from a function whose level sets are all small?
For an indicator, only one level matters. For a general function, many levels can contribute to the same average. This distinction underlies de Guzm\'an's Halo Conjecture \cite{guzman,hagelstein}.

Let $\B$ be a family of bounded nonempty open sets in $\R^d$ with arbitrarily small members through every point. Throughout, $d\ge1$, $\N=\{1,2,\ldots\}$, $|\cdot|$ denotes Lebesgue measure on sets and $\diam$ uses Euclidean distance. We write $A\lesssim B$ for $A\le CB$ with a constant independent of the variables in the estimate, and $A\asymp B$ for two such bounds in opposite directions. All logarithms without a base are natural, and $\log^+t=\max(0,\log t)$ for $t>0$, with $\log^+0=0$. We use the Busemann--Feller convention that every point of $R\in\B$ may use its average. Write
\[
 \av_R f=\frac1{|R|}\int_R f,\qquad
 M_\B f(x)=\sup_{x\in R\in\B}\av_R|f|,\qquad
 \oD_\B f(x)=\lim_{\rho\downarrow0}
 \sup_{\substack{x\in R\in\B\\\diam R<\rho}}\av_R f .
\]
The upper derivative is used for locally integrable real inputs. The lower derivative is obtained by negating the upper derivative of $-f$. Strict maximal superlevel sets, also with a strict diameter cutoff, are open unions of the eligible regions. Their measures are suprema over finite subunions by second countability. Differentiation means convergence of the shrinking averages to $f(x)$ almost everywhere. A density basis differentiates all indicators. For any family as above, define its global halo by
\[
 \Phi_\B(t)=\sup_{0<|E|<\infty}
 \frac{|\{M_\B\ind_E>1/t\}|}{|E|}\quad(t>1),\qquad
 \Phi_\B(t)=t\quad(0\le t\le1).
\]
For later use, $\Phi_\B(t)/t$ is nondecreasing on $t>1$. Indeed for $1<t_0\le t$ and a finite list active on $E$ at $1/t_0$, retain the fraction $t_0/t$ of $E$ in each atom of the partition of the union by list membership. Here activity means that every listed average of $\ind_E$ is strictly above $1/t_0$. Every listed average after thinning remains strictly above $1/t$. The new input has measure at most $(t_0/t)|E|$, so finite exhaustion gives the assertion.

We call $\{f:\int\Phi_\B(|f|)<\infty\}$ the \emph{native class}. A density basis is
\emph{positive} if it differentiates this class and \emph{negative} otherwise.
The conjecture asserts positivity under invariance by all translations and positive dilations. We call this joint property \emph{invariance} and write $\Orb(G)$ for the full orbit of $G$ under these maps.

\subsection*{The logarithmic boundary}
We ask how slowly the halo of an invariant density basis can grow once it ceases to be comparable to $t$. In every finite dimension the answer is the same. For $\beta>0$,
\[
 \Phi_\B(t)\asymp t(1+\log t)^\beta \quad(t>1)
 \quad\text{is attainable if and only if}\quad \beta\ge1 .
\]
Each attainable order in this scale occurs for a negative basis. More generally, let $A$ be finite, with $A(t)=t$ on $[0,1]$, $A(t)/t$ nondecreasing for $t>0$ and $A(2t)\lesssim A(t)$. The attainable orders $\Phi_\B\asymp A$ are precisely those satisfying one of
\[
 A(t)\asymp t,\qquad A(t)\gtrsim t(1+\log t)\quad(t\ge1).
\]
In the first case every such basis differentiates $L^1$. In the second we can arrange infinite upper derivative throughout the unit cube for a compactly supported nonnegative function in the native class. The construction is in Section~\ref{logline}. The lower bound in Theorem~\ref{eugap} requires no doubling assumption.

\subsection*{Duality and simultaneous divergence}
Goel \cite{goel} reports counterexamples with power halos in dimensions one and two. His use of parameter blocks and a tree of nearby maps motivates our geometric argument. We prove the estimates used here directly, with a finite measure on the parameter plane and a stopped quadratic estimate. The finite mixture criterion of \cite{structure} is the starting point for our duality argument. That work also treats dimensional lifting at a power endpoint and analytic inner approximation. Here the examples in all dimensions use the estimates proved below. We give an exact local formula, including for bases without dilation invariance.

To state the existence theorem, set $\Gamma(t)=t$ on $[0,1]$, and assume that $\Gamma$ is continuous and
\begin{equation}\label{growth}
 \lambda^P\le\Gamma(\lambda t)/\Gamma(t)\le\lambda^Q
 \qquad(t,\lambda\ge1),\qquad 1<P\le Q<\infty .
\end{equation}
On $K=[-1,5]$ use the nonnegative cone $X_\Gamma$ of the Orlicz space with Young function
$\Lambda(t)=\int_0^t\Gamma(s)\,ds/s$, in the Luxemburg norm.
Indeed $\Gamma(s)/s$ is nondecreasing and $\Gamma/Q\le\Lambda\le\Gamma$ by integration of the growth bounds, using lower exponent one below the normalization point. The upper bound in \eqref{growth} extends to all $t>0$, since $\Gamma(s)/s^Q$ is nonincreasing on either side of one and continuous there. In particular $\Lambda(\lambda t)\le\lambda^Q\Gamma(t)$ for $\lambda\ge1$. Thus $X_\Gamma$ is complete, its elements have finite $\Gamma$-integral, convergence in norm implies convergence in $L^1$, and $\int_K\Gamma(|h_j|)\to0$ implies $\|h_j\|_\Lambda\to0$.

\begin{theorem}[Simultaneous disproof]\label{main}
Let $\D$ be the countable discrete set of nonempty finite unions of open intervals in $(0,1)$ with dyadic endpoints, allowing endpoints zero and one. For each $\Gamma$ satisfying \eqref{growth} there exist a full-support product probability on $\D^\N$, a conull Borel set $\Omega_0$ stable under finite changes, and a dense $G_\delta$ set $\mathcal R\subset X_\Gamma$ with the following property.

For every $G=(G_m)\in\Omega_0$ and every infinite $S\subseteq\N$,
\[
 \B_S(G)=\bigcup_{m\in S}\Orb(G_m)
 \quad\text{is a density basis with}\quad
 \Phi_{\B_S(G)}(t)\asymp_{G,P,Q}\Gamma(t)\quad(t>1).
\]
For every $f\in\mathcal R$, extended by zero, we have simultaneously
\begin{equation}\label{div}
 \int_{\R}\Phi_{\B_S(G)}(f)<\infty,\qquad
 \oD_{\B_S(G)} f(x)=\infty\quad\text{for every }x\in[0,1].
\end{equation}
One can also choose a sequence for which the halo constants depend only on $P,Q$.
\end{theorem}

In particular $\Gamma(t)=t^p(1+\log t)^\beta$ above one satisfies \eqref{growth} with $P=p>1$, $Q=p+\beta$ for every $\beta\ge0$. For $\beta=0$ the cone is $L^p_+(K)$ with an equivalent norm. For $\beta>0$ the halo is inequivalent to every power, already in dimension one.

The order of the quantifiers in Theorem~\ref{main} matters. We obtain one set of inputs before choosing the sequence or the infinite subsequence. The proof averages a short interval of dilations while keeping the observation point fixed. This gives continuous tests uniform over arbitrarily deep prototypes. In the power case, Proposition~\ref{quant} quantifies the distinction between weak and strong $L^q$ norms of mixtures, where $q=p/(p-1)$. One norm stays bounded while the other grows like $m^{1/q}$ on selected lists of depth $m$. The geometric part of the proof controls all affine copies, including copies whose dilation factors nearly coincide.

\subsection*{Organization of the proofs}
Section~\ref{dual} uses finite minimax to identify the local error. Sections~\ref{application}--\ref{moments} prove Theorem~\ref{main}. Theorem~\ref{line} supplies a concrete one-dimensional input and also treats negative logarithmic exponents multiplying a power. Section~\ref{selection} studies limits and restrictions of families.

Theorem~\ref{card} counts the analytical classes, distinguished by the extrema of signed averages at every point and diameter cutoff. Among invariant density bases of finite unions of open boxes, each sign has $\cc=2^{\aleph_0}$ distinct halos and as many analytical classes, with $2^\cc$ representations per class. Even a fixed order \eqref{growth} admits $\cc$ distinct exact negative halos. Sections~\ref{transfers}--\ref{projections} treat dimensional lifting, descent, critical products, intermediate growth and the effect of projecting the regions. Theorem~\ref{sharp} identifies the sharp rearrangement threshold for the specified examples.

At the logarithmic boundary in Theorem~\ref{endpoint}, the choice of mixture varies with the indicator threshold. Corollary~\ref{loglift} gives dimensional lifting and Corollary~\ref{generalF} prescribes the wider class of orders described above. Section~\ref{sharpboundary} proves the sharp logarithmic lower bound on the line by reducing simultaneous concentration estimates to one indicator test at level $1/64$ on a shortest sublist of scales. Section~\ref{euclidean} extends the gap to arbitrary finite dimensions. Theorem~\ref{asymptotic} gives asymptotic equivalents strictly above the boundary.

The appendices examine the geometric hypotheses in simpler settings. A finite incidence example illustrates the separation of norms in Proposition~\ref{quant}. Prescribed finite lists of dilations allow a quadratic halo, and Theorem~\ref{width} determines how far those lists can be thickened in this construction. The last appendix treats affine permutations over finite fields.

\section{Duality at the native halo}\label{dual}

Write $\Phi=\Phi_\B$ and assume $\Phi(t)<\infty$ at each finite argument.
Testing a single region on subsets of relative measure tending down to $1/t$ shows $\Phi(t)\ge t$. Finiteness implies density. Indeed, approximate a bounded measurable set in measure by a finite union of boxes. Off their boundaries and the symmetric difference, an error above $\eps$ requires a maximal average of the difference indicator above $\eps$. The halo bounds this exceptional measure by a constant times the approximation error. Localize to remove boundedness. Uniform simple approximation now gives differentiation of bounded functions. Conversely, an invariant density basis has finite halo at each finite argument. If $\Phi(t)=\infty$ at some $t>1$, finite subunions give indicator tests above $1/t$ at arbitrarily small relative cost in measure. Restrict each input to its active union and contract each list, together with this input, into the unit cube at diameter below $1/j$. The translation argument in the proof of Theorem~\ref{gap} below then gives indicators of summable measures totaling less than $1/2$ whose outputs cover almost every point of the cube eventually. The union of their input sets contradicts density.

For a nonempty finite list $\F=(R_i)$ put
\[
 U=\bigcup_i R_i,\quad d\nu=\ind_U\,dx/|U|,\quad
 g_i=\frac{|U|}{|R_i|}\ind_{R_i},\qquad g_\pi=\sum_i\pi_i g_i ,
\]
where $\pi$ ranges over probability vectors. Thus $\int h g_i\,d\nu=\av_{R_i}h$.
Set $\Psi(v)=\sup_{t\ge0}(vt-\Phi(t))$ and, for $a>0$, define
\begin{equation}\label{energy}
 e_\F(a)=\min_\pi\frac1a\int\Psi(ag_\pi)\,d\nu,\qquad
 \en(a,\rho)=\sup_{\F:\,\max_i\diam R_i<\rho}e_\F(a),\qquad
 \en(a)=\en(a,\infty).
\end{equation}
The minimum exists by lower semicontinuity. The energies increase weakly with $a$ since $\Psi$ is convex with $\Psi(0)=0$. We allow infinite values.

\begin{lemma}[Exact finite duality]\label{finite}
Without convexity or continuity of $\Phi$,
\begin{equation}\label{identity}
 e_\F(a)=\sup_{h\ge0\ {\rm simple\ on}\ U}
 \left(\min_i\av_{R_i}h-\frac1a\int\Phi(h)\,d\nu\right).
\end{equation}
In particular, if $0<b<e_\F(a)$, there is such an $h$ with minimum average $b$ and $\int\Phi(h)\,d\nu<ab$.
\end{lemma}
\begin{proof}
The upper bound on the supremum is Fenchel's inequality. On the finite partition by membership in the $R_i$, ignoring null atoms throughout, the integral on the left before minimization is a supremum of affine payoffs in $\pi$, one for each choice of a height on each atom. For $b<e_\F(a)$ the open sets where these payoffs exceed $b$ cover the simplex. Take a finite subcover. There is a lottery over these choices whose expected payoff exceeds $b$ against each $i$. To see this, let $K$ be the convex hull of their vectors of payoffs against the pure indices. The maximum of the finitely many affine payoffs has minimum strictly above $b$ on the compact simplex. Choose $b'$ strictly between $b$ and this minimum. If $K$ missed the closed orthant $H=\{z:z_i\ge b'\}$, take nearest points $y\in K$, $z\in H$. Then $v=z-y$ is nonzero with $v_i=(b'-y_i)_+$, and $v\cdot(x-y)\le0$ for all $x\in K$ by varying $y$ along segments. Normalizing $v$ to have sum one would give a probability vector against which every payoff is below $b'$, a contradiction. A point in $K\cap H$ gives the lottery.

Split every atom in the lottery proportions and assign the corresponding heights. By nonatomicity this realizes all the expected averages and the expected cost exactly, proving \eqref{identity}. If $m$ is the resulting minimum average and $b>0$, retain a fraction $b/m$ of each height in each atom and put zero elsewhere. The new cost is less than $(b/m)a(m-b)<ab$.
\end{proof}

Call a translation-invariant basis \emph{recurrent} if each finite list can be contracted by a common arbitrarily small positive factor into the basis. Invariance implies recurrence. In the next result the cost uses the global halo at every diameter cutoff.

\begin{theorem}[Local error and the gap at one]\label{gap}
Let $\B$ be translation invariant with finite halo at every finite argument. For $Q_0=(0,1)^d$,
\begin{equation}\label{error}
 L_\B:=\inf_{a,\rho>0}\en(a,\rho)=
 \max_{\substack{f\ge0\ {\rm compactly\ supported}\\ \int\Phi(f)<\infty}}
 \esssup_{x\in Q_0}\big(\oD_\B f(x)-f(x)\big).
\end{equation}
The basis is positive exactly when $L_\B=0$. For a doubling halo, $L_\B$ is zero or infinity. In the latter case one function has infinite upper derivative almost everywhere on $Q_0$.

Under recurrence, positivity is equivalent to $\en(a)<1$ at some $a>0$. In this case $\Phi$ is doubling, $\en(a)\to0$ as $a\downarrow0$, and
\begin{equation}\label{weak}
 |\{M_\B f>\lambda\}|\le C\int_{\R^d}\Phi(|f|/\lambda)\qquad(\lambda>0).
\end{equation}
Otherwise $\en(a)\ge1$ for every $a>0$, and $\en(a)=\infty$ at every argument if $\Phi$ is doubling.
\end{theorem}
\begin{proof}
If $\en(a,\rho)<c<\theta$, pairing with a minimizing mixture on any list of regions of diameter below $\rho$ with averages of $h\ge0$ above $\theta$ gives
\begin{equation}\label{pair}
 a(\theta-c)|U|\le\int_U\Phi(h).
\end{equation}
Open superlevel sets can be exhausted in measure by finite subunions. Apply \eqref{pair} to $h=f\ind_{\{f>M\}}$. For $\theta>L_\B$ choose the indicated $a,\rho,c$. The exceptional measure tends to zero as $M\to\infty$. The bounded truncations differentiate, so the upper error is at most $\theta$ almost everywhere and the lower derivative is at least $f$. This proves the upper bound, even without compact support. For finite $L_\B$ take a countable sequence of $\theta$ decreasing to $L_\B$. When $L_\B=0$ split signed or complex inputs into their nonnegative parts.

For the reverse bound let $0<b_j\uparrow L_\B$ strictly, including the case $L_\B=\infty$. The zero case is immediate. For any $\eps_j>0$ choose $a_j>0$ with $a_jb_j<\eps_j$. Since $\en(a_j,1/(j+1))\ge L_\B>b_j$, some list of diameter bound $1/(j+1)$ has $e_\F(a_j)>b_j$. Lemma~\ref{finite} gives a simple input with minimum average $b_j$ and normalized cost below $\eps_j$. Assign each region to one half-open unit lattice cube meeting it. Their group unions lie in the respective triple cubes and have multiplicity at most $3^d$ almost everywhere. Thus the sum of the costs over group unions is at most $3^d\eps_j|U|$ and their volumes sum to at least $|U|$. Some group has cost per unit volume at most $3^d\eps_j$. Translate its cube to $[0,1)^d$ and restrict the input to its union $V\subset[-1,2]^d$. Write $u=|V|$. Erase values at most $1/j$. The averages lose at most $1/j$, and the nonzero set has measure at most $j3^d\eps_j u$.

Take $\lceil4^d(j+2)/u\rceil$ independent translations uniform on $[-2,2]^d$. Each point in $Q_0$ is hit by a given translate of $V$ with probability $u/4^d$. The expected missed measure is at most $(1-u/4^d)^{\lceil4^d(j+2)/u\rceil}\le e^{-j-2}$. Some choice therefore misses measure at most $2e^{-j-2}$. The maximum of the translated inputs has cost $O_d((j+2)\eps_j)$ and nonzero set of measure $O_d(j(j+2)\eps_j)$. Choose $\eps_j$ so these costs are summable and the latter measures sum to less than $1/2$. The supremum $f$ of the maxima is supported in $[-3,4]^d$. Since $\Phi\ge{\rm id}$, the terms are summable almost everywhere and their positive supremum is attained there. Hence $\int\Phi(f)<\infty$ even for discontinuous $\Phi$, after a null modification. Almost every point of $Q_0$ is covered eventually, so $\oD_\B f\ge L_\B$ there, while $f=0$ on at least half the cube. This proves \eqref{error} and attainment.

Recurrence preserves every normalized incidence partition at arbitrarily small scales, giving $\en(a,\rho)=\en(a)$. If $\en(a)<c<1$, use \eqref{pair} with $\theta=1$ to obtain \eqref{weak}. With $c<\theta<1$ fixed, testing $t\ind_E$ gives
$\Phi(t/\theta)\le\Phi(t)/[a(\theta-c)]$ for $t>1$. Iterate to a factor at least two. For $1/2<t\le1$ use $\Phi(2t)/\Phi(t)\le2\Phi(2)$, and below this range the quotient is two. This gives doubling at all positive arguments. For any doubling constant $D>2$, substitution of $t/2$ in the conjugate yields
\[
 \Psi(2v/D)\le D^{-1}\Psi(v),\qquad
 \en(2a/D,\rho)\le\tfrac12\en(a,\rho).
\]
Iteration proves the limit and all zero-or-infinity assertions. Conversely $L_\B=0$ under recurrence gives a global value below one.
\end{proof}

\subsection{Indicators and simultaneous averages}
For a finite convex doubling gauge $A$ with $A(t)=t$ up to one and $A(t)\ge t$, put
$H(s)=1/A^{-1}(1/s)$ for $0<s\le1$ and $K_\pi(s)=\sup_{\nu(E)\le s}\int_Eg_\pi\,d\nu$.
For a fixed list consider
\[
 R_A=\sup_s\min_\pi\frac{K_\pi(s)}{H(s)},\qquad
 W_A=\min_\pi\sup_s\frac{K_\pi(s)}{H(s)},\qquad
 D_A=\min_\pi\sup_{\substack{h\ge0\\\int A(h)\,d\nu\le1}}\int h g_\pi\,d\nu .
\]
Then $R_A\le W_A\le D_A$, by the order of optimization and normalized indicators. Here and below the Luxemburg norm is $\|h\|_{A,\nu}=\inf\{u>0:\int A(|h|/u)\,d\nu\le1\}$. More precisely,
\begin{equation}\label{minimax}
 \min_\pi K_\pi(s)=\max_{\nu(E)\le s}\min_i\av_{R_i}\ind_E,\qquad
 D_A^{-1}=\min_{\substack{h\ge0\\\min_i\av_{R_i}h\ge1}}\|h\|_{A,\nu}.
\end{equation}
For the first identity use fractional indicators constant on the incidence atoms and realize each fraction by a subset. For the second, Jensen reduces the modular ball to a compact convex set of atom values. In either problem the vectors of listed averages form a compact convex set. Apply the orthant argument of Lemma~\ref{finite} to this set for every strict lower target, then use compactness to attain the limiting target. This interchanges maximum and minimum. In the second identity rescale by the Luxemburg norm, observing that the constant one is feasible and has all averages one.

Uniform boundedness of $R_A$ is equivalent to $\Phi_\B\lesssim A$. Indeed, if $\Phi_\B\le CA$, $C\ge1$, and $u>0$ is the common minimum for an indicator with $\nu(E)\le s$, then $1\le Cs A(t)$ for every $t>1/u$, taking $E\subset U$. Passing to $1/u$ by continuity of $A$ gives $u\le H(\min(Cs,1))\le C H(s)$ by convexity of $A$. Conversely, if $R_A\le C$ and every listed average is above $1/t$, take $s=\nu(E\cap U)$. Then $1/t<C H(s)$, so $1/s\le A(Ct)$. Finite exhaustion and doubling give the assertion. When $\Phi_\B\asymp A$ and the basis is recurrent, positivity is equivalent to uniform boundedness of $D_A$. Indeed, on failure Theorem~\ref{gap} gives $\en(a)\ge1$ for every $a>0$. A list with $e_\F(a)>3/4$ and Lemma~\ref{finite} give a simple input with minimum average $3/4$ and cost below $3a/4$. Conversely in the positive case choose $a$ with $\en(a)<1/4$. Then \eqref{pair} with $c=1/4$ and $\theta=1/2$ forces every test with averages strictly above $1/2$ to cost at least $a/4$. To pass to \eqref{minimax}, note that for each fixed $\eta\in(0,1)$ doubling gives $A(t/\eta)\le C_\eta A(t)$, while $A(\eta t)\le\eta A(t)$ by convexity. Thus small normalized costs and small Luxemburg norms imply one another uniformly over lists. A fixed rescaling changes the average threshold from $3/4$ to one, and the minimizing inputs in \eqref{minimax} may be taken simple on the atoms.

For example, $D_A\lesssim_A W_A$ if $\int_0^1 A^*(cH(s)/s)\,ds<\infty$ for some $c>0$, where $A^*$ is the convex conjugate. Indeed the decreasing rearrangement of a minimizing density for $W_A$ satisfies $g_\pi^*(s)\le W_A H(s)/s$. Apply rearrangement and Young's inequality. The same comparison holds for $A(t)\asymp t\ell(t)$ with $\ell(t)=(1+\log^+ t)^\beta$, $\beta>0$, or $\ell(t)=\log(e+t)/\log\log(e^e+t)$. Here $H(s)/s\asymp\ell(1/s)$ by substitution into the inverse. In $\int_0^1 h^*(s)\ell(1/s)\,ds$, the part with $h^*\le s^{-1/2}$ is bounded absolutely for fixed $\ell$. On the rest $\ell(1/s)\lesssim\ell(h^*(s))$, so the modular controls the integral.

\subsection{The power case}
For $1<p<\infty$, $q=p/(p-1)$, use $A(t)=t^p$ also below one in the definitions of $W_A,D_A$ and write $W,D$. Then $H(s)=s^{1/p}$, $W$ minimizes a weak $L^q$ norm, and
\begin{equation}\label{cost}
 D=\min_\pi\|g_\pi\|_{L^q(\nu)},\qquad
 \min_{\substack{h\ge0\\\min_i\av_{R_i} h\ge1}}\int h^p\,d\nu=D^{-p}.
\end{equation}
For any invariant basis, $\sup_\F D<\infty$ is equivalent to differentiation of every $L^p$ function. A uniform bound gives weak type $(p,p)$ by \eqref{cost}, then differentiation by continuous approximation. Conversely suppose $D$ is unbounded. Choose a list with $D$ as large as desired and contract it into $Q_0$ with diameters below $1/j$, preserving $D$. Writing $u$ for its new union volume, take $O_d((j+1)/u)$ translations uniform in $[-1,1]^d$ to miss less than $2^{-j}$ of $Q_0$, as in the proof above. The maximum of the translated minimizers multiplied by $2j$ has $p$th power integral $O_d((j+1)(2j)^pD^{-p})$. Adding it proves density in $L^p_+([-1,2]^d)$ of the condition that averages above $j$ at diameters below $1/j$ cover more than $1-2^{-j}$ of $Q_0$. The condition is open by finite exhaustion. Baire's theorem and summability give residual divergence almost everywhere on $Q_0$.

\begin{remark}[Purely abstract duality and nonconstructive disproof]\label{pure}
Theorem~\ref{gap} separates the criterion for failure from the existence of a basis meeting it. For a recurrent basis with a known finite halo, duality identifies failure with $\en(a)\ge1$ for every $a>0$. In the doubling case the energy must then be infinite at every positive argument. This criterion takes the family of admissible averages and the cost defined by its own halo as data.

A purely abstract duality disproof of the Euclidean conjecture would also have to establish the existence of an admissible invariant family with that energy gap. For example, a separation argument in a space of such families would have to guarantee density and control of the halo after closing under all homotheties. Arbitrary finite incidence patterns need not supply either property. Appendix~\ref{deterministic} illustrates the finite gap, and Theorem~\ref{width} shows how closing a family under dilations can destroy density.

Our nonconstructive disproof uses probability to obtain the simultaneous geometric estimates, and Baire category to obtain a common set of divergent inputs. Even when Hahn--Banach supplies the inputs, the estimates for the averaging regions remain a separate part of the proof. The logical distinction concerns how existence of the basis is proved. The availability of an explicit witness in Theorem~\ref{line} is independent of it.
\end{remark}

\section{From affine moments to simultaneous divergence}\label{application}

From now through Section~\ref{moments} we work on the line. Fix $b=3/2$. The widths of the intervals used in the construction are determined by
\begin{equation}\label{design}
 \Gamma(v_a)/v_a=b^a,\qquad w_a=1/\Gamma(v_a)=b^{-a}/v_a
 \qquad(a=0,1,\ldots).
\end{equation}
We require $v_a\in[1,\infty)$, so $v_0=w_0=1$. On this domain the quotient in \eqref{design} increases strictly from one to infinity. By \eqref{growth},
\[
 b^{1/(Q-1)}\le v_{a+1}/v_a\le b^{1/(P-1)},\qquad
 \xi:=b^{-P/(P-1)}\le w_{a+1}/w_a<b^{-1}.
\]
Choose dyadic numbers $t_a$ with $t_0=1$ and $0.99w_a\le t_a\le1.01w_a$. For $0\le a<m$ set
$I_{m,a}=(t_{a+1},t_a)$ and put $I_{m,m}=(0,t_m)$. All these intervals have lengths comparable to $w_a$. The last interval is left intact. For $\Gamma(t)=t^p(1+\log t)^\beta$ above one with $\beta\ge0$, $\log v_a\asymp a$ for $a\ge1$, and \eqref{design} gives $w_a\asymp b^{-pa/(p-1)}(1+a)^{\beta/(p-1)}$. Thus the widths alone produce the logarithmic factor.

\begin{theorem}[Simultaneous affine moments]\label{input}
For any integer $n>P/(P-1)$ there are nonempty finite sets $\G_m\subset\D$ such that every choice $G_m\in\G_m$ has the following properties. Each $G_m$ is contained in the union of its intervals $I_{m,a}$, meets $(3/4,1)$ and satisfies
\begin{equation}\label{mass}
 |G_m|\asymp b^{-m},\qquad
 |G_m\cap I_{m,a}|/|G_m|\asymp 1/v_a\qquad(0\le a\le m).
\end{equation}
Write $T(y)=u_T+L_Ty$, $L_T>0$, and $h^T=h\circ T^{-1}$. For any finite list of copies $TG_{m_T}$ with union $U$ there exist weights $\omega_T\ge0$, $\sum_T\omega_T L_T=|U|$, independent of $a$, such that for
\[
 f_{m,a}=b^{m-a}\ind_{G_m\cap I_{m,a}},\qquad
 H_a=\sum_{T:\,m_T\ge a}\omega_T f_{m_T,a}^{T}
\]
one has simultaneously
\begin{equation}\label{norms}
 \|H_a\|_1\lesssim w_a|U|,\qquad
 \|H_a\|_n\lesssim(w_a|U|)^{1/n}\qquad(a\ge0).
\end{equation}
The constants depend only on $P,Q,n$. The map index includes the prototype index.
\end{theorem}

We first derive the disproof. Sections~\ref{random} and \ref{moments} prove the geometric theorem independently. Take $n=\lfloor P/(P-1)\rfloor+1$.

\subsection{One mixture for all indicators}
For a list from any choice of the $\G_m$, put $H=\sum_a b^a H_a$ and $Z=\int H$. Then $Z\asymp |U|$ by \eqref{mass} and the weight normalization. The density $H/Z$ with respect to length is a probability mixture of the normalized indicators. Explicitly
\[
 \pi_T=\omega_T L_T b^{m_T}|G_{m_T}|/Z,\qquad g_\pi=|U|H/Z\quad\text{relative to }\nu .
\] For $0<e=|E|/|U|<1$, choose $k$ with $w_{k+1}<e\le w_k$. By \eqref{norms},
\begin{equation}\label{weakmix}
 \frac1Z\int_E H\lesssim
 e^{1-1/n}\sum_{a=0}^k b^a w_a^{1/n}
       +\sum_{a>k}v_a^{-1}
 \lesssim b^k w_k+v_k^{-1}\asymp v_k^{-1}.
\end{equation}
Indeed successive ratios in the first sum are at least $b^{1-P/(n(P-1))}>1$. If every listed average of $\ind_E$ exceeds $1/t$, then $v_k\lesssim t$ and
$|U|/|E|<1/w_{k+1}\lesssim\Gamma(t)$. For $e\ge1$ this is immediate. Finite exhaustion gives the upper halo bound.

Conversely fix $z_m\in G_m\cap(3/4,1)$. For $m>a$ each $sG_m$, $1/2<s<1$, has relative mass at least $c/v_a$ in $(0,2w_a)$, and $sz_m$ sweeps length at least $3/8$. For large $t$ take the largest $a$ with $v_a\le ct/2$. Then $v_a\asymp t$, giving the lower bound $\gtrsim1/w_a\asymp\Gamma(t)$. Use $\Phi(t)\ge t$ for bounded $t$. Both arguments work on every infinite subsequence.

\subsection{A single event of probability one}\label{event}
Independently at coordinate $m$, sample uniformly from $\G_m$ with probability $1-2^{-m}$ and from any fixed full-support law on $\D$ otherwise. Every nonempty finite cylinder has positive probability. By summability,
\[
 \Omega_0=\{G:G_m\in\G_m\ \text{for all sufficiently large }m\}
\]
is Borel, conull and unchanged by finite modifications. Each exceptional shape adds at most $2t\,\diam(G_m)/|G_m|$ to the upper bound, by the uncentered interval maximal inequality. The lower bound only needs arbitrarily large good coordinates. This proves the halo and density assertions of Theorem~\ref{main}.

The law is deliberately nonstationary. Independent identically distributed sampling with full support would almost surely include all the shapes
$(0,2^{-k})\cup(1-2^{-k},1)$. Testing on $(0,2^{-k})$ and varying the scale from $1/2$ to one gives infinite halo at $3$.

\subsection{A common set of divergent functions}\label{common}
The individual averaging kernels need not have bounded norms as $m\to\infty$. We regularize them while keeping the point of observation in every region.

Take $N$ large enough that $2w_N<1/4$, $m\ge2N$, $G_m\in\G_m$ and $x\in[1,2]$. For $z=z_m$ as above and $\delta_N=\xi w_{2N}/16$, set
\[
 T_s(y)=x+s(y-z),\qquad x/z\le s\le x/z+\delta_N .
\]
Here $1\le s\le3$, $T_s(z)=x$, and for $N\le a<2N$,
\[
 T_s(I_{m,a})\subset J_a=[\xi w_a/2,6w_a].
\]
Indeed $-\delta_N\le x-sz\le0$ and $t_{a+1}\ge0.99\xi w_a$.
Define a positive functional on nonnegative inputs by
\begin{equation}\label{smooth}
 \langle h,k\rangle=
 \frac1{\delta_N |G_m|}\int_{x/z}^{x/z+\delta_N}
 \int_{G_m\cap\bigcup_{a=N}^{2N-1} I_{m,a}} h(T_s y)\,dy\,ds .
\end{equation}
It is bounded above by $\sup_s\av_{T_sG_m}h$. For fixed $y$ in the inner integral, $|y-z|>1/2$. Changing variables in $s$ gives a density $0\le k\le2/\delta_N$ supported on $\bigcup J_a$, independently of $m,x,G_m$. More precisely, the Jacobian factor is $|y-z|^{-1}$ and the mass in the inner integral before normalization is at most $|G_m|$. The upper bound on the density is uniform for fixed $N$.
Let $\mathcal K_N$ be the family of all such densities. Every member has mass at least $c/v_a$ on $J_a$ for $N\le a<2N$.

For $A\ge1$ take $N\ge A$ large with $Av_N/N\ge1$. Put
\[
 h_{A,N}=\max_{N\le a<2N}\frac{A v_a}{N}\ind_{J_a}.
\]
The original bands in \eqref{smooth} are disjoint even when their images lie in overlapping windows. Thus
\begin{equation}\label{small}
 \inf_{k\in\mathcal K_N}\langle h_{A,N},k\rangle\ge cA,\qquad
 \int\Gamma(h_{A,N})\le6\sum_{a=N}^{2N-1}w_a\Gamma(Av_a/N)
 \le6A^P N^{1-P}.
\end{equation}
The last bound uses \eqref{growth} with factor $N/A$ and $w_a\Gamma(v_a)=1$.

For an integer $j\ge1$, partition $[0,1]$ into closed cells $[u,u+d_j]$ with disjoint interiors and $d_j=1/(4j)$. Write $P_u(y)=u-d_j+d_j y$. Require
\begin{equation}\label{open}
 \min_u\inf_{k\in\mathcal K_N}\langle f\circ P_u,k\rangle>j .
\end{equation}
For fixed $j,N$ this is relatively open in $X_\Gamma$ since the infimum is Lipschitz in $L^1$ with constant $2/(d_j\delta_N)$. Its union over all sufficiently large $N\ge j$ is dense. Fix $cA>j$ and add $\max_u h_{A,N}\circ P_u^{-1}$ to any member of the cone. The perturbation is supported in $K$, and its modular is at most $6A^P N^{1-P}$ by \eqref{small} and $\sum_u d_j=1$. It tends to zero in norm.

Only the integers $j,N$ enter the countable unions and intersections. Intersect these open dense unions over $j$. Baire's theorem gives a dense $G_\delta$ set $\mathcal R$. For each $f\in\mathcal R$ and $j$, the same $N$ works for all good $m\ge2N$. At a point $x'\in[u,u+d_j]$ take $x=P_u^{-1}x'\in[1,2]$. By \eqref{open} and \eqref{smooth} some $P_uT_sG_m$ contains $x'$, has diameter at most $3d_j<1/j$ and has average above $j$. Every infinite $S$ in every $G\in\Omega_0$ supplies such an $m$. The upper halo bound and $f\in X_\Gamma$ give the finite native integral. This proves \eqref{div} and completes the deduction of Theorem~\ref{main}.

\begin{remark}[Separation in the power case]
For $\Gamma(t)=t^p$ above one put $q=p/(p-1)$. Then $v_a=b^{(q-1)a}$ and $w_a=b^{-qa}$. Every $k$ in the closed convex hull of $\mathcal K_N$ in $L^q$ has
$\int_{J_a} k^q\gtrsim w_a^{1-q}v_a^{-q}=1$ on each of the $N$ windows. They have bounded overlap, so the distance from zero is $\gtrsim N^{1/q}$. Hahn--Banach separation from a ball of half this radius gives a nonnegative unit $L^p$ function pairing with every kernel to at least $cN^{1/q}$, taking absolute values if necessary. Rescaling gives the small perturbations above without choosing their heights.
\end{remark}

\subsection{Quantitative separation}
\begin{proposition}\label{quant}
For the power target take $P=Q=p$ and $q=p/(p-1)$. For every choice $G_m\in\G_m$, $W$ is uniformly bounded on finite lists from $\bigcup_m\Orb(G_m)$, independently of the choice. For each good $G_m$ a finite list $\F_m$ of its dilates with factors in $[1,3]$ covers $[1,2]$ and satisfies
\[
 D(\F_m)^q\asymp_p m,\qquad
 \min_{\min_{R\in\F_m}\av_R h\ge1,\ h\ge0}\int h^p\asymp_p m^{1-p}.
\]
In a basis with $\Phi(t)\asymp t^p$ above one, a nonnegative simple input with listed averages above $1/2$ and $\int\Phi(h)\,d\nu\le\eps$, $0<\eps\le1$, needs at least $c\eps^{-1/(p-1)}$ positive heights. This order is attained in every infinite subsequence of such a choice.
\end{proposition}
\begin{proof}
In \eqref{weakmix}, $1/v_k\asymp e^{1/p}$, proving the assertion for $W$. Use compactness to select a finite subcover from $(x/z_m)G_m$, $1\le x\le2$. The same window estimate as above for $0\le a<m$ gives the lower bound on $D^q$ since $1\le|U|\le3$. The weak mixture has normalized density at most $Cb^m$ by \eqref{mass}, and distribution at height $t$ bounded by $\min(1,Ct^{-q})$. Integrating the distribution up to $Cb^m$ gives $D^q\lesssim m$. Apply \eqref{cost}.

If $h=\sum_{\ell=1}^L t_\ell\ind_{E_\ell}$ with disjoint levels in $U$, then $\sum_\ell t_\ell M_\B\ind_{E_\ell}>1/2$ throughout $U$. The upper halo bound gives
\[
 \int_U M_\B\ind_{E_\ell}\,d\nu\le
 \int_0^1\min\{1,Cu^{-p}\nu(E_\ell)\}\,du
 \lesssim \nu(E_\ell)^{1/p}.
\]
Using also $\Phi(t)\gtrsim t^p$ at all heights,
\[
 \tfrac12\lesssim\sum_\ell t_\ell\nu(E_\ell)^{1/p}
 \le L^{1-1/p}\Big(\int h^p\,d\nu\Big)^{1/p}\lesssim L^{1-1/p}\eps^{1/p}.
\]
Conversely take $h_{A,N}$ on the covering list with $m\ge2N$ and $A$ a fixed large constant. Each listed average is at least $cA$ by the band calculation, and its normalized native cost is $O(N^{1-p})$ by \eqref{small}. Choose $N$ of order $\eps^{-1/(p-1)}$ for small $\eps$, increasing the fixed constant for bounded $\eps$ if necessary. This maximum takes at most $N$ positive values.
\end{proof}

\subsection{A counterexample on the line with an explicit input}
\begin{theorem}[One-dimensional non-power examples]\label{line}
For $p>1$ and $\beta\in\R$ there is an invariant Busemann--Feller density basis of finite unions of open intervals with
\[
 \Phi(t)\asymp t^p(1+\log t)^\beta\quad(t>1).
\]
One compactly supported $f\ge0$ has finite native integral and
$\int f^p(1+\log^+ f)^\beta<\infty$, yet $\oD f(x)=\infty$ at every $x\in[0,1]$ for every infinite subsequence of the chosen prototypes. For $\beta\ne0$ this halo is inequivalent to every power.
\end{theorem}
\begin{proof}
For $\beta\ge0$ use the stated gauge above one. For $\beta<0$ use
$t^p(1+c\log t)^\beta$ with $0<c<(p-1)/|\beta|$. This is comparable to the stated gauge, and its logarithmic slope $p+c\beta/(1+c\log t)$ lies in $[p+c\beta,p]$. Thus \eqref{growth} applies in both cases. Take one $G_m\in\G_m$ for each $m$.

Here is a direct witness for every gauge in \eqref{growth}. Choose $a_0$ so $6w_{a_0}<1$, $v_a/a\ge1$ and $v_a/a$ increases for $a\ge a_0$. Define
\begin{equation}\label{harmonic}
 g(y)=\sup_{a\ge a_0}\frac{v_a}{a}\ind_{(0,6w_a)}(y),\qquad
 f(y)=\sup_{j\ge1}2^{-j}\max_u g\big(P_u^{-1}(y)\big),
\end{equation}
using the cells and maps for $j$ in Section~\ref{common}. Since $w_a\Gamma(v_a)=1$,
$\int\Gamma(g)\le6\sum_{a\ge a_0}a^{-P}<\infty$.
The inequality $\Gamma(\theta t)\le\theta\Gamma(t)$ for $0\le\theta\le1$ and $\sum_u d_j=1$ yield $\int\Gamma(f)\le\int\Gamma(g)$. The support lies in $K$. Redefine infinite values on a null set if necessary.

For $x\in[1,2]$ use $s=x/z_m$. The disjoint bands $s(G_m\cap I_{m,a})$, $a_0\le a<m$, lie in their respective windows in \eqref{harmonic}. Consequently
$\av_{sG_m}g\gtrsim\sum_{a=a_0}^{m-1}1/a$ uniformly in $x$. For each $j$ choose $m$ from the given subsequence so large that this lower bound times $2^{-j}$ exceeds $j$. Transport by $P_u$ as before. The diameter is below $1/j$. The claim about the modular follows also at small heights since $f^p\le f$ there.
\end{proof}

\begin{remark}[Two concrete choices]\label{specific}
For $p=2,\ \beta=1$ the order is $t^2(1+\log t)$ and moment order three suffices. In \eqref{harmonic} use
\[
 v_a(1+\log v_a)=(3/2)^a,\qquad
 w_a=\frac{(2/3)^a}{v_a}\asymp(1+a)(2/3)^{2a}.
\]
The logarithm comes entirely from the interval widths. A second example has no limiting power index. For $0<2\delta<p-1$ set
$\Gamma(t)=t^{p+\delta\sin(\log(1+\log t))}$ above one. Its logarithmic slope lies between $p-2\delta$ and $p+2\delta$. The lower and upper limits of $\log\Phi(t)/\log t$ are $p-\delta$ and $p+\delta$.
\end{remark}

\begin{remark}[Lorentz sharpness for powers]
For $\beta=0$ the same $f$ lies in every $L^{p,r}$ with $1<r\le\infty$. Indeed $w_a^{1/p}v_a=1$, and on successive intervals $(6w_{a+1},6w_a)$ the decreasing rearrangement $g^*$ has $s^{1/p}g^*(s)\lesssim1/a$. Integrate its $r$th power against $ds/s$. Each tiled maximum in \eqref{harmonic} has distribution bounded by that of $g$, so $f^*(s)\le\sup_{j\ge1}2^{-j}g^*(2^{-j}s)$ by the union bound. Summing the resulting norms costs $\sum_j2^{-j(1-1/p)}$. The indicator bound gives $\int_U M_\B\ind_E\lesssim |U|^{1-1/p}|E|^{1/p}$ for finite $U$. Layer cake gives the weak estimate on $L^{p,1}$, and truncation gives differentiation there.
\end{remark}

\section{Choosing the prototypes}\label{random}

We prove Theorem~\ref{input}. Two estimates are needed. A stopped integral controls a union of copies whose parameters may be arbitrarily close. A product estimate removes the randomness one grid at a time when the active parameters are separated. Both estimates will hold for every choice from the finite sets $\G_m$.

\subsection{Paired retention}
For each $m$ fix a dyadic grid of mesh $\rho_{m,0}<w_m/1000$ containing all band endpoints. When starting a new coordinate, refine the final grid of the preceding coordinate as well. These meshes are fixed without using the bit outcomes. At steps $(m,j)$ in lexicographic order, $1\le j\le m$, refine to a much smaller dyadic mesh $\rho_{m,j}$ with an even number of children in each parent. Pair consecutive children within every parent. Choose their two bits uniformly from
\[
 (1,1),\quad(1,0),\quad(0,1)
\]
independently across pairs and steps, even in previously deleted cells. Denote the resulting bit function by $X_{m,j}$ on $(0,1)$ and extend by zero. In $I_{m,a}$ retain the interiors of cells surviving the first $d_a=m-a$ steps. For $d_a=0$ retain the entire band. This defines $G_m$ and gives, almost everywhere,
\[
 f_{m,a}=\ind_{I_{m,a}}\prod_{j=1}^{d_a} bX_{m,j}.
\]
A pair always has a survivor, and the covariance matrix of its bits has least eigenvalue $1/9$. We use both properties.

At a step write $\rho=\rho_{m,j}$ and $\sigma=\rho_{m,j-1}$. We impose three requirements. Conditional on earlier decisions, the failure probability of each tends to zero as $\rho\downarrow0$ with earlier meshes fixed. We use the bounded differences estimate
$\Prob(|Y-\E Y|>u)\le2\exp(-2u^2/\sum c_i^2)$ for independent choices with sensitivities $c_i$. Indeed the successive conditional expectation increments have conditional ranges of lengths at most $c_i$. The bounded-variable exponential moment estimate for a centered variable of range length $c$ is $\exp(t^2c^2/8)$, by convexity or by bounding the second derivative of its log moment by $c^2/4$. Iterate and optimize in $t$.

\subsection{Balance}
Require the fraction of raw ones in every parent, including previously deleted parents, to lie in $b^{-1}(1\pm2^{-j-4})$. There are finitely many parents and arbitrarily many independent pairs per parent. Bounded differences gives the assertion. Multiplying the successive proportions, for any surviving cell $J$ of depth $k\le d_a$ in the band we get
\begin{equation}\label{balance}
 \int_J f_{m,a}\asymp b^k|J|,\qquad
 \int f_{m,a}\asymp w_a.
\end{equation}
The band itself is allowed at depth zero. Hence $b^m|G_m|\asymp\sum_{a\le m}b^a w_a\asymp1$, which gives \eqref{mass}. The first band contains $(3/4,1)$ and meets the surviving set there.

\subsection{The stopped integral}\label{stop}
Suppress $m$ and put
\[
 \tau=\Big(\sum_{i=0}^m b^i\Big)^{-1},\quad M=\lceil1/\tau\rceil,\quad
 0<\lambda_m\le\tau/(40Mm),\quad \kappa=1/64,\quad A_0=2000 .
\]
Take any list of at most $M$ maps with $(u,L)\in[0,1]\times[1,2]$. At each $z\in[0,3]$ a map with $T^{-1}z\in I_{m,a}$ starts with weight $A_0\tau b^a$, and all other maps are ignored. Stop permanently as soon as the total is at least one, checking also at time zero. Before each live step remove maps whose prescribed number $d_a$ of steps is complete. Group the remaining maps by the new child cell of $T^{-1}z$ before revealing its bit. All inverses in one child use the same bit. Include a zero coefficient for any unoccupied child of a pair. If the incoming total in cell $i$ is $A_i$, multiply each of its weights by
\[
 b X_{m,j}(i)(1+\kappa A_i).
\]
Let $Y$ be the new total. With $\psi(t)=t-t^2/8$, record $V_j(z)=\psi(\min(Y,1))$ and keep $\psi(1)$ on stopped paths. Define $V_0$ similarly from the initial total. Boundary values on null sets are immaterial.

On a live step, conditionally on the past, $X=\sum_i A_i<1$ and
\[
 \E Y=X+\kappa\sum_i A_i^2,\qquad
 \Var(Y)\ge\tfrac14\sum_i A_i^2,\qquad
 0\le Y\le b(1+\kappa)<2 .
\]
The pair covariance matrix is $\frac19\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$. Applying it to the coefficients $b A_i(1+\kappa A_i)$ gives the bound since $b^2/9=1/4$. Indeed $\E\psi(Y)=\psi(\E Y)-\Var(Y)/8$ and $\psi(\E Y)-\psi(X)\le\E Y-X$. Since $\psi$ increases on $[0,2]$, removing completed weights can only lower the previous value, and
\[
 \E V_j\le\psi(X)+(\kappa-1/32)\sum_i A_i^2\le V_{j-1}.
\]
Our requirement, for every such list simultaneously, is
\begin{equation}\label{stopped}
 \int_0^3 V_j\le\int_0^3 V_{j-1}+\tau/m .
\end{equation}
Changing one pair affects the left integral by at most $4M\rho$, so the sum of squared sensitivities is at most $8M^2\rho$. Round each parameter to mesh $\rho^2$. All prior boundaries lie on the current grid. Except between the old and new images of at most $M(1+1/\rho)$ endpoints, all cell memberships, hence all weights and stopping decisions through this step, agree. The total rounding error is $O(M\rho)$. There are $O_M(\rho^{-4M})$ rounded lists. At tolerance $\tau/(2m)$ the tail for each is at most $2\exp(-c/\rho)$, where $c>0$ is fixed at this step. This proves the asserted uniform probability bound.

\subsection{Products at separated parameters}\label{products}
Use the relative separation
\[
 d(T,S)=\frac{\max(|u_T-u_S|,|L_T-L_S|)}{\max(L_T,L_S)}.
\]
Take at most $n$ factors, each a transformed interval indicator times any subset of earlier multipliers $bX_{m',i}$ on the same map, with one coordinate $m'$ per factor. At a nonempty subset of positions of coordinate $m$ insert $(bX_{m,j})^T$. Call these positions active. Their intervals lie in the respective $T(0,1)$ and the active maps have pairwise relative separation $d(T,S)$ at least $\lambda_m\sigma/16$. If $L_*$ is the largest active scale, the required change of the product integral in absolute value is at most
\begin{equation}\label{disc}
 L_*\,2^{-m-j}\sigma .
\end{equation}
No restriction is imposed on the scales or translations of the inactive positions.

Normalize by a largest active map. Unless the active enclosing intervals have common positive length both products vanish almost everywhere. Otherwise the active parameters satisfy $|u|\le1$, $0<L\le1$. Here the old product means the one without the current insertions. Each position uses at most $m$ old masks, since a later coordinate has no available masks at this step. On $(0,1)$ it has height at most $b^{nm}$ and at most
\[
 B=1+2n+2n\sum_{(m',i)<(m,j)}(1+\rho_{m',i}^{-1})
\]
constant pieces by counting endpoints. It is enough to impose, on every subinterval of $(0,1)$, an absolute integral bound $\delta=2^{-m-j}\sigma/(B b^{nm})$ for
\begin{equation}\label{raw}
 \prod_{\rm active}(bX_{m,j})^T-
 \prod_{\rm active}\ind_{T(0,1)} .
\end{equation}
Indeed multiply on each constant piece and rescale. This test involves only the present mask and deterministic meshes.

For two active positions normalize temporarily by the larger of their maps. The other is $y\mapsto v+sy$ with $s\le1$. Sharing a bit pair at a point $y$ of the common support requires
$|(s-1)y+v|\le2s\rho$. Thus $|v|\le1-s+2\rho$ and separation gives $1-s\ge\lambda_m\sigma/32$ once $\rho\le\lambda_m\sigma/64$. The exceptional length is at most $128\rho/(\lambda_m\sigma)$, also after returning to the largest active scale. Off the union of these exceptional sets the active multipliers have independent means one on their common support. The absolute bias of the integral of \eqref{raw} is at most $128\binom n2(b^n+1)\rho/(\lambda_m\sigma)$.

Changing one pair alters this integral by at most $2nb^n\rho$. The sum of squared sensitivities is at most $2n^2b^{2n}\rho$. Partition the active parameter and test-interval endpoint ranges into boxes of side $\rho^2$, retaining one admissible representative per occupied box. The normalizing map is fixed. Using admissible representatives avoids imposing a separation condition on rounded parameters. The $O(n/\rho)$ moved endpoints give $O_n(\rho)$ error even for very small scales. Choose $\rho$ so that both the bias and the rounding error are below $\delta/4$. There are $O_n(\rho^{-4(n+1)})$ representatives, each with deviation probability at most $2\exp(-c'/\rho)$ at tolerance $\delta/2$. A union bound proves the requirement.

\subsection{Fixing the finite sets}
Choose each refinement deterministically so that conditional failure of any requirement at that step has probability at most $2^{-m-j-2}$. The bounds are uniform over the finitely many earlier bit patterns. Define $\G_m$ by the outputs of all arrays for coordinate $m$ satisfying balance, \eqref{stopped} and the interval tests \eqref{raw} at every step. They form a nonempty finite set by summability within the coordinate. The earlier coordinates enter the tolerance in \eqref{raw} only through the mesh count $B$. Consequently we may combine any one successful array at each coordinate, with no dependence on which arrays represent the other shapes.

\section{Weights for an arbitrary finite union}\label{moments}

Discard repeated identical maps of the same prototype, assigning duplicates zero weight. Group the list by $m$, by dyadic $D\le L_T<2D$, and by $u_T\in D[k,k+1)$, $k\in\mathbb Z$. Only nonempty blocks are used. In a block, subtract $Dk$ and divide by $D$. The new parameter set $F$ lies in $[0,1]\times[1,2]$. Write $B(x,r)$ for closed balls in the maximum norm of the parameter plane.

\begin{lemma}[A probability on each block]\label{block}
Put $V=|\bigcup_{T\in F}TG_m|$ in normalized coordinates and $r_j=\lambda_m\rho_{m,j}$. There exists a probability $\mu$ on $F$ such that, for every center $x$,
\begin{equation}\label{ball}
 V\left(1+\sum_{j=1}^m b^j\mu(B(x,r_j/2))\right)\lesssim1 .
\end{equation}
\end{lemma}
\begin{proof}
Let $K(x,y)=1+\sum_{j=1}^m b^j\ind_{\{\|x-y\|_\infty\le r_j\}}$. Starting at zero, add $\tau\delta_x$ to a measure $\eta$ whenever $x\in F$ and $K\eta(x)<1$, where $K\eta$ denotes its potential. There are at most $M$ additions since the potential dominates total mass. An atom cannot repeat since $\tau K(x,x)=1$. Each increment of $\int K\eta\,d\eta$ is at most $2\tau+\tau^2K(x,x)=3\tau$. If $s$ is the final mass, the atoms with $K\eta\le6$ carry at least $s/2$. Restrict to them and normalize to obtain $\mu$. For arbitrary $x$ take a nearest retained atom. All retained atoms in $B(x,r_j/2)$ lie within $r_j$ of this same atom for every $j$. If $y$ is this atom, the parenthesis in \eqref{ball} is at most $K\eta(y)/\eta(\text{retained atoms})\le12/s$.

It remains to prove $V\lesssim s$. Apply \eqref{stopped} to the list of additions, using all atoms. Its final integral is at most $C A_0 s+\tau$, since $\sum_a b^a |I_{m,a}|\lesssim1$. Assume $s<1/2$, the other case following from $V\le3$. Omit points whose inverse under any listed addition, even just outside $[0,1]$, lies within $5r_j$ of a level-$j$ grid endpoint for any $j$. For one addition at step $j$ this costs at most $20r_j(1+\rho_{m,j}^{-1})\le40\lambda_m$. The total is at most $40Mm\lambda_m\le\tau\le s$.

Consider a remaining point covered by a target copy with parameter $x\in F$. Its inverse lies in band $a$ and survives $d=m-a$ steps. If $z=T(y)$ and the added map $S$ has parameters in $B(x,r_j)$, then $|S^{-1}z-y|\le(|u_T-u_S|+|L_T-L_S||y|)/L_S\le2r_j$. Off the strips the two inverses share their band and all cells through step $j$. Put $s_j=\eta(B(x,r_j))$. Termination gives $\sum_{j=1}^m b^j s_j\ge1/2$. If $d=0$, then $3b^m s_1\ge1/2$ and the initial weight already reaches one. If $d\ge1$, the tail beyond $d$ is at most $3b^m s_d$ by monotonicity. This last bound is at most $3b^a\sum_{j=1}^d b^j s_j$, since $a+d=m$. Hence
\[
 b^a\sum_{j=1}^d b^j s_j\ge1/8 .
\]
Suppose the process never stops. Let $A(j)<1$ be the incoming weight in the target cell and set $R_0=1$, $R_j=R_{j-1}(1+\kappa A(j))$. Each atom counted in $s_j$ is still active, with the same previous successful decisions. Therefore
\[
 A(j)\ge A_0 b^{a+j-1}s_j R_{j-1},\qquad
 R_{j-1}^{-1}-R_j^{-1}\ge
 \frac{\kappa A_0}{1+\kappa}b^{a+j-1}s_j .
\]
Summation gives $1-R_d^{-1}\ge\kappa A_0/(8b(1+\kappa))=100/39>1$, a contradiction. Thus the recorded value is $\psi(1)=7/8$ throughout the covered set off the strips. The integral estimate proves $V\lesssim s$.
\end{proof}

\subsection{An estimate for one product}
For two maps of the same coordinate $m$ set
\[
 C(T,S)=\sum_{h=1}^m b^h\ind_{\{d(T,S)<\lambda_m\rho_{m,h}/16\}},
\]
and put $C(T,S)=0$ for different coordinates. Fix $a$, write $w=w_a$ and $f_T=f_{m_T,a}^T$ for $m_T\ge a$. In an $n$-tuple with repetitions, put a smallest scale $L_1$ first. Write $r=wL_1$ and let $J$ be the interval of length $20r$ centered at the midpoint of $T_1 I_{m_1,a}$. We claim
\begin{equation}\label{tuple}
 \int\prod_{i=1}^n f_{T_i}
 \lesssim r\prod_{i=2}^n
 \left(\av_J f_{T_i}+\sum_{s<i} C(T_i,T_s)\right).
\end{equation}

For a positive integral take a common surviving point $y$ off the boundaries, so $J$ contains $(y-r,y+r)$. In position $i$ let $d_i=m_i-a$ and let $k_i$ be the first $1\le j\le d_i$ with $L_i\rho_{m_i,j}<r/128$, or $d_i$ if there is no such step. We have $k_1\le1$ and
\begin{equation}\label{local}
 \av_J f_{T_i}\gtrsim b^{k_i}.
\end{equation}
With no crossing, the final cell has length at least $r/128$ or the uncut band has length comparable to $wL_i$. In this case its intersection with $(y-r,y+r)$ has length $\gtrsim r$. At a crossing use the previous surviving parent containing $y$, or the band itself if $k_i=1$. In either case the length is $\gtrsim r$. A band is a union up to endpoints of complete initial parents, so pairs remain aligned. If the chosen parent has length at most $r$, apply \eqref{balance} to all of it, losing at most a factor $b$. Otherwise take a subinterval of length $r/2$ inside the parent within distance $r$ of $y$. Complete aligned pairs of children fill all but at most $4L_i\rho_{m_i,k_i}$ of it. At least one child in each pair survives. Apply \eqref{balance} to those children. This proves \eqref{local}.

Bound the first $k_i$ multipliers in each position by $b$ apiece. At each remaining step $(m,j)$ visit the participating positions in index order. Keep the multiplier unless a previously kept position at this step has separation less than $\lambda_m\rho_{m,j-1}/16$. In that case bound the multiplier by $b$ and count one omission for the later position. Remove all kept multipliers together at each step, in reverse lexicographic order, by \eqref{disc}. At that stage every later multiplier has disappeared, leaving only the band indicators and a subset of earlier multipliers on each map. Thus the tests apply even to repeated maps, since the active positions alone must be separated. Every active position is past its first crossing, so $L_*\rho_{m,j-1}<r/128$. Before restoring the extracted constants the total error is bounded by $(r/128)\sum_{m,j\ge1}2^{-m-j}$, and the bare intersection has length at most $2r$.

Position one has no omissions and costs at most $b$. Any later position with no omissions is controlled by \eqref{local}. If there are $c_i>0$ omissions, the last omitted step $j$ satisfies $j\ge k_i+c_i$ and $j-1\ge1$. Its earlier partner $s$ contributes $b^{j-1}$ to $C(T_i,T_s)$. Thus $b^{k_i+c_i}\le b C(T_i,T_s)$, proving \eqref{tuple}.

\subsection{Summation}
Assign each point of $U$ to its first covering block $B$, with assigned set $U_B$ of length $W_B$. For $T\in B$ put
\[
 \omega_T=W_B\mu_B(T)/L_T ,
\]
where $\mu_B$ is supplied by Lemma~\ref{block}. These weights satisfy $\sum_T\omega_T L_T=|U|$. For any fixed map $S$ with specified coordinate,
\begin{equation}\label{charge}
 \sum_T\omega_T C(T,S)\lesssim1 .
\end{equation}
A contribution forces $\min(L_T,L_S)>(15/16)\max(L_T,L_S)$, so $15L_S/32<D\le16L_S/15$. Also $|u_T-u_S|/D\le(2/15)r_h$ at a contributing level $h$. Only boundedly many blocks of the same coordinate can occur. A contributing term at level $h$ forces normalized distance less than $r_h/2$ from the normalized parameters of $S$, possibly outside the block. Use \eqref{ball} and $W_B/D\le V$.

Expand $\int H_a^n$, placing a smallest scale first at cost at most $n$. For fixed first map the interval $J=J_{T_1}$ is fixed. After applying \eqref{tuple} to the ordered tuples, extend the sum of its nonnegative right side to all $L_i$, keeping the original first map and $J$ fixed, and sum in reverse index order with the weights. By \eqref{charge}, each successive sum costs at most $\av_J H_a+O_n(1)$ uniformly in the remaining indices. Thus
\[
 \int H_a^n\lesssim w\sum_B W_B
 \sum_{\substack{T\in B\\m_T\ge a}}\mu_B(T)(1+\av_{J_T}H_a)^{n-1}.
\]
For $x\in U_B$ each average is bounded by $M_w H_a(x)$, the supremum of averages over intervals whose concentric $10/w$ enlargements contain $x$. Indeed the center of $J_T$ is within $3D$ of $x$. Comparison with the interval maximal operator gives weak $(1,1)$ constant $O(1/w)$, and the $L^\infty$ norm is one. Splitting at half the threshold and integrating gives
\[
 \|M_w h\|_n^n\lesssim n w^{-1}\int_0^\infty t^{n-2}
              \int_{\{|h|>t/2\}}|h|\,dx\,dt
 \lesssim \frac{n2^{n-1}}{n-1} w^{-1}\|h\|_n^n .
\]
Integrate on the disjoint $U_B$ and apply H\"older to obtain
$\|H_a\|_n^n\lesssim w|U|+(w|U|)^{1/n}\|H_a\|_n^{n-1}$.
Dividing by $w|U|$ gives $X^n\le C(1+X^{n-1})$ for $X=\|H_a\|_n/(w|U|)^{1/n}$, hence $X\le\max(1,2C)$. The first-moment estimate follows immediately from \eqref{balance}. Theorem~\ref{input}, and hence Theorem~\ref{main}, follows.\hfill$\square$

\section{Finite tests, limits and random restrictions}\label{selection}

\subsection{Identical global data and opposite local behavior}
Fix a sequence with $G_m\in\G_m$ for every $m$ and let $\mathcal N=\B_\N(G)$. Put
\[
 \mathcal P=\{R\in\mathcal N:\diam R\ge1\}\cup\Orb(G_1).
\]
Every finite list from $\mathcal N$ expands into $\mathcal P$ by one common dilation. Applying the same dilation to the testing set and exhausting strict superlevel sets gives
$\Phi_{\mathcal P}=\Phi_{\mathcal N}$ exactly. The normalized incidence measures also agree list by list up to rescaling, so the global energies coincide. Yet sufficiently small members of $\mathcal P$ belong to one orbit, hence differentiate every locally integrable function by comparison with enclosing intervals. Thus
\[
 L_{\mathcal P}=0,\qquad L_{\mathcal N}=\infty,\qquad
 \en_{\mathcal P}(a)=\en_{\mathcal N}(a)=\infty\quad(a>0).
\]
Here $\mathcal N$ is invariant and $\mathcal P$ is only translation invariant. This is why the diameter cutoff in \eqref{error} cannot generally be dropped.

\subsection{Tests that persist under enlargement}
In the rest of this section subbases of an invariant finite-halo basis $\B$ are nonempty unions of entire orbits. A \emph{test} consists of a finite list and a nonnegative simple $h$ on its union $U$ with every listed average above $1/2$. Its cost in a containing basis $\mathcal C$ is
$c_{\mathcal C}=|U|^{-1}\int_U\Phi_{\mathcal C}(h)$.

\begin{proposition}\label{persist}
Negativity of $\B$ is equivalent to arbitrarily small test costs in $\B$. In that case there are increasing finite unions of orbits $\B_j\subseteq\B$ and tests from $\B_j$ whose costs in every later $\B_k$, $k\ge j$, are at most $2^{-j}$. Conversely any such increasing sequence with finite-halo union has negative union. Every finite stage is positive.
\end{proposition}
\begin{proof}
The first assertion follows from Theorem~\ref{gap}, Lemma~\ref{finite} and \eqref{pair}. Take cumulative unions of the orbits used by the tests. Restriction decreases the halo. In the converse direction the halos increase pointwise to the halo of the union by finite exhaustion. Pass to the limit in each old cost. Each finite union has bounded ratios $(\diam R)^d/|R|$, so Lebesgue differentiation applies by comparison with balls.
\end{proof}

One positive height suffices for arbitrarily cheap tests exactly when the halo fails doubling. Indeed $h=t\ind_E$ requires $t>1/2$ and $|U|\le\Phi(2t)|E|$. Conversely a nearly maximizing indicator at $2t$ and a finite active subunion give cost at most $2\Phi(t)/\Phi(2t)$ after restricting to the union.

\begin{proposition}[Two fractional criteria]\label{fractional}
The following statements hold for an invariant finite-halo basis $\B$.
\begin{enumerate}
\item For each $j$ fix a nonempty finite menu of tests from $\B$. Call a finite index set $J$ compatible if one test per $j\in J$ can be chosen with costs at most $2^{-j}$ in the union of the orbits used by these choices. If every finitely supported probability on $\N$ gives some compatible set mass at least a fixed $\delta>0$, there is a negative subbasis. Conversely negativity supplies such menus with $\delta=1$.
\item Call a set of orbits good at $C$ if every test from it has cost in the ambient $\B$ at least $1/C$. The basis is negative exactly when for every $C>0$ the fractional covering numbers of finite orbit sets by good subsets are unbounded.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first assertion restrict to $1,\dots,m$. Compatibility is hereditary. Apply the orthant argument of Lemma~\ref{finite} to the inclusion vectors of compatible choices, allowing omissions. Compactness as the lower target tends up to $\delta$ gives a probability with each index included with probability at least $\delta$. Extend by omissions and take a weak limit along a subsequence on the compact countable product of finite menus with one extra symbol. In the limit every finite restriction is compatible with its recorded choices, a closed condition. Each inclusion probability is at least $\delta$, so infinitely many inclusions occur with probability at least $\delta$ since every tail union has probability at least $\delta$. On such a realization pass to the increasing union as in Proposition~\ref{persist}. Necessity follows by taking one test of sufficiently small ambient cost at each index.

A fractional cover gives nonnegative weights to good subsets, of total at least one at each orbit. Its number is the infimum of the sum of the weights, with infeasibility valued at infinity. For a test of cost $\eps$ distribute unit mass on its orbits by assigning every point of $U$ to the first listed member containing it and using normalized volume. A good subset with listed union $V$ gets mass at most $|V|/|U|\le C\eps$, by restricting the test to $V$. Integrating the covering constraints forces total weight at least $1/(C\eps)$. For a positive basis all subsets are good at some $C$ by Proposition~\ref{persist}.
\end{proof}

\begin{remark}[Completion]
In a countable catalogue of distinct orbits the nonempty finite-halo selections admit a complete ultrametric with dense finite selections. Encode a selection $A$ by its bits, least selected index and, for $\ell,s\ge1$, the pair
\[
 b_{\ell s}=\lceil2^s\Phi_A(2^\ell)\rceil,\qquad
 r_{\ell s}=\min\{r:2^s\Phi_{A\cap[1,r]}(2^\ell)>b_{\ell s}-1\},
\]
using zero for an empty prefix. Enumerate the coordinates and take distance $2^{-k}$ at the first difference $k$. In a Cauchy sequence each coordinate stabilizes. Every fixed prefix of the limiting bits retains the recorded upper bound $b_{\ell s}$ after scaling, and the first strict lower test occurs at the recorded $r_{\ell s}$. Finite exhaustion gives the indicated finite halo and exactly the limiting code. Increasing exhaustions converge because ceilings stabilize from below and prefixes stabilize. Thus positive selections are complete exactly when the catalogue has no negative selection.
\end{remark}

\subsection{Recombination}
\begin{theorem}\label{blocks}
Let $\B$ be negative and $\A\subset\B$ a positive subbasis. There exist positive $\mathcal P_k\uparrow\B$ and negative $\mathcal N_k\downarrow\A$ with $\mathcal P_k\cap\mathcal N_k=\A$ and $\mathcal P_k\cup\mathcal N_k=\B$. Moreover there are disjoint nonempty finite blocks of orbits outside $\A$ such that adjoining any infinite selection of blocks to $\A$ gives a negative basis, with one witness on one common set of positive measure. Every finite selection gives a positive basis.
\end{theorem}
\begin{proof}
Finite unions of positive subbases are positive since the native class of the union lies in every constituent class. Let $\D_k$ consist of regions with $(\diam R)^d/|R|\le k$ and set
$\mathcal P_k=\A\cup\D_k$, $\mathcal N_k=\A\cup(\B\setminus\D_k)$, with $\D_k$ taken inside $\B$. Ball comparison gives positivity of $\mathcal P_k$. A witness for $\B$ retains finite native integral under restriction. Outside countably many null sets every shrinking sequence with error bounded away from zero eventually avoids each fixed $\mathcal P_k$. This proves the assertions about the chains. Both can be made strict by passing to a subsequence since the ratios outside $\A$ are unbounded.

By \eqref{error} and its proof choose a nonnegative native witness $f$ vanishing on a bounded set $E$ of positive measure where $\oD_\B f>c>0$. At stage $j$ discard $\A$ and previously used orbits. Their union is positive, so the remaining regions of diameter below $1/j$ with averages above $c$ cover almost all of $E$. Take a finite subunion missing less than $2^{-j}|E|$ and keep its orbits as the next block. Almost every point of $E$ is covered at every sufficiently late stage. This single full-measure subset works for every infinite selection, even after dropping $\A$.
\end{proof}

\begin{corollary}[Random restriction]\label{restriction}
Suppose a countably generated negative basis has a native witness $f$ failing on $E$, $0<|E|<\infty$. Retain each distinct orbit with probability at least $\delta>0$. With probability at least $\delta$ the same $f$ fails on a positive-measure subset of $E$. Under independence it fails almost surely at almost every point of $E$.
\end{corollary}
\begin{proof}
Count the failure event as empty if there is no retained orbit. Each single orbit differentiates $f\in L^1$. Outside the union of these exceptional null sets choose at each failing point a shrinking sequence with error bounded away from zero and distinct orbits. The probability of infinitely many retentions is at least $\delta$, and equals one under independence. The failure event is jointly measurable since strict error and diameter tests at a point can be restricted to rational translations and rational positive scales by openness and continuity of the integrals. Fubini gives expected failure measure at least $\delta|E|$, or $|E|$ in the independent case. The measure is at most $|E|$, proving both assertions.
\end{proof}
In particular independent coloring with a fixed positive probability for each of countably many colors yields almost surely a negative basis in every color with a common witness.

\section{Counting halos, operators and bases}\label{count}

\subsection{The linear endpoint on the line}
Let $C_1$ denote the best weak $(1,1)$ constant of $M_\B$. For every invariant family on the line,
\begin{equation}\label{linear}
 \sup_\F\min_\pi\|g_\pi\|_\infty=C_1
 =\sup_{t>1}\frac{\Phi_\B(t)}t
 =\lim_{t\to\infty}\frac{\Phi_\B(t)}t
 =2\sup_{R\in\B}\frac{\diam R}{|R|},
\end{equation}
allowing infinity. Indeed the compact simplex of nonnegative atom values of unit $L^1(\nu)$ cost gives the minimax identity, by the orthant argument of Lemma~\ref{finite}. For any fixed mixture the maximum pairing is its largest value on an atom of positive measure. Thus the first minimum equals the maximum common average at unit $L^1(\nu)$ cost. A test of unit cost and common minimum $u$ gives $C_1\ge u$ by taking thresholds increasing to $u$. Conversely, on any active list for $f$ at threshold $\lambda$, normalizing $|f|\ind_U$ to unit cost gives a common minimum greater than $\lambda |U|/\int_U |f|$. Exhausting strict superlevel sets gives the first equality. Testing indicators gives $C_1\ge\sup\Phi_\B(t)/t$. Enclosing intervals give the last expression as an upper bound for $C_1$, since a minimal subcover of a finite union by its intervals has multiplicity at most two.

For the reverse limit normalize any $R$ to have infimum zero and supremum one. Take interior points $a<b$ near its ends with $\eps$-neighborhoods in $R$. For $(2\eps)^{-1}<L<t/|R|$, the sets $L(R-a)$ and $L(R-b)$ contain $(-1/2,1/2)$ and average its indicator above $1/t$. Their points $\pm L(b-a)$ give a lower limit at least $2(b-a)/|R|$. Let the points approach the ends and take the supremum. Thus for a linear halo budget $C\ge2$ the largest admissible invariant family consists of all orbits with $2\diam R/|R|\le C$. Below two no nonempty invariant family qualifies.

\subsection{Exact cardinalities}
Call two bases analytically equivalent if their upper and lower extrema of signed averages agree for every locally integrable real input, point and strict positive diameter cutoff. Such bases have the same halo and sign.

\begin{theorem}\label{card}
In every finite dimension, among invariant density bases of finite unions of open axis-parallel boxes, each sign has exactly $\cc$ analytical classes and exactly $\cc$ distinct halo functions. Every class contains $2^\cc$ distinct families. For each fixed $\Gamma$ as in \eqref{growth}, there are $\cc$ distinct negative halos comparable to $\Gamma$.
\end{theorem}
\begin{proof}
For each open rational box $I$, integer $N\ge1$ and rational $r>0$ choose a countable $L^1$-dense collection of indicators among members containing $I$, contained in $(-N,N)^d$ and of diameter below $r$. Take all their orbits. Given $x\in R$ below a strict cutoff, choose $I\ni x$ inside $R$, an enclosing cube and an intermediate rational cutoff. Approximation within this triple preserves eligibility and yields convergence of all locally integrable averages by absolute continuity. Thus countably many generators suffice, giving at most $\cc^{\aleph_0}=\cc$ classes.

Replace each $R$ by $R^\sharp$, the union of open balls $B$ with $|B\setminus R|=0$. A countable base shows the added set is null. The operation is idempotent, commutes with homotheties and preserves diameter. For finite box unions it again gives a finite box union, by taking the interior of the closure. Indeed the closure adds only null faces, and every ball meeting the exterior of the closure has positive volume there. In the finite subdivision by all coordinate endpoints, each point of this interior lies in a product of open intervals between grid endpoints contained in the interior. At an internal grid coordinate use the two adjacent intervals together with their shared endpoint. There are only finitely many such products. For an added point $x$ choose $x_j\in R$ tending to $x$. The translates $R+x-x_j$ contain $x$, meet the same cutoff and have converging averages. Thus both extrema are preserved.

Fix a canonical member $S$. Each $S\setminus\{y\}$, $y\in S$, is a finite box union with canonical representative $S$. These punctured orbits are absent from the canonical family and pairwise distinct, since a positive homothety preserving a bounded open set has scale one and translation zero. Adjoin any subset of the orbits without changing the extrema. This gives $2^\cc$ families, the largest possible number since there are only $\cc$ open sets.

Finally take as base family $\A$ either the cube basis or a negative example from Theorem~\ref{lift} below with the prescribed $\Gamma$. For $r\ge1$ set
\[
 S_r=((0,1)\cup(r,r+1))\times(0,1)^{d-1},\quad
 \B_r=\A\cup\Orb(S_r),\quad H(r)=\Phi_{\B_r}(3),
\]
omitting the other factors for $d=1$. A single orbit has a finite linear bound by ball comparison, locally uniform in $r$. The union bound preserves the prescribed halo order and the compactly supported witness in the negative case. In the positive case both parts differentiate $L^1$. Testing the unit cube with scales $1/2<s<1$ gives $H(r)\gtrsim_d r$, since the second box sweeps a set containing $(r/2,r+1)\times(0,1/2)^{d-1}$.

We show $H$ is continuous. Let $\delta=|r-r'|<1/3$ and take a finite list active on $E$ above $1/3$ for $\B_r$. Keep the members of $\A$. Replace each remaining copy by two copies of $S_{r'}$ at the same scale, aligning first the left and then the right box. They cover the old copy and each loses at most $\delta/2$ in average. The new union $V$ has $|V|\le\Phi_{\B_{r'}}(6)|E|\le C|E|$ locally uniformly. On every incidence atom of the new list add to $E$ a fraction $\delta$ of its complement in that atom. All averages now exceed $1/3$ since
$(1-\delta)(1/3-\delta/2)+\delta\ge1/3$.
Thus $H(r)\le(1+C\delta)H(r')$ by exhaustion. Interchanging the parameters proves continuity. The intermediate value theorem gives $\cc$ distinct values, hence as many exact halos and classes for each sign.
\end{proof}

\section{Dimensional lifting and descent}\label{transfers}

By \emph{dimensional lifting} we mean passing from a basis in $\R^d$ to one in $\R^{d+r}$ while preserving the property under consideration. We distinguish recovery by projection from realization of a comparable halo by new regions. Throughout this section all families are invariant. We write $\pi(x,y)=x$ on $\R^d\times\R^r$. Projection means the family of projected open regions with ordinary normalized Lebesgue averages.

\begin{theorem}[Dimensional lifting from an arbitrary base dimension]\label{lift}
Suppose $\Phi_\B\asymp\Gamma$ in $\R^d$, with \eqref{growth}. Let $\mathcal C$ be any invariant density basis in $\R^r$ with $\Phi_{\mathcal C}(t)\lesssim t^s$ for $t>1$, $1\le s<P$. The independent product $\B\otimes\mathcal C=\{A\times R:A\in\B,\ R\in\mathcal C\}$ has halo comparable to $\Gamma$ and has the same sign as $\B$. The same conclusions hold for the coupled lift
\[
 \mathcal L_r(\B)=\{A\times Q:A\in\B,\ Q\text{ an open axis-parallel cube in }\R^r
                 \text{ of side }\diam A\}.
\]
Every compactly supported nonnegative native input with infinite upper derivative on $F$ lifts to a compactly supported nonnegative native input with infinite upper derivative on $F\times[0,1]^r$. For the coupled lift, projection onto the original coordinates and any $j$ transverse coordinates gives exactly $\mathcal L_j(\B)$, with $\mathcal L_0(\B)=\B$.
\end{theorem}
\begin{proof}
A product average is bounded by $M_{\mathcal C}^y M_\B^x$. The reverse composition also dominates. All slice operators can be made measurable using countable determining collections as in Theorem~\ref{card}. The proof there uses only boundedness and openness for this reduction. Take the selected regions themselves, before adjoining orbits. For nonnegative inputs that might fail local integrability apply the reduction to bounded truncations and pass to their increasing limit. In particular product inequalities follow first for countably many regions by Fubini and then by exhaustion. For $h=M_\B^x\ind_E$,
\[
 0\le h\le1,\qquad |\{h>u\}|\lesssim \Gamma(1/u)|E|\quad(0<u<1).
\]
The second operator is strong on $L^v$ for every $v>s$. To see this, decompose above $\lambda/2$ into levels $2^{i-1}\lambda<|g|\le 2^i\lambda$, $i\ge0$. If the output exceeds $\lambda$, some level contributes more than $c_\eta 2^{-\eta i}\lambda$ for a fixed small $c_\eta>0$. The indicator estimate and integration against $v\lambda^{v-1}$ give a multiple of $\|g\|_v^v\sum_{i\ge0}2^{(s(1+\eta)-v)i}$. Choose $\eta>0$ small.

Now choose $s<v<P$, discard $h\le1/(2t)$ and apply this strong bound. By \eqref{growth},
\[
 t^v\int_{\{h>1/(2t)\}} h^v
 \lesssim |E|\left(\Gamma(2t)+t^v\int_{1/(2t)}^1 u^{v-1}\Gamma(1/u)\,du\right)
 \lesssim |E|\Gamma(t).
\]
This proves the halo upper bound, including the coupled lift by taking the cube factor. For the lower bound take a finite active list on $E_0$ in the base. At each transverse point in a cube of side $2L$ choose corresponding transverse regions through the point, all lying in the cube enlarged by a fixed margin depending only on the list. Test the product of $E_0$ with that enlarged cube. Send $L$ to infinity and exhaust the original halo.

For a positive base use \eqref{weak} on $M_\B^x$ at threshold $u$ with input $g=|f|/\lambda$, discarding $g\le u/2$. For $u\ge1/2$ the resulting distribution is bounded by
$C\int_{g>u/2}\Gamma(2g/u)$. Integrating against $u^{v-1}$ on $[1/2,\infty)$ and including the boundary value at $1/2$ yields
\[
 \int_{\{M_\B^x g>1/2\}}(M_\B^x g)^v\lesssim\int\Gamma(g).
\]
Indeed for $1/2\le u<2g$, $\Gamma(2g/u)\le(2u)^{-P}\Gamma(4g)$. Since $v<P$, the integral of $u^{v-1-P}$ on $[1/2,\infty)$ is finite. Apply the transverse strong bound to $(M_\B^x g)\ind_{\{M_\B^x g>1/2\}}$, the discarded part contributing at most $1/2$. Thus the product satisfies the full weak modular bound, and continuous approximation using doubling proves positivity. For a negative base Theorem~\ref{gap} supplies an infinite-derivative witness. Use $f(x)\ind_{(-1,2)^r}(y)$ and arbitrarily small transverse regions, or centered cubes of side $\diam A$ in the coupled case. The product averages equal the original averages for all sufficiently small choices. The identity of projected families follows from the definition.
\end{proof}

The same proof allows an invariant choice of transverse cube sides comparable to $\diam A$, provided every $A$ has at least one allowed side and every transverse translation is available. In particular, for $A=u+LG_m$ one may prescribe side $L$ when $\inf_m\diam G_m>0$. This recovers the lift by the orbits of $G_m\times(0,1)^r$. Every good shape has points near both ends by the initial cells and terminal interval. Finitely many exceptional coordinates preserve the positive lower bound on diameter.

\begin{theorem}[Descent under uniform bounds on sections]\label{descent}
Let $\mathcal H$ be an invariant basis in $\R^{d+r}$ and $\B=\pi\mathcal H$. For each $R\in\mathcal H$ write $A=\pi R$ and $R_x=\{y:(x,y)\in R\}$. Suppose some open axis-parallel transverse cube $Q_R$ satisfies, with fixed $\kappa,\eta>0$,
\begin{equation}\label{fib}
 R\subset A\times Q_R,\qquad
 |R|\ge\kappa |A||Q_R|,\qquad
 |R_x|\ge\eta |R|/|A|\quad\text{for a.e. }x\in A .
\end{equation}
If either halo is comparable to a $\Gamma$ satisfying \eqref{growth}, so is the other. Under this growth hypothesis the two bases have the same sign. In particular a negative high-dimensional basis satisfying the growth and section hypotheses descends to a negative basis on the base coordinates.
\end{theorem}
\begin{proof}
For any finite projected list choose one lift per member. The preceding large-cube test works because transverse translations of each lift are available. At every projected point of a member one may translate a point in its nonempty fiber to any prescribed transverse point. The lower section bound gives
\begin{equation}\label{slab}
 \Phi_\B(t)\le\Phi_{\mathcal H}(t/\eta),\qquad
 |\{M_\B g>\lambda\}|\le\liminf_{L\to\infty}
 \frac{|\{M_{\mathcal H}(g\otimes\ind_{(-L,L)^r})>\eta\lambda\}|}{(2L)^r}.
\end{equation}
For a fixed list the output loses only a bounded boundary margin before passage to the limit. In fact, if the largest transverse diameter of the chosen lifts is $D$, the full slab with transverse variable in $(-L+D,L-D)^r$ is available above the projected union for $L>D$. Conversely
$M_{\mathcal H} f\le\kappa^{-1}M_{\rm cube}^y M_\B^x f$
by enclosing each region in its cylinder. Thus a two-sided estimate for $\B$ transfers to $\mathcal H$.

Suppose instead $\Phi_{\mathcal H}\asymp\Gamma$. Then $\Phi_\B\lesssim\Gamma$ by \eqref{slab}. With $h=M_\B^x\ind_E$, discard $h\le\kappa/(2t)$ and apply the transverse weak $(1,1)$ bound. For $t>L>1$ split the remaining integral at $L/t$. The lower part is bounded by $(L/t)|E|\Phi_\B(2t/\kappa)$. On the upper part, after multiplying by $t$, layer cake gives a bound by
\[
 C|E|\left(L\Gamma(t/L)+t\int_{L/t}^1\Gamma(1/u)\,du\right)
 \lesssim |E|L^{1-P}\Gamma(t).
\]
Consequently
\[
 \Phi_{\mathcal H}(t)\le C L\Phi_\B(2t/\kappa)+C L^{1-P}\Gamma(t).
\]
Fix $L$ large enough that $C L^{1-P}$ is at most half the lower comparison constant for $\Phi_{\mathcal H}/\Gamma$. We obtain $\Phi_\B(2t/\kappa)\gtrsim\Gamma(t)$ for $t>L$. Put $s=2t/\kappa$. Doubling gives $\Gamma(t)\gtrsim\Gamma(s)$, while $\Phi_\B(s)\ge s$ deals with $1<s\le2L/\kappa$. Finiteness gives density for both families. The domination transfers positivity upwards just as in Theorem~\ref{lift}. In the other direction apply \eqref{weak} on $\mathcal H$ in \eqref{slab}, then use the comparable halos and doubling.

More explicitly, take a compact native witness $f\ge0$ with infinite upper derivative almost everywhere on the unit cube upstairs. Set $h=M_{\rm cube}^y f$. On any bounded box $h$ has finite $\Gamma$-integral. Indeed the part above two has integral bounded by
\[
 C\sum_{j\ge1}2^{-j}\Gamma(2^{j+1})\int_{\{f>2^{j-1}\}} f
 \lesssim \int\Gamma(f),
\]
by weak $(1,1)$ after truncation. Indeed $\Gamma(2^{j+1})/2^j$ increases by a factor at least $2^{P-1}$ and, where $f>1$, its last term for $2^{j-1}<f$ is $O(\Gamma(f)/f)$ by doubling. For almost every fixed $y$ the function $h(\cdot,y)\ind_{(-1,2)^d}$ is native downstairs. At any observing point $(x,y)\in R$, $\av_R f\le\kappa^{-1}\av_A h(\cdot,y)$ by first averaging in the transverse variable. The projected diameters tend to zero. Fubini therefore gives an infinite upper derivative for almost every $x$ of the unit cube on almost every such slice with $y\in(0,1)^r$.
\end{proof}

\begin{corollary}[Reconstruction at the same growth order]\label{rebuild}
Suppose a halo in any dimension satisfies
$C^{-1}\lambda^P\le\Phi(\lambda t)/\Phi(t)\le C\lambda^Q$ for $t,\lambda\ge1$ with $P>1$. A negative basis with comparable halo exists in every positive dimension.
\end{corollary}
\begin{proof}
Take $L$ so large that $P-(\log C)/L>1$. Interpolate the values $\log\Phi(e^{jL})$, $j\ge0$, linearly in the variable $\log t$. The slopes lie between $P-(\log C)/L$ and $Q+(\log C)/L$. Exponentiating gives a gauge satisfying \eqref{growth} with these adjusted indices, comparable to $\Phi$ by monotonicity on each interpolation interval. Use Theorems~\ref{main} and \ref{lift}. This procedure constructs new regions and a new witness. It preserves the order of growth, without identifying the exact halos.
\end{proof}

\section{Critical products and logarithmic powers}\label{critical}

When several independent factors have the same leading power, the logarithmic exponent changes. Write $\Pi(y)=\prod_{i=1}^k y_i$ on the positive orthant.

\begin{theorem}[Critical products]\label{product}
Fix $k\ge1$, $p>1$, $\beta_i\ge0$. In coordinate $i$ choose a sequence from the event $\Omega_0$ of Section~\ref{event} with $P=p$ for the target $t^p(1+\log t)^{\beta_i}$ above one. For any infinite selections from these sequences the independent product basis satisfies
\begin{equation}\label{productrate}
 \Phi(t)\asymp t^p(1+\log t)^B\quad(t>1),\qquad B=\sum_i\beta_i+p(k-1).
\end{equation}
It is an invariant density basis of finite unions of open boxes. A single nonnegative compactly supported function $f$ satisfies
$\int f^p(1+\log^+ f)^B<\infty$ and has infinite upper derivative throughout $[0,1]^k$ for all these products. The witness works simultaneously for all sequences in the respective events $\Omega_0$.
\end{theorem}

\begin{proof}
\emph{Upper bound.}
Iterate the coordinate maximal operators, starting with $\ind_E$. Let $0\le h\le1$ be a partial iterate with
$|\{h>u\}|\lesssim |E|u^{-p}\ell(u)^A$ for $0<u<1$, where $\ell(u)=1+\log(1/u)$. The first iterate has $A=\beta_1$. For a set $U$ of finite measure and $0<\alpha<1$, the next operator satisfies
\[
 \int_U M_i\ind_F
 \le\frac\alpha4 |U|+ C |U|^{1-1/p}|F|^{1/p}\ell(\alpha)^{\beta_i/p}.
\]
Indeed split the distribution integral at $\alpha/4$. Above this height freeze the logarithm at $\ell(\alpha/4)$ and integrate the minimum of $|U|$ and the resulting power bound. Since
$M_i h\le\alpha/2+\int_{\alpha/2}^1 M_i\ind_{\{h>s\}}\,ds$,
on any such $U\subset\{M_i h>\alpha\}$ we obtain
\[
 \alpha |U|^{1/p}\lesssim |E|^{1/p}\ell(\alpha)^{\beta_i/p}
 \int_{\alpha/2}^1\ell(s)^{A/p}\frac{ds}{s}
 \lesssim |E|^{1/p}\ell(\alpha)^{1+(A+\beta_i)/p}.
\]
This adds $p+\beta_i$ to the exponent. The product maximal function is dominated by the iterate.

\emph{Lower bound.}
Put $q=p/(p-1)$. In coordinate $i$ relabel band $a_i(l)$ by the first $a$ with $w_{i,a}\le b^{-ql}$ for $l\ge1$. Minimality and $w_{i,a}/w_{i,a-1}\ge b^{-q}$ give $w_{i,a_i(l)}>b^{-q(l+1)}$, so the indices are strictly increasing. At every good depth $m_i>a_i(l)$ this band has
\begin{equation}\label{relabel}
 y_i\asymp b^{-ql},\qquad
 \frac{|G_{m_i}\cap I_{m_i,a_i(l)}|}{|G_{m_i}|}
 \asymp b^{-(q-1)l}(1+l)^{\beta_i/p}.
\end{equation}
Indeed its width parameter is between $b^{-q(l+1)}$ and $b^{-ql}$, and $\Gamma_i(v_{i,a_i(l)})=1/w_{i,a_i(l)}$. Coordinate labels on the shapes are suppressed.

For large integers $N$ put
\[
 D_N=\{x\in(0,1/4)^k:b^{-N-1}<\Pi(x)<b^{-N}\},\quad
 E_N=\{y\in(0,1)^k:\Pi(y)<b^{-2N}\}.
\]
Then $|D_N|\asymp b^{-N}N^{k-1}$ and $|E_N|\asymp b^{-2N}N^{k-1}$, by using $-\log_b y_i$ and integrating over their sum. For each $x\in D_N$ take good $m_i>a_i(2N)$, $z_i\in G_{m_i}\cap(3/4,1)$ and use the region
$R_x=\prod_i (x_i/z_i)G_{m_i}$. On the corresponding product of scaled bands,
$\Pi(y)\asymp b^{-N-q\sum_i l_i}$. Take $\sum l_i=\lceil(N+C)/q\rceil$ with a sufficiently large fixed $C$ and all $l_i$ comparable to $N$. There are $\gtrsim N^{k-1}$ choices by taking the first $k-1$ indices in short intervals about the mean and solving for the last. These pieces are disjoint and lie in $E_N$. Each has relative mass at least a constant times $b^{-N/p}N^{\sum_i\beta_i/p}$ by \eqref{relabel} and $(q-1)/q=1/p$. Hence for small fixed $c>0$,
\[
 \av_{R_x}\ind_{E_N}>\alpha_N=c b^{-N/p}N^{B/p}.
\]
Thus $\Phi(1/\alpha_N)\gtrsim b^N$. Since $1/\alpha_N$ eventually increases with successive ratio tending to $b^{1/p}$, this gives the full lower bound.

\emph{A common input.}
Use $A(t)=t^p(1+\log^+t)^B$ at all heights and set, on $(0,1)^k$,
\[
 g_N(y)=C N^{-k-\sum_i\beta_i/p} b^{-N/p}\Pi(y)^{-1/p}
 \ind_{\{\Pi(y)>b^{-4N}\}},
\]
extended by zero. For $N/(2kq)\le l_i\le N/(kq)$ each of the $\asymp N^k$ pieces contributes at least $c C N^{-k}$ to the average on $R_x$, by \eqref{relabel} and $q/p=q-1$. They all meet the cutoff throughout. Choose $C$ so that every average exceeds one. Since $\log^+g_N=O(N)$ on the support, logarithmic coordinates give
\[
 \int A(g_N)\lesssim b^{-N}N^{-kp-\sum_i\beta_i+B+k}
 \lesssim |D_N| N^{1-p}.
\]

Since $A(jt)\le j^p(1+\log j)^B A(t)$, scaling the input costs a fixed factor for each $j$. For each $j$ take $O_k((j+1)/|D_N|)$ translations in $[-1,1]^k$ whose copies of $D_N$ miss less than $2^{-j}$ of the unit cube, by the argument in Theorem~\ref{gap}. Use the maximum of the corresponding translates of $j g_N$. Tile the cube by a fine partition into congruent subcubes and carry the entire translated pattern to each by the reciprocal subdivision factor, keeping portions outside the subcube. This makes all witnessing diameters less than $1/j$. The maximum over the tiles has support in $[-1,2]^k$, missed measure at most $2^{-j}$ and cost at most $C_j N^{1-p}$. Use this procedure with $N=N_j$ large enough to make the last bound at most $2^{-j}$.

The supremum over $j$ has finite $A$-integral and diverging averages except possibly on the null set $Z$ missed infinitely often. The sets used to define $Z$ do not depend on the shapes. For bounded open $O_j\subset(-1,2)^k$ containing $Z$ with $|O_j|A(j)<2^{-j}$, take also the maximum with $\sup_j j\ind_{O_j}$. Every point of $Z$ now admits arbitrarily small regions with averages at least $j$ for every $j$. Null modifications of infinite values leave all averages unchanged. Compact support and H\"older's inequality give finite native cost also below height one.
\end{proof}

In particular $p=\log(3/2)/\log(9/8)$ and $\beta_1=\beta_2=0$ give the planar order $t^p(1+\log t)^p$. The theorem also applies at $p=2$ and throughout $1<p<2$. For different leading powers, first group the factors having the largest power $p$. Each other factor is bounded by $Ct^s$ at the halo level for some $s<p$, so Theorem~\ref{lift} adds it without changing the order. Only the largest powers contribute to $B$ in \eqref{productrate}.

Projecting onto any nonempty subcollection of coordinates gives exactly the corresponding product. Every such projection is negative. To keep the original exponent $B$ with only $r\le k$ equal-power factors, one can instead give a single retained factor exponent $B-p(r-1)$ and all others exponent zero. This changes the basis and preserves the growth order.

\begin{corollary}[Simultaneous residual divergence]\label{tensorbaire}
Under the hypotheses of Theorem~\ref{product}, a residual subset of the positive cone of $L^A([-1,2]^k)$ has infinite upper derivative almost everywhere in the unit cube, simultaneously for all the stated products, with $A(t)=t^p(1+\log^+t)^B$.
\end{corollary}
\begin{proof}
We use the Luxemburg norm. The function $A$ is convex. For $t>1$, dividing $A^{\prime\prime}(t)$ by $t^{p-2}z^{B-2}$ with $z=1+\log t$ gives $p(p-1)z^2+(2p-1)Bz+B(B-1)$, at least $p(p-1)+2(p-1)B+B^2>0$. Below one $A(t)=t^p$ and its derivative jumps upwards or stays constant at one. It is doubling. Thus the cone is complete and convergence of the modular to zero implies norm convergence.

Use only the band pieces in the lower estimate for $g_N$. In each coordinate replace the dilation by $y_i\mapsto x_i+s_i(y_i-z_i)$ and average $s_i$ independently from $x_i/z_i$ to $x_i/z_i+b^{-4N}$. Each selected $y_i$ is less than $1/4$ for large $N$, and the original image coordinate is at least $c b^{-2N}$ since $x_i>b^{-N-1}$ and $ql_i\le N$. The coordinate changes by at most $b^{-4N}$ and the product stays above $b^{-4N}$ because the original product is at least $c b^{-2N}$. The lower average can therefore be taken above two by increasing the fixed constant. Changing variables in the scales as in \eqref{smooth} gives kernels bounded by $(2b^{4N})^k$ since $|y_i-z_i|\ge1/2$. Every pairing on a nonnegative function is at most the supremum of its averages through $x$ over the perturbed regions.

For each $j,N$ fix the translates and tiles in the proof above, taking the mesh fine enough also for the perturbed diameters. Require that the infimum of the transported pairings exceed $j$ over all the selected copies of $D_N$, their observers, and all good shapes at all permitted depths. This defines an open condition by the fixed kernel bound times the inverse tile volume. Its union over large $N$ is dense by adding the tiled maximum for $jg_N$ of cost at most $C_jN^{1-p}$. Intersect over $j$. For each member and each $j$ the missed measure is at most $2^{-j}$ for one choice of $N$, uniformly over the products. Summability gives a common set of full measure. Compact support gives finite native integral.
\end{proof}

\begin{remark}[Disjoint products with identical halos]
For $k\ge2$, partition the positive numbers into the dense cosets of the multiplicative group of positive rationals. In a fixed independent product keep only regions for which the ratio of the second to the first coordinate diameter belongs to one specified coset. Each resulting subfamily is invariant. A dilation in the second coordinate alone, about the observing coordinate and with factor arbitrarily close to one, attains a ratio in the chosen coset. It preserves membership of the observer and any strict diameter cutoff for sufficiently close factors. Continuity in measure on bounded sets gives convergence of the averages. Thus these continuum many pairwise disjoint subbases have identical extrema, exact halos and witnesses.
\end{remark}

\section{Superlinear halos of logarithmic order one}\label{near}

A different choice of widths removes the fixed lower power index. We now estimate the halo itself at selected heights. An upper envelope alone would not justify the cost at those heights. The construction here uses one sequence and survives every infinite restriction. Section~\ref{logline} gives a different construction for sharper growth prescriptions.

\begin{theorem}\label{slow}
For every $1/2\le\gamma<1$ there is a sequence of finite interval unions on the line such that every infinite subsequence generates an invariant density basis satisfying
\begin{equation}\label{slowrate}
 \log\!\big(\Phi(t)/t\big)\asymp (\log t)^\gamma\qquad(t\to\infty).
\end{equation}
The same bounds hold for its lifts by cubes in any fixed number of additional coordinates, either independent or coupled as in Theorem~\ref{lift}. One compactly supported nonnegative input on the line, extended in the new coordinates by a cube indicator, has finite native integral and infinite upper derivative throughout the unit cube for all these choices. The maximal operators are bounded on every $L^s$, $s>1$.
\end{theorem}

\begin{proof}
\emph{Uniform moments of varying order.}
Temporarily take arbitrary $w_0=1$, $0<w_{a+1}\le b^{-2}w_a$. Use the dyadic approximations in Section~\ref{application}, and set $v_a=(b^aw_a)^{-1}$ without prescribing $\Gamma$. The bands have length between $0.54w_a$ and $1.01w_a$, and $\sum b^aw_a\le3$. These bounds and $\rho_{m,0}<w_m/1000$ suffice for Sections~\ref{random}--\ref{moments}. In particular no lower bound on $w_{a+1}/w_a$ enters either proof. We will use exact dilations in place of \eqref{smooth}.

At coordinate $m$ impose the raw tests \eqref{raw} for at most $\max(3,m)$ positions with that order in the tolerance. This is a finite order at each step. For every integer $n\ge3$ a list restricted to $m\ge n$ now admits \eqref{norms} at both orders $3$ and $n$, with the \emph{same} weights, since Lemma~\ref{block} is independent of the order. The list and its weights are taken anew on this tail for the given $n$. At an active step $m\ge n$ the larger order only reduces the tolerance. Order three alone works on the whole sequence. More explicitly, at the step of coordinate $m$ the number of constant pieces and the height bound for order $n\le\max(3,m)$ are at most the corresponding bounds for the imposed order. Hence the absolute discrepancy tolerance for that order implies the one for $n$. In reverse deletion, later steps have already been removed and bare interval factors are covered by the same piece count. Earlier coordinates outside the list require no test of order $n$. Fix one resulting sequence.

We record the dependence on $n$. In \eqref{tuple} each slot costs at most an absolute factor, so its constant is bounded by $C^n$. The sum of earlier partner charges in \eqref{charge} costs at most $Cn$ per slot. The proof of the enlarged interval estimate gives
$\|M_w h\|_n\le Cw^{-1/n}\|h\|_n$ uniformly for $n\ge3$ (the distribution integral costs at most $Cn2^n/(n-1)$ before taking roots). Thus the last normalized inequality of Section~\ref{moments} reads
\[
 X^n\le\frac{n C^n}{|U|}\int_U(n+M_w H_a)^{n-1}\le n (C^\prime)^n(n+X)^{n-1}.
\]
Splitting at $X=n$ gives $X\le b^{C_0 n}$ for an absolute $C_0$. All these constants are independent of the widths and of the meshes. The probability estimates need no uniform rate in $n$.

\emph{A two-term bound.}
For all integers $A\ge n\ge3$, writing $n'=n/(n-1)$, there is an absolute $C_1$ such that for the line and any of the stated lifts to dimension $d$,
\begin{equation}\label{twopower}
 \Phi_d(t)\lesssim_d (b^{C_1 n+A}t)^{n'}+ b^{2A}w_A t^2\qquad(t>1).
\end{equation}
First work on the line with $m\ge n$. For $0<e=|E|/|U|\le1$ split the common mixture of Section~\ref{application} at band $A$. The early part costs at most $C b^{C_0n+A}e^{1/n'}$ by order $n$. For the other bands use order three and the first moment. The bounds before summation at $a=A+r$ are $C b^{A+r}w_{A+r}$ and $C b^{A+r}e^{2/3} w_{A+r}^{1/3}$. Use $w_{A+r}\le w_A b^{-2r}$. Their total costs at most
\[
 C b^A\sum_{r\ge0}\min\{w_A b^{-r},e^{2/3}w_A^{1/3}b^{r/3}\}
 \lesssim b^A\sqrt{w_A e}.
\]
Split at $b^{2r}=w_A/e$ if $e<w_A$ and use the first term throughout otherwise. Activity above $1/t$ forces at least one of the two bounds to exceed $1/(2t)$. The omitted indices $m<n$ add $O(b^nt)$ by interval comparison. For $e>1$ the bound is automatic. This proves \eqref{twopower} on the line.

For a cube lift let $h=M_\B^x\ind_E\le1$. The transverse cube maximal operator applied to $h$ dominates the product operator. Weak $(1,1)$ after truncation at $1/(2t)$ costs at most $C_d t\int_{h>1/(2t)}h$. A term $K u^{-r}|E|$ in the distribution of $h$ for $0<u<1$ contributes at most $C_d K t^r/(r-1)$ for $1<r\le2$, by layer cake. Thus the quadratic term has an order-independent constant, and a factor $n-1$ in the other term is absorbed by increasing $C_1$ once. This proof does not use a lower power bound for the unknown halo.

\emph{Widths.}
Let $\sigma=1/\gamma\in(1,2]$ and fix an integer $K_0\ge100(C_1+1)$. Take an integer $A_1\ge100$ sufficiently large, put $w_a=b^{-2a}$ for $a<A_1$, and recursively set
\[
 N_j=K_0 A_j,\quad D_j=\lceil K_0 A_j^\sigma/20\rceil,\quad
 A_{j+1}=A_j+2N_j,\qquad
 w_{A_j+h}=b^{-D_j-2h}\quad(0\le h<2N_j).
\]
Here $D_1\ge2A_1$ and $D_{j+1}-D_j\ge4N_j$ for all $j$ by taking $A_1$ large since $\sigma>1$. Thus the required ratios hold. Within a stage, $A_j\le a<(1+2K_0)A_j$ and $D_j\le-\log_b w_a<D_j+4K_0A_j$. Hence $-\log_b w_a\asymp a^\sigma$ with constants independent of $j$.

Take $n=A=\lceil C_2(\log_b t)^{1/\sigma}\rceil$ in \eqref{twopower} for large $t$. For $C_2$ sufficiently large the quadratic term is at most $t$. For the first term, $\log((b^{C_1 n+A}t)^{n\prime}/t)=O(n+(\log t)/n)=O((\log t)^\gamma)$. Conversely the one-band test gives $\Phi_d(Cv_a)\gtrsim_d1/w_a$ with a fixed $C$ for every $a$. This follows on the line from \eqref{mass} and on lifts by the large-cube test. The ratio $\Phi_d(t)/t$ is nondecreasing. Indeed for $t\ge t_0>1$ thin an active indicator on each incidence atom of a finite list by the factor $t_0/t$ and then exhaust. Choose $a=\lfloor c(\log_b t)^\gamma\rfloor$ with $c>0$ sufficiently small that $Cv_a\le t$. This gives $\Phi_d(t)/t\gtrsim_d b^a$ and proves \eqref{slowrate}. Finiteness implies density. For any $s>1$ bound the halo by $C_r t^r$ with $1<r<s$ and use the dyadic strong estimate in Theorem~\ref{lift}.

\emph{Cost at the heights actually used.}
For $a=A_j+h$, $N_j\le h<2N_j$, write $n=A=A_j$, $D=D_j$, $N=N_j$, $\theta=j/N$. Apply \eqref{twopower} at $t=\theta v_a>1$ for all large $j$. Multiplying by $w_a$ gives
\begin{equation}\label{slowcost}
 w_a\Phi_d(\theta v_a)\lesssim_d
 \theta^{n'} b^{\,C_1 n n'+(D-(n-2)h)/(n-1)}+\theta^2
 \lesssim_d b^{-N/2}+\theta^2 .
\end{equation}
Indeed $v_a=b^{D-n+h}$ and $b^{2n}w_n w_a v_a^2=1$. We have $D\le nN/20+1$ since $\sigma\le2$. Use also $n\ge100$, $C_1 n n^{\prime}\le N/50$ and $h\ge N$. Put
\[
 g_j=\max_{A_j+N_j\le a<A_j+2N_j}
       \frac{jv_a}{N_j}\ind_{(0,6w_a)} .
\]
Its native cost for the gauge $\Phi_d$ on the line is $O_d(N_j b^{-N_j/2}+j^2/N_j)$, summable in $j$. At every $x\in[1,2]$ and every $m\ge A_j+2N_j$ the dilation $s=x/z_m$ yields $\av_{sG_m}g_j\gtrsim j$ by \eqref{mass}. Take $f=\sup_{j,u}g_j\circ P_u^{-1}$ as in Section~\ref{common}. Tiling preserves the cost bound. Since $\Phi_d\ge{\rm id}$, the stage maxima are summable almost everywhere and a positive supremum is attained there. Hence the costs add as upper bounds even without continuity of the actual halo. Modify null values if needed. The same $f$ works in every dimension after multiplication by $\ind_{(-1,2)^{d-1}}$. The transverse averaging cubes can shrink with the line regions, and every infinite subsequence supplies all required late indices.
\end{proof}

Equation~\eqref{slowrate} compares logarithms. It gives neither a fixed leading coefficient in the exponent nor a halo comparable to $t(1+\log t)^\beta$. The latter grows more slowly than every order in \eqref{slowrate}. Theorem~\ref{endpoint} treats it separately.

\section{A negative basis with positive projections}\label{projections}

A projection can discard the information responsible for divergence. The next example does so in every direction simultaneously.

\begin{theorem}\label{blind}
For every $d\ge2$ and every $\Gamma$ satisfying \eqref{growth}, there is an invariant negative density basis of connected finite unions of open boxes in $\R^d$ with $\Phi\asymp\Gamma$. Every surjective linear image in dimension $1,\dots,d-1$ is the orbit of the corresponding image of $(0,1)^d$. In particular all these image bases differentiate $L^1_{\rm loc}$. The divergence witness can be chosen compactly supported with infinite upper derivative throughout $[0,1]^d$.
\end{theorem}

\begin{proof}
We give the modifications of Sections~\ref{random}--\ref{moments}. Constants may depend on $d,P,Q$ and the fixed moment order $n$. The main issue is that adding thin neighborhoods of faces may enlarge the union of a list by much more than their individual volumes suggest.

\emph{Shells and faces.}
Use \eqref{design}. Take dyadic $t_a$ with $t_0=1$ and $0.99w_a\le t_a^d\le1.01w_a$. Replace the bands by
\[
 I_{m,a}=(0,t_a)^d\setminus[0,t_{a+1}]^d\quad(a<m),\qquad
 I_{m,m}=(0,t_m)^d.
\]
Each shell is the union of $d$ boxes obtained by restricting one coordinate to $(t_{a+1},t_a)$. All their sides are at least $c_d w_a^{1/d}$ for a fixed $0<c_d<1$, since $w_{a+1}\le b^{-1}w_a$. Use a dyadic cubical grid aligned with these faces, with $\rho_{m,0}<c_d w_m/(1000d)$. Pair adjacent children along the first axis in each parent. The surviving open cells after $d_a=m-a$ tests form the core $G_m$ on the shell, with the terminal cube uncut. We retain the notation $f_{m,a}$ for the normalized core indicators.

Let $F_m$ consist of the closed surviving final cells (including the closed terminal cube), all faces of all initial cubes and the faces of all children at every test of an active surviving parent, including the faces of children which fail that test. No new faces are inserted inside a failed cell. The initial grid of faces is connected since $d\ge2$. Each new grid of faces is connected to its parent boundary and each final cell touches this set. Thus $F_m$ is connected and $|F_m\setminus G_m|=0$. Put
\[
 V_m=(0,1)^d\cap\{y:\operatorname{dist}_\infty(y,F_m)<\eps_m\},\qquad
 0<\eps_m<\lambda_m\rho_{m,m}/100,\qquad
 |V_m\setminus G_m|\le b^{-mP/(P-1)} .
\]
Such a choice is possible by continuity from above. These are connected finite unions of open boxes. Indeed intersecting closed pieces have overlapping open neighborhoods even after clipping to the cube. The interior collar of the entire cube boundary belongs to $V_m$.

\emph{Existence of the masks.}
Fix $n>P/(P-1)$. Use the same constants as in Section~\ref{stop} except for $\lambda_m\le\tau/(C_d Mm)$ with $C_d$ sufficiently large. Balance gives \eqref{balance} with volumes and hence \eqref{mass} for the cores, apart from the one-dimensional location statement. In particular every initial cell in the outer shell contains surviving points. For \eqref{stopped} integrate on $[0,3]^d$ and take parameters in $[0,1]^d\times[1,2]$. Group by inverse cells. The covariance and drift calculation is unchanged. Changing one pair affects volume $O_d(M\rho^d)$, with $O(\rho^{-d})$ pairs. Rounding the parameters to mesh $\rho^2$ moves $O_d(M/\rho)$ coordinate planes by $O_d(\rho^2)$ in this bounded domain. Thus the rounding error is $O_d(M\rho)$ and the exponential tail at fixed tolerance is at most $2\exp(-c/\rho^d)$. It dominates the polynomial number of rounded lists.

For \eqref{raw} test on boxes, using the maximum norm for the translation component of $d(T,S)$. After normalization the earlier factors are constant on at most
\[
 B_d=\left(1+4n+2n\sum_{(m',i)<(m,j)}(1+\rho_{m',i}^{-1})\right)^d
\]
boxes. This count includes the coordinate planes forming the shells. The required tolerance is $2^{-m-j}\sigma^d/(B_d b^{nm})$. The change in \eqref{disc} is then at most $L_*^d 2^{-m-j}\sigma^d$. For two active positions sharing a pair one has $\|(s-1)y+v\|_\infty\le2s\rho$ after normalizing by the larger. Thus $1-s\ge\lambda_m\sigma/32$ for sufficiently small $\rho$. A single coordinate confines the collision set to a strip of width at most $128\rho/(\lambda_m\sigma)$ in the unit cube. Its volume tends to zero, and rescaling to the largest active map can only decrease it. The pair sensitivities are $O_{n,d}(\rho^d)$ and the rounding error is $O_{n,d}(\rho)$ by the same plane count. The finite nets and conditional union bounds of Section~\ref{products} therefore give all required masks.

\emph{Control of the enlarged output.}
In Lemma~\ref{block} take $V=|\bigcup_{T\in F} TV_m|$ in normalized coordinates. The greedy measure and the bound $12/s$ are unchanged in the $(d+1)$-dimensional parameter space. We prove $V\lesssim_{d,Q} s$ for the enlarged union. The initial integral is $O_{d,Q}(A_0s)$ since
\[
 \sum_{a=0}^m b^a |I_{m,a}|\lesssim_d\sum_{a=0}^m v_a^{-1}
 \le (1-b^{-1/(Q-1)})^{-1}.
\]
The dependence on $Q$ matters even for a single map. On all of $[0,3]^d$, even when an inverse is just outside the unit cube, exclude inverse strips of width $5r_j$ about the level-$j$ planes of all added maps. Their total volume is at most $C_d Mm\lambda_m\le\tau$. Assume $s<1/2$.

For a remaining point $z=T_x y$ with $y\in V_m$, write $s_j=\eta(B(x,r_j))$. Then $\sum b^js_j\ge1/2$. Let $J$ be the last index with $s_J>0$. An added map at distance at most $r_J$ has inverse at $z$ within $2r_J$ of $y$. Thus $y$ is more than $3r_J$ from every level-$J$ plane. A point of $F_m$ within $\eps_m$ of $y$ lies inside the same open level-$J$ cell since $\eps_m<r_J/100$. The shell boundaries lie on level-$J$ planes, so $y$ lies in one of the bands, say $a$. This cell has survived through $h=\min(J,d_a)$ tests. Indeed no point of $F_m$ strictly inside a cell failed by time $h$ could have been inserted at any later stage, and faces up to time $h$ lie on level-$J$ planes.

At each $j\le h$ the additions counted by $s_j$ share the band and all successful cells through step $j$, by the same strip argument at that level. When $d_a=0$ the initial weights already stop. For $d_a>0$, if $J<d_a$ then all later $s_j$ vanish. If $J\ge d_a>0$ the tail beyond $d_a$ is at most $3b^m s_{d_a}$, which is at most $3b^a\sum_{j\le d_a} b^j s_j$. Hence for $h>0$ we have $b^a\sum_{j=1}^h b^j s_j\ge1/8$. The reciprocal sum in Lemma~\ref{block} through $h$ forces stopping. This proves $V\lesssim_{d,Q} s$ and consequently \eqref{ball} for the full output.

\emph{Core moments and halo.}
Use the core functions in \eqref{tuple}, take $r=w_a^{1/d}L_1$ and let $J$ be the cube of side $20r$ centered at the center of $T_1(0,t_a)^d$. The prefactor is now $r^d$. Take the first crossing threshold $c_d r/(128d)$, decreasing $c_d$ if needed before choosing the meshes. At a first-test crossing use a shell box containing the common point, with sides at least $c_d r$. It is a union of initial grid cells up to null faces by the choice of mesh. At a later crossing the parent is a surviving cube of side at least the threshold. A parent of side at most $r$ lies in $J$ and \eqref{balance} applies. In a larger parent, or in the first shell box, take a subcube of side $c_d r/2$ within maximum distance $r$ of the point. Whole child pairs occupy a fixed fraction of it, since the lost boundary layers have total relative volume at most $4d L_i\rho_{m_i,k_i}/(c_d r/2)$. Apply balance to the surviving children. In the absence of a crossing the final cell or terminal cube gives the same lower bound by intersection with $J$. This proves \eqref{local}. The remaining multipliers are removed in exactly the order of Section~\ref{moments}, with total error $O_d(r^d)$ before restoring constants. The last omitted partner charge is unchanged.

Group translations in $D(k+[0,1)^d)$, $k\in\mathbb Z^d$. Assign points of the union $U$ of the $TV_m$ and use weights $\omega_T=W_B\mu_B(T)/L_T^d$. In \eqref{charge} only boundedly many neighboring blocks contribute, with $W_B/D^d\le V$. The concentric enlargement factor for cubes is $10w_a^{-1/d}$, with weak $(1,1)$ constant $O_d(w_a^{-1})$. Thus the summation gives \eqref{norms} for the core functions with $|U|$ the enlarged volume. In particular \eqref{weakmix} controls the entire union of regions for which $\av_{TG_m}\ind_E>1/(2t)$.

Every remaining active $TV_m$ satisfies
\[
 c b^{-m} L_T^d/t\le |E\cap T(V_m\setminus G_m)|
 \le b^{-mP/(P-1)} L_T^d .
\]
Hence $b^m\lesssim t^{P-1}$, and on the enclosing cube the indicator has average $\gtrsim t^{-P}$. Weak $(1,1)$ for cubes bounds the union of all these regions at once by $O(t^P)|E|$. This gives the required upper halo estimate.

\emph{Lower estimates and projections.}
Fix a closed axis-parallel cube $Q_*$ of positive side strictly inside the outer shell. Each $x\in Q_*$ belongs to the closure of an initial cell in the outer shell. Choose a surviving point $z\in G_m$ in this cell, so $\|x-z\|_\infty\le\rho_{m,0}<t_m$. In $x-z+V_m$ each translated core band lies in $J_a=[-2t_a,2t_a]^d$ and has relative mass $\gtrsim1/v_a$. Testing on $J_a$ yields the lower halo estimate as in Section~\ref{application}. The function $\max_{N\le a<2N}(A v_a/N)\ind_{J_a}$ costs $O_d(A^P N^{1-P})$ for $N$ as in \eqref{small} and has averages $\gtrsim A$ throughout $Q_*$ for every $m\ge2N$. At stage $j$ choose $A$ to exceed the desired average $j$ after the implicit constant, then $N$ to make the cost summable. Map $Q_*$ to each tile of a fine partition of $[0,1]^d$ by congruent cubes. Keep the whole transformed input and take maxima. The total cost increases by at most $1/|Q_*|$ and the witnessing diameters can be made less than $1/j$. Take the supremum of the stage maxima, redefining infinite values on a null set. The resulting witness works for every infinite selection.

Finally, every fiber through a point of the open unit cube in a nonzero kernel direction approaches its boundary inside the cube and therefore meets the collar. Each proper linear image of $V_m$ equals the image of the open cube. A single bounded open shape of positive volume gives an $L^1_{\rm loc}$ differentiation basis by ball comparison.
\end{proof}

\begin{corollary}[Analytic boundaries and holes]\label{analytic}
The negative basis in Theorem~\ref{blind} can instead be generated by domains diffeomorphic to a ball and having real analytic boundaries, retaining positivity of all proper linear images. After this construction one can also prescribe any finite number of disjoint closed interior balls to be removed at each stage, choosing their radii sufficiently small.
\end{corollary}
\begin{proof}
We first justify the approximation in volume. In a bounded connected open set $V\subset\R^d$, $d\ge2$, choose finitely many pairwise disjoint compact balls in $V$ covering all but an arbitrarily small volume by Vitali covering. There is a smooth domain diffeomorphic to a ball, compactly contained in $V$ and containing those balls in its interior. To see this, move their centers one at a time to distinct new points in a small ball compactly contained in $V$ and avoiding the original centers. Paths can avoid all other current centers, since removing finitely many points preserves path connectedness. Subdivide polygonal paths and use flows of constant vector fields cut off to small neighborhoods of the segments. The inverse image of the small ball under the resulting diffeomorphism contains neighborhoods of all the centers. Enlarge these neighborhoods to contain the chosen compact balls by smooth radial diffeomorphisms supported in slightly larger, mutually disjoint balls inside $V$.

Take a smooth defining function equal to signed distance near the boundary, negative inside and a positive constant outside a compact neighborhood. Such a function is obtained by smoothly flattening the signed distance within a tubular collar on each side. Gaussian convolutions converge uniformly with their first derivatives. A sufficiently close convolution retains both signs away from the collar and has strictly positive outward normal derivative on each short normal segment. Its zero set is a smooth normal graph over the old boundary and is smoothly isotopic to it by moving along the normals. As an embedded hypersurface the zero set is real analytic by the analytic implicit function theorem. Its interior still contains the retained balls and lies in $V$. Tiny interior closed balls may then be removed, with arbitrarily small total volume.

Apply this to $V_m$ and call the result $W_m$. Choose the loss smaller than half the core mass of each band and half the surviving mass in every initial cell, and also smaller than $c_d'\eps_m^d$ for sufficiently small $c_d'>0$. All these tests are finite for each $m$. The halo upper bound follows from inclusion, $|W_m|\ge|V_m|/2$ (impose this also), and doubling of $\Gamma$. For each initial cell in the outer shell choose the nearby point $z$ in its intersection with $W_m\cap G_m$. In every band use the retained pieces $W_m\cap G_m\cap I_{m,a}$, each with at least half its previous core volume. This preserves both lower estimates on $Q_*$.

For an orthogonal projection $\pi$ of rank $l$, take any point of $\pi((1/4,3/4)^d)$. Its fiber passes from the central cube to the boundary. At distance $\eps_m/2$ from the boundary in maximum norm the fiber contains a Euclidean $(d-l)$-ball of radius $\eps_m/4$ inside the collar. A missed projected point therefore costs at least $c_d\eps_m^{d-l}$ of removed fiber volume. By Fubini
\[
 |\pi((1/4,3/4)^d)\setminus\pi W_m|
 \le C_d\eps_m^{-(d-l)} |V_m\setminus W_m|.
\]
The central image contains a ball of radius $1/4$, so all the images have volume bounded below and diameter bounded above. Ball comparison proves positivity. Any surjection is such an orthogonal projection followed by a fixed linear isomorphism.
\end{proof}

\begin{remark}[Null perforations and disjoint families]\label{null}
In any invariant basis one can replace each generating open set by its difference with a relatively closed null subset, for instance a compact null Cantor set inside it. This preserves both extrema at every strict diameter cutoff. In either direction approximate an observing point by points of the smaller region and translate to put those points at the observer, using continuity of local integrals under translation. Diameters agree by density. In particular one can form $\cc$ pairwise disjoint negative bases with the same exact halo and witnesses. Start with the canonical family in Theorem~\ref{card}. On each distinct orbit choose a representative $S$ and distinct points $y_\alpha(S)$ for $\alpha<\cc$. For each $\alpha$ use just the orbits of the $S\setminus\{y_\alpha(S)\}$. Canonical recovery and triviality of the stabilizer prove disjointness. For a good sequence as in Theorem~\ref{main} with one representative per distinct orbit, a further source of distinct subbases is the family of infinite paths of a binary tree after indexing distinct orbits by finite binary strings. Distinct paths share only finitely many orbits. Each path retains the prescribed growth and the common witness.
\end{remark}

\begin{proposition}[Failure of unrestricted sectioning]
\label{sections}The basis in Theorem~\ref{blind} can be chosen so that on \emph{every} proper affine plane of positive dimension the family of all nonempty sections fails to be a density basis. Connectedness and the exact projected cube orbits are preserved.
\end{proposition}
\begin{proof}
Write $Q=(-1,1)^d$. Adjoin the orbits of the connected sets
\[
 \big(Q\setminus (1-\eps)\overline Q\big)\ \cup\
 \{x\in Q:x_j>1/2,\ |x_i|<1/(4d)\text{ for all }i\ne j\},
 \qquad 1\le j\le d,\quad \eps=2^{-m},\ m\ge1.
\]
These are finite box unions of uniformly positive volume. Ball comparison preserves the halo order and the witness, and the boundary collar gives precisely the same projected orbits.

Fix a linear $l$-plane $E$, $1\le l<d$. Taking the trace of orthogonal projection onto $E^\perp$ gives a $j$ with $\operatorname{dist}(e_j,E)\ge1/\sqrt d$. The second set misses $E$ since the other coordinates together have norm less than $1/(4\sqrt d)$. Put $U=Q\cap E$. On any translate of $E$ we therefore have every translate and positive dilate of the shell $A=U\setminus(1-\eps)\overline U$.

The polytope $\overline U$ has at most $2d$ facets. Choose a facet $F$ with $|\operatorname{conv}(0,F)|\ge |U|/(2d)$ in $l$-volume. The sector $\bigcup_{1-\eps<r<1}rF$ occupies at least $1/(2d)$ of the shell. Fix $a\in F$. Dilation about $a$ by $1/2<s<1$ sends this sector into $A$, by the supporting linear functional of $F$ and convexity. The opposite patch $-rF$, $r=1-\eps/2$, sweeps under these dilations a truncated cone of volume
\[
 (1-2^{-l})(1+r)r^{l-1}|\operatorname{conv}(0,F)|\gtrsim_d |U|.
\]
Indeed its base area scales by $r^{l-1}$ and its altitude from $a$ by $1+r$. The formula also holds for $l=1$. Testing on $A$ of measure $(1-(1-\eps)^l)|U|$ gives infinite halo at $4d$ as $\eps\downarrow0$. The section family is invariant within the plane, so Section~\ref{dual} gives failure of density.
\end{proof}

\begin{theorem}[Sharp rearrangement threshold]\label{sharp}
For the examples of Theorems~\ref{main} and \ref{blind}, Corollary~\ref{analytic} and Proposition~\ref{sections}, and their cube lifts in Theorem~\ref{lift}, the largest differentiated rearrangement-invariant class of integrable functions on a unit cube, with zero extension and membership depending only on the distribution of the absolute value, is determined by
\begin{equation}\label{lorentz}
 \int_0^1 f^*(s)\,dH(s)<\infty,\qquad H(s)=1/\Gamma^{-1}(1/s),\quad H(0)=0 .
\end{equation}
For each nonnegative integrable rearrangement outside this class there is an equimeasurable realization with infinite upper derivative throughout the open unit cube. Here $f^*$ is the decreasing rearrangement of $|f|$. For powers the threshold is $L^{p,1}$.
\end{theorem}
\begin{proof}
The halo upper bound gives, for $0<|E|=s\le1$ and a unit cube $Q$,
\[
 \int_Q M_\B\ind_E\le\int_0^1\min\{1,Cs\Gamma(1/u)\}\,du\lesssim H(s).
\]
Split at $H(s)$ and use $s\Gamma(1/u)\le (H(s)/u)^P$ above the split. Layer cake gives the corresponding bound by \eqref{lorentz} for $f$, since $\int_0^\infty H(|\{|f|>t\}|)\,dt=\int f^*\,dH$. The rearrangements of $|f|\ind_{\{|f|>M\}}$ are bounded by $f^*$ and vanish at each fixed $s>0$ for large $M$. Thus the tails have vanishing integral in \eqref{lorentz}, so truncation and differentiation of bounded inputs suffice.

For necessity take a nonnegative decreasing integrable rearrangement $h$ on $(0,1)$, right-continuous there and set to zero elsewhere, with $\int h\,dH=\infty$. For every fixed $D>0$,
\[
 \sum_{a\ge1}v_a^{-1}h(Dw_a)=\infty .
\]
Indeed integration on $[w_{a+1},w_a]$ costs at most $h(w_{a+1})/v_a$ since $H(w_a)=1/v_a$. Shift the index by a fixed number so $Dw_{a+c}< w_{a+1}$, using the bounded ratios of successive $v_a$.

Use the observation cube $Q_*=[1,2]$ on the line and the cube from Theorem~\ref{blind} in higher dimensions. On the line use $(x/z_m)G_m$ and in higher dimensions use $x-z+V_m$ or its retained variant. In either case the copies through each observer have bounded diameter and disjoint pieces of relative mass $\gtrsim1/v_a$ inside $\{\|y\|_\infty^d\le C_d w_a\}$ for all $a<m$ at every good depth $m$. At stage $j$ map $Q_*$ onto each tile of a partition of the unit cube of mesh tending to zero. Carry along the profile $h(D_j\|y\|_\infty^d)$, with $D_j=2^{d+j}/|Q_*|$, by the same maps. Restrict to the unit cube. The stage maximum has distribution at most $2^{-j}$ times that of $h$ by the volume of a centered cube and the sum of the tiling Jacobians. At every interior point, for all sufficiently fine stages the full observing regions lie inside the unit cube. The displayed series with $D=C_d D_j$ permits averages above $j$ by taking $m$ large enough within any infinite selection. Their diameters tend to zero.

Thus the supremum $v$ over stages has $v^*\le h$ and is finite almost everywhere. Redefine it to be zero where it is infinite. This leaves all the averages unchanged. For $r\ge0$ put $p(r)=|\{v>r\}|$ and $m(r)=|\{v=r\}|$. On each of the countably many sets $\{v=r\}$ of positive measure choose a variable $Z$ uniform for normalized volume there, using nonatomicity. Set $Z=0$ elsewhere and $U=p(v)+Z m(v)$. At any $s\in(0,1)$ with $r=v^*(s)$ one has $p(r)\le s\le p(r)+m(r)$. On $\{v>r\}$ the rank is at most $p(r)$ and on $\{v<r\}$ it is at least $p(r)+m(r)$. Splitting the tie interval gives $|\{U<s\}|\le s\le|\{U\le s\}|$, hence uniformity by taking one-sided limits. Comparing $\{v>r\}$ and $\{U<p(r)\}$ for all rational $r\ge0$ gives $v=v^*(U)$ almost everywhere. Then $h(U)\ge v$ almost everywhere has exactly the given distribution. For cube lifts extend this function constantly on the transverse unit cube and shrink the transverse cubes inside it at every interior observer. This preserves the distribution and the required averages.
\end{proof}

\section{The exact logarithmic boundary on the line}\label{logline}

Write $L_+(t)=1+\log^+t$ with $L_+(0)=1$. In this section the exponent is fixed and the basis is invariant under all translations and positive dilations.

\begin{theorem}[Logarithmic halos on the line]\label{endpoint}
For $\beta>0$ the following assertions are equivalent.
\begin{enumerate}
\item There exists an invariant density basis on the line with halo comparable to $tL_+(t)^\beta$ for $t>1$.
\item There is such a basis of finite unions of bounded open intervals for which a compactly supported $f\ge0$ satisfies
\[
 \int fL_+(f)^\beta<\infty,\qquad
 \oD_\B f(x)=\infty\quad\text{for every }x\in[0,1].
\]
\item $\beta\ge1$.
\end{enumerate}
At $\beta=0$ every basis with the stated halo bound differentiates $L^1$. For $\beta<0$ even the upper bound is impossible since $\Phi_\B(t)\ge t$.
\end{theorem}

The obstruction below uses random copies of a single thin set. The construction for $\beta\ge1$ uses several prototypes at each stage. The relative masses on the same small sets vary from row to row. A single indicator threshold requires close control of only one of these sets. A function using all the corresponding heights gains a harmonic sum.

\subsection{A necessary lower bound}
\begin{proposition}\label{poisson}
If $\sup_{G\in\B}\diam(G)/|G|=\infty$ for an invariant density basis on the line, then
\[
 \frac{\Phi_\B(t)}t\gtrsim\frac{\log t}{\log\log t}
 \qquad(t\text{ sufficiently large}).
\]
\end{proposition}
\begin{proof}
Take normalized $G\subset(0,1)$ with $\inf G=0$, $\sup G=1$ and $\delta=|G|\to0$. The normalized masses of intervals of length at most $r$ tend to zero as $r\downarrow0$, uniformly over these shapes. Otherwise some such intervals carry fraction $\eta>0$. Dilation about the midpoint by factors in $(1/2,1)$ keeps that fraction inside the interval while points near a far endpoint sweep length approaching at least $1/4$. This contradicts finiteness of $\Phi_\B(2/\eta)$.

Independently sample $m=\lfloor 16/(3\delta)\rfloor$ copies $R_i=u_i+s_iG$ with independent uniform $u_i\in[0,8]$, $s_i\in[1,2]$. On $[2,8]$ each point is hit with probability $p=3\delta/16$. Two points in $[2,8]$ at distance $d>0$ are hit together with probability
\[
 q(d)=\tfrac18\int_1^2 s\,|G\cap(G+d/s)|\,ds\le C\delta^2/d ,
\]
by substitution and the integral of the autocorrelation. For fixed $k\ge2$ put
$E=\{x\in[2,8]:\sum_i\ind_{R_i}(x)\ge k\}$ and let $a_j=\Prob\{\operatorname{Poisson}(1)\ge j\}$. Then $\E|E|\to 6a_k$.

Condition on $(u_i,s_i)$ with $2\le u_i\le6$. Then $R_i\subset[2,8]$. The mean of $Z_i=\av_{R_i}\ind_E$ is $\Prob\{\operatorname{Bin}(m-1,p)\ge k-1\}$, which tends to $a_{k-1}$ since $p\to0$ and $mp\to1$. Its conditional variance tends to zero uniformly in such copies. Indeed for $d\ge\sqrt\delta$ the total variation distance of the pair of hit bits of another copy from two independent bits is $2|q(d)-p^2|$. For $m-1$ independent copies the distance is at most the sum of these bounds, hence $O(\sqrt\delta)$. This bounds the covariance of the two threshold events. Closer pairs have vanishing normalized product measure by uniform nonconcentration. Integrating proves the assertion.

The expected sum of lengths of these interior copies with $Z_i\le a_{k-1}/2$ is therefore $o(1)$, since $m\delta=O(1)$. All copies meeting $[4,6]$ have interior translations. The expected covered length there tends to $2(1-e^{-1})$. Apply the halo inequality to $E$ in each realization and take expectations. It follows that
\[
 \Phi_\B(t_k)\gtrsim 1/a_k,\qquad t_k=2/a_{k-1}.
\]
Here the constants are independent of $k$ since the limit in $\delta$ was taken first. Now $k a_k\le a_{k-1}$, and $\log t_{k+1}\asymp k\log k$ by the Poisson series. Monotonicity of $\Phi(t)/t$ by thinning gives the assertion between consecutive $t_k$.
\end{proof}

Together with \eqref{linear} this proves the necessary condition and the assertion at zero in Theorem~\ref{endpoint}. We prove sufficiency in the remainder of the section.

\subsection{Several prototypes at each stage}\label{stage}
Fix $\beta\ge1$ and keep $b=3/2$. We construct two countable families separately. In the first, let $N$ increase through powers of two starting at two, one value per stage. Use $N$ rows $1\le i\le N$ and $N$ columns $1\le j\le N$. Put $D=\lceil\log_b N\rceil$ and take large integer lengths $\ell_j$, in increasing order across all columns and stages of this family. They can be chosen successively so that
\begin{equation}\label{gaps}
 \ell_j\ge100,\qquad N\ell_j^\beta\le b^{\ell_j/12},\qquad
 \ell_{\rm next}>4N^{1/\beta}\ell_j .
\end{equation}
In the last inequality $N$ belongs to the earlier column. Increase the lengths as needed so $\ell_j^\beta\ge b^{D+2}$ and $\ell_{\rm next}\ge 2\ell_j$. The second family has $N=1$, $D=0$ at every stage and one column of length $2^k$ per stage, for all sufficiently large $k$. Only the gap condition between columns is waived in this second family.

Within a stage set
\[
 d_{ij}=1+((i-j)\bmod N),\qquad
 a_{ij}=\left\lfloor\log_b\frac{N\ell_j^\beta}{d_{ij}}\right\rfloor,\qquad
 M=1+\max_{i,j}a_{ij},\quad B=b^M .
\]
Thus $a_{ij}>D$ and each row and column of $(d_{ij})$ is a permutation of $1,\ldots,N$. Stage indices are suppressed.

Use a sequence of successively finer nested dyadic grids on $(0,1)$ and fresh paired masks as in Section~\ref{random}. A mask also denotes its set of ones. Use the following order, completing one stage before the next.
\begin{enumerate}
\item For $1\le h\le D$ choose a common mask $S_h$ and then the private masks $X_{i,h}$ for all rows in order.
\item For each column in order choose $\ell_j$ common masks $Y_{j,l}$, $1\le l\le\ell_j$.
\item For $D<h\le M$ choose the private masks $X_{i,h}$ for all rows in order.
\end{enumerate}
Write $S=\bigcap_{h\le D}S_h$, $Y_j=\bigcap_lY_{j,l}$, $E_j=S\cap Y_j$, $X_{i,>a}=\bigcap_{a<h\le M}X_{i,h}$, $P_i=\bigcap_{h\le D} X_{i,h}$. Empty intersections are the unit interval. Use the prototypes
\begin{equation}\label{rows}
 G_i=X_{i,>0}\ \cup\ \bigcup_{j=1}^N(E_j\cap X_{i,>a_{ij}}).
\end{equation}
Throughout, unions and intersections are taken using open cell interiors, with grid boundaries immaterial to integrals. For a lower bound we always use points in open surviving cells.

\paragraph{Mesh requirements.}
Number the mask steps globally by $p=1,2,\ldots$ within each family. Make each mesh less than $1/1000$ of the preceding mesh, starting from one. In each immediate parent require the raw fraction $b^{-1}(1\pm 2^{-p-4})$. It follows by conditioning successively on cells that any subsequence of $k$ masks occupies a fraction comparable to $b^{-k}$ in every cell of an earlier grid, with absolute constants. In particular
\begin{equation}\label{rowmass}
 |E_j|\asymp b^{-D-\ell_j},\qquad
 B|G_i|\asymp1,\qquad
 B|E_j\cap X_{i,>a_{ij}}|\asymp b^{a_{ij}} |E_j|,\qquad
 |\textstyle\bigcup_i P_i|\gtrsim1 .
\end{equation}
For the second bound use $\sum_j b^{a_{ij}}|E_j|\lesssim\sum_j\ell_j^\beta b^{-\ell_j}\lesssim1$. For the last use $|P_i|\asymp b^{-D}$ and $|P_i\cap P_{i'}|\lesssim b^{-2D}$ for $i\ne i'$, then Cauchy--Schwarz.

For row $i$ let $\rho_{i,h}$ be its private mesh at $h$, with $\rho_{i,0}=1$. Before the stage fix a sufficiently small $\lambda>0$ as specified below. Put $\rho_*=\min_i\rho_{i,D}$. At a private step $h$ impose the product test of Section~\ref{products} for active maps with separations at least $\lambda\rho_{i,h-1}/16$. At a column step impose it with separation $\lambda\rho_*/16$. The permitted order at all these steps is $n_*=\lceil 10B\rceil$. If the immediately preceding global mesh is $\sigma_p$, require a discrepancy at most
\begin{equation}\label{newdisc}
 2^{-p} L_* \sigma_p
\end{equation}
in the product integral when all kept multipliers $bX$ or $bY$ of this step are removed, with $L_*$ the largest active scale. Factors consist of a transformed unit interval indicator times any subset of earlier normalized masks on that map. This holds by exactly the raw interval test \eqref{raw} with tolerance $2^{-p}\sigma_p/(K_p b^{p n_*})$, where $K_p=1+2n_*+2n_*\sum_{q<p}(1+\rho_q^{-1})$ bounds the number of constant pieces and $\rho_q$ is the global mesh at step $q$. Both the separation and tolerance are fixed before choosing the next mesh. Indeed at step $p$ any one slot uses at most $p-1$ earlier multipliers. The earlier product is therefore bounded by $b^{p n_*}$ and has at most $K_p$ constant pieces on the normalized interval. The proof of \eqref{raw} applies for any fixed positive separation, since the exceptional length for a pair is bounded by a constant times the new mesh divided by the separation. Thus the tests allow arbitrary interleaving of rows and columns.

\subsection{One set of weights per list}\label{rowweights}
Use the blocks of Section~\ref{moments} separately for each stage and row, writing $D_0$ for the dyadic scale of a block to distinguish it from $D$. For each row we claim Lemma~\ref{block} for the whole set $G_i$ with radii $r_h=\lambda\rho_{i,h}$, $\tau=(\sum_{h=0}^M b^h)^{-1}$. All constants are uniform in the stage. We give the stopping details because the new pieces in \eqref{rows} skip some of the private tests.

For the same list of at most $K=\lceil1/\tau\rceil$ maps in normalized coordinates run the following separate stopped processes, using the rule of Section~\ref{stop}. The initial weight per eligible map is indicated in parentheses.
\begin{enumerate}
\item Use all private steps on $(0,1)$ ($A_0\tau$).
\item Use the first $D$ common steps $S_h$ on $(0,1)$ ($A_0\tau$), omitting this process if $D=0$.
\item For each $j$, start on $E_j$ ($A_0 b^{a_{ij}}\tau$) and use the private steps $h>a_{ij}$.
\end{enumerate}
Here $A_0=2000$. At each used step impose \eqref{stopped} with error $\tau/((N+2)M)$ for each process. These finitely many conditions are feasible jointly with balance and \eqref{newdisc}. At a fresh step, the incoming data of each process are functions only of earlier grids, and each has the same conditional drift and bounded differences as before. Use a union bound over processes, with no need for independence between them. At every step choose a refinement so the conditional probability of any failure at that step is less than $1/2$, uniformly over the finitely many earlier choices. Fix a successful array at that step and continue. The sum of the initial integrals for a list of mass $s$ is at most $C s(2+\sum_j b^{a_{ij}}|E_j|)\lesssim s$.

Use the greedy additions of Lemma~\ref{block} for the private radii. Omit strips about all grid endpoints of this stage under all added maps, using width $5\lambda$ times the corresponding mesh in inverse coordinates. For $J_0$ steps in the stage choose $\lambda\le\tau/(100K(J_0+1))$. This is known in advance and bounds the total loss by $\tau$. As before let $s<1/2$ and $s_h$ denote mass in the target parameter ball of radius $r_h$. Then $\sum_{h=1}^M b^h s_h\ge1/2$.

On the private part of \eqref{rows} the first process stops as before. On the piece of column $j$, put $a=a_{ij}$. At least one of the sums over $h\le D$, $D<h\le a$, $a<h\le M$ is at least $1/6$. In the first case the common process stops by reciprocal summation, because the mesh of $S_h$ precedes $\rho_{i,h}$ and every neighboring addition counted at $h$ shares its successful decisions through $h$. In the second case $3b^a s_{D+1}\ge1/6$. All these neighbors agree on $E_j$ since its grids precede $\rho_{i,D+1}$, so the column process stops initially. In the last case the same process stops by reciprocal summation over $h>a$. Indeed its incoming weight in the target cell at $h$ is at least $A_0 b^{h-1}s_h$ times the previous product of boosts. Summing as in Lemma~\ref{block} gives a lower bound $\kappa A_0/(6b(1+\kappa))>1$ for the reciprocal decrease in either summation case. Let $V$ be the normalized union length and write $V_{\mathrm{fin}}^{(l)}$ for the final recorded function of process $l$. Every point of this union off the strips contributes $7/8$ in at least one process. There are at most $(N+2)M$ live or stopped steps across the processes, so
\[
 \tfrac78(V-\tau)\le\sum_l\int V_{\mathrm{fin}}^{(l)}
 \le Cs+\tau .
\]
Since $s\ge\tau$ for a nonempty block, this gives $V\lesssim s$ when $s<1/2$. For $s\ge1/2$ use $V\le3$. The restriction to atoms of potential at most six in Lemma~\ref{block} now gives \eqref{ball} for the whole row.

Assign the union $U$ of a finite list to its first covering blocks. Use precisely the weights $\omega_T$ of Section~\ref{moments}. Thus $\sum_T\omega_T L_T=|U|$ and
\begin{equation}\label{rowcharge}
 \sum_T\omega_T C(T,T')\lesssim1,\qquad
 C(T,T')=\sum_{h=1}^{M}b^h\ind_{\{d(T,T')<\lambda\rho_{i,h}/16\}}
\end{equation}
for maps in the same row and stage, with $C(T,T')=0$ otherwise. This is \eqref{charge}, since a contributing block has boundedly many possible scale and translation indices for a fixed $T'$.

\subsection{Moment bounds after selection}\label{pruned}
All lists below are finite and taken from one family at a time. Starting with the weights of \eqref{rowcharge}, we may discard maps of total weight $\sum\omega_T L_T\le |U|/2$, without renormalizing. Write $I_T=T(0,1)$ and let $J_T$ have the same center and length $20L_T$. If $H\ge0$ and $\int H\le K_1|U|$ with $K_1>0$, we may impose
\begin{equation}\label{pruning}
 \av_{J_T} H\le C_\eps K_1
\end{equation}
at a loss of at most $\eps |U|$ in weight. Indeed $J_T$ contains the whole assigned set of its block. The union of the assigned sets of blocks with even one bad map lies in the corresponding interval maximal level set. These sets are disjoint and their lengths are the total weights of their blocks. This proves \eqref{pruning}. We use at most three such tests together. All test functions are formed with the original weights before any maps are discarded. Each resulting moment estimate persists on a smaller selection by nonnegativity.

Here is a common rule for expanding moments. Take an integer $3\le n\le n_*$ in every participating stage. In each tuple place a map of smallest scale first at cost at most $n$, set $r=L_1$, $J=J_{T_1}$, and consider only products of positive integral. In each position consider a subsequence of the paired masks, in mesh order, with normalized multipliers $bX$ or $bY$. Let $k$ be the index in this subsequence of the first mesh with transformed length $<r/128$, or its full length if there is no crossing. Bound the first $k$ multipliers by $b$ each, keeping the transformed unit interval in every slot. For the unnormalized interval times the product of all normalized multipliers, denoted by $F_T$, the proof of \eqref{local} gives
\begin{equation}\label{prefix}
 b^k\lesssim\av_J F_T .
\end{equation}
Indeed the common point has distance at least $r$ to the ends of $J$. At a crossing use the preceding surviving cell, or the whole transformed unit interval at the first step. The children are still paired within this parent even when some intervening grids were skipped, since it is a union up to endpoints of complete immediate parents. Complete pairs in a subinterval of length $r/2$ and balance on the chosen subsequent steps give the estimate when the parent has length at least $r$. A shorter parent lies in $J$ and can be used in its entirety by balance. In the absence of a crossing the last cell has length at least $r/128$. For the first map $k=1$ whenever its sequence is nonempty.

For any further multipliers retained for integration, always enforce the separation of \eqref{newdisc} within each step. All other multipliers are bounded by $b$ and extracted. Reverse deletion of the kept multipliers then costs at most $2r$ for the remaining integral. Indeed the immediately preceding global mesh times the active scale is below $r/128$, since each active slot is past a crossing. The errors in \eqref{newdisc} sum to at most $r/128$ and the bare intersection has length at most $r$. This calculation is performed before restoring extracted constants, including any scalar attached to a slot.

\begin{lemma}[Private masks]\label{private}
Take an integer $3\le n\le \min_T n_*(T)$, where $n_*(T)$ is the order in the stage of $T$. Fix a common integer $0\le a<M$ in all participating stages and put $f_T=B\ind_{T X_{i,>a}}$, with $B,i$ from the map's own stage and row. There is a selection of at least half the weight for which
\[
 \left\|\sum_{\rm selected}\omega_T f_T\right\|_n
 \lesssim (b^a+n)|U|^{1/n}.
\]
\end{lemma}
\begin{proof}
Prune by \eqref{pruning} for $H=\sum\omega_T f_T$ with $K_1=C b^a$ by balance. Apply the common rule to the masks after $a$, using scalar $b^a$. At each private step after a slot's crossing, visit positions in tuple order. Omit a multiplier when too close to a previously kept map at that step. If a slot has $c\ge1$ omissions, the last is at a private level $h\ge a+k+c$. Its earlier partner contributes $b^{h-1}$ in \eqref{rowcharge}. Thus all extracted constants in this slot cost at most $b$ times that charge. With no omissions the price is at most $C\av_J f_T$ by \eqref{prefix}. The first slot costs $b^{a+1}$. Sum in reverse slot order, using $\av_J H\lesssim b^a$ and \eqref{rowcharge}. The integral of the $n$th power is bounded by
\[
 n C^n b^a |U| (b^a+n)^{n-1},
\]
as desired.
\end{proof}

\begin{lemma}[One common column]\label{column}
Fix one stage, an integer $3\le n\le n_*$ and one column $j$. Put $\ell=\ell_j$, $a_i=a_{ij}$, and allow arbitrary rows and maps of this stage. For
\[
 f_T=B\ind_{T(Y_j\cap X_{i,>a_i})}
\]
there is a selection of at least half the weight with
\begin{equation}\label{coldisplay}
 \left\|\sum_{\rm selected}\omega_T f_T\right\|_n
 \lesssim_\beta (n+\ell^\beta+n\ell^{\beta-1}) |U|^{1/n}.
\end{equation}
The common mask $S$ can be dropped in this upper estimate.
\end{lemma}
\begin{proof}
\emph{Selecting ranks.}
For each dyadic scale and translation block, combine the rows in the same normalized parameter coordinates. Subdivide the parameter rectangle into half-open squares of side $\lambda\rho_*/4$ using a fixed grid, clipping at the boundary. Within each square the weight $\sum\omega_T$ of any one row is at most $C_0/N$. Indeed for $D>0$ the square is contained in a ball of radius $r_D/2$ for that row, so use \eqref{ball}, $W_{\rm block}/D_0\le V$ and $b^D\ge N$. For $D=0$ the assertion follows from $V\le3$. Let $m$ be the sum over all rows of the weights $\omega_T$ in the square. For $m>0$ discard only the entries in that square whose row satisfies
\[
 d_{ij}<c N m .
\]
At most $cNm$ ranks are discarded. They carry at most $C_0 cm$ of this mass, so the loss in $\sum\omega_T L_T$ is at most $2C_0 c|U|$. Choose $c$ to make this at most $|U|/8$. For each retained entry $b^{a_i}\le N\ell^\beta/d_{ij}\le\ell^\beta/(cm)$. Hence the sum of $\omega_T b^{a_i}$ in the square is at most $\ell^\beta/c$. Since the relevant scales are comparable, a neighborhood $d(T,T')<\lambda\rho_*/16$ meets only boundedly many such squares across boundedly many blocks, as in \eqref{charge}. Thus for every fixed $T'$,
\begin{equation}\label{rank}
 \sum_{\rm selected:\, d(T,T')<\lambda\rho_*/16}\omega_T b^{a_i}\lesssim \ell^\beta .
\end{equation}
This selection is made for one column only. A row discarded in one square can still occur in any other square.

Prune also by \eqref{pruning} with loss at most $|U|/8$ each for the original sums
\[
 H=\sum_T\omega_T f_T,\quad H_0=\sum_T\omega_T\ind_{I_T},\qquad
 K_1=C N\ell^\beta b^{-\ell}\ \text{and}\ 1,\ \text{respectively}.
\]
The first bound follows by balance, even without $S$. These further deletions preserve \eqref{rank}.

\emph{Estimating a tuple.}
Use the common rule with the $\ell$ column masks followed by the private masks after $a_i$. Thus $f_T=b^{a_i-\ell}F_T$. Decide the private omissions first by the rule of Lemma~\ref{private}. Classify every slot as follows.
\begin{enumerate}
\item If it has $c'\ge1$ private omissions, extract all its column multipliers as well. Its total scalar is at most
$b^{a_i+(k-\ell)_++c'}$. The last omitted private step is at level $h\ge a_i+(k-\ell)_++c'$. Since $a_i\ge1$, its partner pays the whole scalar up to a factor $b$ by \eqref{rowcharge}. Keep the previously accepted private multipliers for reverse deletion.
\item If it has no private omission and $k\ge\ell/2$, extract all column multipliers. The scalar $b^{a_i+(k-\ell)_+}$ is at most $C b^{\ell/2}\av_J f_T$ by \eqref{prefix}.
\item For the other slots, in tuple order, choose a representative unless an earlier representative has distance less than $\lambda\rho_*/16$. A representative keeps all the column multipliers after its crossing. Its scalar is $b^{a_i+k-\ell}\le b^{-\ell/3}$ by \eqref{gaps} and $k<\ell/2$. A slot close to a representative extracts all its column multipliers and costs $b^{a_i}$.
\end{enumerate}
The first slot is a representative since its first crossing is at $k=1<\ell/2$ and it has no preceding partner. Classifying slots after the private omissions is legitimate because the later extraction of column factors leaves the kept private positions unchanged. At any private step the separation test refers only to those positions. Only representatives keep column multipliers, and they are separated even across rows. All kept private multipliers satisfy their own separation conditions. Thus the reverse deletion rule applies to the entire tuple.

\emph{Summation.}
Fix the pattern of the four types (private omission, large $k$, representative, or close to a representative), with $R$ representatives. Sum from the last slot back towards the first. A private omission costs $O(n)$ after summation over all possible earlier partners. A large $k$ costs at most $C b^{\ell/2}\av_J H\lesssim1$. A representative after the first costs at most $C b^{-\ell/3}\av_J H_0$ since $|I_T|\ge r$ and $I_T$ meets $I_{T_1}$, giving $\av_J\ind_{I_T}\ge1/20$. The last type costs $O(R\ell^\beta)$ by \eqref{rank} summed over the preceding representatives. For clarity, in a slot $s>1$ with a private omission the pointwise scalar bound is $b\sum_{u<s}C(T_s,T_u)$. For a slot close to a representative it is
\[
 b^{a_{i_s}}\sum_{\substack{u<s\\u\ {\rm representative}}}
    \ind_{\{d(T_s,T_u)<\lambda\rho_*/16\}},
\]
where $i_s$ is its row. These bounds and the two local average bounds depend only on the tuple through slot $s$. Apply them on tuples with positive integral first. One can then enlarge each backwards sum to all selected maps in that slot, since the bounds are nonnegative and contain all necessary partner or local average factors. The first slot contributes $\sum\omega_T L_T b^{-\ell/3}\le |U|b^{-\ell/3}$, including the length factor from reverse deletion. There are at most $4^n$ patterns, so the moment is at most
\[
 n C^n |U|\max_{1\le R\le n}
 b^{-\ell R/3}(1+n+R\ell^\beta)^{n-R}.
\]
After taking roots, $n^{1/n}\le2$ and the only term requiring optimization satisfies
\[
 R\ell^\beta b^{-\ell R/(3n)}\le \frac{3}{e\log b}\,n\ell^{\beta-1}.
\]
This proves \eqref{coldisplay} with constants independent of $N,\ell,n$ and the finite list.
\end{proof}

\subsection{Proof of the logarithmic halo bound}
Take the union of the full orbits of the prototypes in the two families. We estimate the two maximal operators separately and add their halo bounds. Every product expansion, selection and application of reverse deletion uses a single family's global grid order. Fix $t>1$. Write $L=1+\log_b t$, $a=\lfloor\log_b L^\beta\rfloor$ and $n=\lceil L\rceil+2$. For stages with $B\le 10b(2L)^\beta$ compare directly with enclosing intervals. By \eqref{rowmass} the union of all their active copies on a given indicator $\ind_E$ has length at most $C_\beta tL^\beta|E|$, using the interval weak $(1,1)$ estimate just once. On every remaining stage $M>a$ and $n\le n_*$. The use of $\beta\ge1$ here ensures that the required orders were imposed in advance.

For a map $T$ of a remaining row, activity implies
\[
 \frac{B}{L_T}\int_{TG_i}\ind_E>c_0/t
\]
for a fixed $c_0>0$ independent of the stage. Columns with $\ell_j>2L$ together contribute at most $C\sum_{\ell_j>2L}\ell_j^\beta b^{-\ell_j}<c_0/(2t)$ by \eqref{rowmass}, increasing the first permitted length if necessary. Indeed, writing $\ell_{\min}$ for the first permitted length, each summand is at most $b^{-11\ell_j/12}\le b^{-\ell_j/2}b^{-5\ell_j/12}$ by \eqref{gaps}. Here $b^{-\ell_j/2}<b^{-L}$, and the sum of $b^{-5\ell_j/12}$ is uniformly small for large $\ell_{\min}$ since the lengths are distinct integers. All pieces with $a_{ij}\le a$, together with the private part of the row, lie in the \emph{single} set $X_{i,>a}$. In the first family there is at most one column, over all stages, with both $\ell_j\le2L$ and $\max_i a_{ij}>a$. If a later length is also at most $2L$, \eqref{gaps} gives $N\ell_j^\beta\le L^\beta$ for the earlier column. In the second family every stage with $\ell_1\le2L$ has already been covered by interval comparison.

Separate the remaining maps of the exceptional stage, if present, from those of all other stages. This split depends only on the threshold and the stage labels. For either sublist compute the weights on its \emph{original output union} $U$ of copies of $G_i$. Use the private majorant of Lemma~\ref{private} on every map. On the exceptional stage add the column majorant of Lemma~\ref{column}. Denote the resulting function by $f_T$. Every active map now satisfies
\[
 L_T^{-1}\int_E f_T>c_0/(2t).
\]
Use a single selection on each sublist. Allow $|U|/8$ loss for the private pruning. On the exceptional stage allow another $|U|/8$ for each of the rank deletion and the two column pruning tests. The intersection retains at least half the weight. Both bounds hold there by nonnegativity, and $\ell\le2L$, $\beta\ge1$ imply $n+\ell^\beta+n\ell^{\beta-1}\lesssim_\beta L^\beta$, also at $\beta=1$. For a finite active list, H\"older gives
\[
 \frac{c_0|U|}{4t}\le\int_E\sum_{\rm selected}\omega_T f_T
 \le C_\beta L^\beta |U|^{1/n}|E|^{1-1/n}.
\]
Thus $|U|\lesssim_\beta t L^\beta|E|$ because $(tL^\beta)^{1/(n-1)}$ is bounded. Finite exhaustion proves the asserted upper bound, and hence density. The selection in \eqref{rank} depends on the threshold. A single set of weights valid at every threshold would be stronger.

\subsection{The matching lower bound and divergence}
Let $\rho$ be the mesh at the end of all column steps of the stage and $E_j^+$ the open $\rho$-neighborhood of $E_j$. Then $|E_j^+|\le3|E_j|$. For every $x\in P_i$ there is $z\in X_{i,>0}$ within $\rho$ of $x$, by balance in a cell of this grid contained in $P_i$ (use its closure at an endpoint). Thus $x-z+G_i$ contains $x$ and the translated column pieces lie inside $E_j^+$ simultaneously.

In the second family $P_1=(0,1)$, $|E_1|\asymp b^{-\ell_1}$ and $b^{a_{11}}\asymp\ell_1^\beta$. Testing on $E_1^+$ with $\ell_1=2^k$ gives
\[
 \Phi(t_k)\gtrsim b^{2^k},\qquad t_k=C b^{2^k}/(2^k)^\beta
\]
for sufficiently large fixed $C$. The ratio $\Phi(t_k)/t_k$ is at least a constant times $(2^k)^\beta$. For $t_k\le t<t_{k+1}$ use monotonicity of the ratio and $\log t_{k+1}\lesssim 2^k$. This gives the full lower bound, using $\Phi(t)\ge t$ on the initial bounded range.

In the first family set
\[
 g_N=\sum_{j=1}^N h_j\ind_{E_j^+},\qquad
 h_j=(N\ell_j^\beta |E_j|)^{-1},\qquad
 A(t)=tL_+(t)^\beta .
\]
The heights at least double successively by taking the gaps sufficiently large, and $L_+(h_j)\lesssim_\beta\ell_j$ by \eqref{rowmass}. Thus $g_N$ is at most twice its largest contributing height at each point, so
\[
 \int A(g_N)\lesssim_\beta\sum_j |E_j| h_j \ell_j^\beta=1 .
\]
On the other hand, through every $x\in P_i$ the copy just chosen satisfies
\begin{equation}\label{harmonicrows}
 \av_{x-z+G_i}g_N\gtrsim
 \sum_j h_j b^{a_{ij}}|E_j|\gtrsim\sum_{j=1}^N\frac1{d_{ij}}
 =\sum_{j=1}^N\frac1j .
\end{equation}
The use of a sum in $g_N$ makes this lower estimate valid even on overlapping pieces. By \eqref{rowmass} the output $\bigcup_iP_i$ has uniformly positive length.

For each integer $q\ge1$ use $O(q+1)$ translations in $[-1,1]$ to miss length below $2^{-q}$ in the unit interval, as in Theorem~\ref{gap}. Multiply $g_N$ by $Cq/\log N\le1$ to obtain averages above $q$. Take the maximum of the translated functions. Tile the unit interval with a fine uniform partition and transport the whole pattern to every tile, keeping the portions outside each tile. The maximum on the covered portion has witnessing diameters below $1/q$ and cost $O_\beta((q+1)q/\log N)$ by $A(\theta t)\le\theta A(t)$ for $0\le\theta\le1$. Choose $N=N(q)$ sufficiently large for summability. The supremum over $q$ has bounded support and infinite upper derivative except possibly on the null set missed infinitely often. As in Theorem~\ref{product}, take also the maximum with $q$ times indicators of bounded open neighborhoods of this null set inside $(-1,2)$ with costs below $2^{-q}$. Null modifications of infinite values do not affect averages. This proves Theorem~\ref{endpoint}.

\begin{remark}[Why a threshold-dependent selection is necessary]\label{gaplog}
For $A(t)=tL_+(t)^\beta$ with $\beta\ge1$, Section~\ref{dual} gives a uniform bound on $R_A$ from the indicator estimate. The obstruction to a single mixture can be seen on finite lists. Take a finite subunion $U$ of the translated regions in \eqref{harmonicrows} of measure bounded below by a fixed positive constant. This is possible by \eqref{rowmass} and finite exhaustion. As $\int A(g_N)\lesssim_\beta1$, a constant multiple of $g_N|_U$ has modular at most one for the probability $\ind_U\,dx/|U|$. Every average in this list is at least a fixed multiple of $\sum_{j\le N}1/j$ for this input. Thus Section~\ref{dual} gives
\[
 \log N\lesssim_\beta D_A\lesssim_\beta W_A .
\]
The choice of column in \eqref{rank} changes with the threshold. Even for these finite lists a uniform bound over all thresholds with one mixture is impossible as $N\to\infty$.
\end{remark}

\begin{corollary}[Dimensional lifting at the logarithmic endpoint]\label{loglift}
For each $\beta\ge1$ the examples in Theorem~\ref{endpoint} extend to every finite dimension $d$ with the same halo order and infinite upper derivative throughout the unit cube. Use the orbits of $G_i\times(0,1)^{d-1}$.
\end{corollary}
\begin{proof}
The lower tests on $E_1^+$ use horizontal translates at scale one, so taking the product of the input and each translated region with $(0,1)^{d-1}$ preserves the output-to-input ratio. For divergence extend the witness constantly on $(-1,2)^{d-1}$ and by zero outside that transverse box. Center the transverse cube at the observer, with side equal to the horizontal scale. The witnessing scales tend to zero by the tiling construction and by the choice of arbitrarily small copies on the exceptional set. For the upper estimate the scale is shared. We record the modifications because Theorem~\ref{lift} assumes $P>1$.

Group translations in $D_0(k+[0,1)^d)$, $k\in\mathbb Z^d$, using the same rows and dyadic scales. Project each block onto the first-coordinate maps and apply the block measure there, choosing one lift in the block per projected map. The assigned block volume $W$ satisfies $W/D_0^d\le 3^{d-1}V$ by the transverse enclosure, where $V$ is the normalized line union length. With weights $W\mu(T)/L_T^d$ the total weighted volume is $|U|$. Compute $d(T,T^\prime)$ using only the first-coordinate maps. In \eqref{rowcharge} and \eqref{rank} restrict the sums to maps whose transverse cubes meet that of $T'$. At comparable scales this introduces only boundedly many transverse blocks. Use the same first-coordinate parameter squares within each full translation block before separating rows. The rank deletion costs at most $2^d C_{0,d}c|U|$, so fix $c$ accordingly.

For \eqref{pruning} use cubes of side $20L_T$ centered on the enclosing cubes. Each slot function is the corresponding line function times its transverse indicator. A positive product has transverse intersection of volume at most $r^{d-1}$, which replaces the first factor $r$ by $r^d$. The transverse overlap of each slot with the enlarged first cube has volume at least $r^{d-1}$ since the side lengths are at least $r$ and the original cubes meet. Thus the local lower bounds \eqref{prefix} and $\av_J\ind_{I_T}\gtrsim_d1$ hold with dimensional constants. Retain the transverse intersection restrictions in the charges when summing backwards. Both moment estimates and the proof of the upper halo bound now apply with cube comparison.
\end{proof}

\begin{corollary}[Prescribing growth above the logarithmic boundary]\label{generalF}
Let $A(t)=t$ up to one and suppose $A(t)/t$ is nondecreasing for $t>0$, $A(2t)\le C A(t)$ and $A(t)\gtrsim t(1+\log t)$ for $t\ge1$. In every positive finite dimension there is an invariant density basis of finite unions of open boxes with $\Phi(t)\asymp A(t)$ and a compactly supported $f\ge0$ of finite native integral with infinite upper derivative throughout the unit cube. In particular, for every $0<\gamma<1$ this gives the two-sided comparison
\[
 \Phi(t)\asymp t\exp((\log t)^\gamma),\qquad t>1 .
\]
\end{corollary}
\begin{proof}
The following conditions on $x$ replace \eqref{gaps} and the additional spacing conditions on the lengths, including the separate choice $\ell=2^k$ in the second family. Write
$F(x)=A(b^{x-1})/b^{x-1}$ for $x\ge1$. Then $F$ is nondecreasing, $F(x)\gtrsim x$ and $F(x+1)\lesssim F(x)$. For a column choose a large integer $x$, set
\[
 \ell=x+\lceil\log_b F(x)\rceil,\qquad
 a_i=\left\lfloor\log_b(NF(x)/d_{ij})\right\rfloor .
\]
In the first family take $x$ successively so large that $N\le b^{x/12}$, $F(x)\ge b^{D+2}$ and $F(x_{\rm next})>N F(x)$, with $N$ from the earlier column in the last condition. Require also
\[
 \frac{F(x)}x\le 2\inf_{\substack{m\ge x\\m\in\N}}\frac{F(m)}m .
\]
Indeed on any sufficiently remote integer tail choose a term within twice its positive infimum. Discarding the preceding part of the tail can only increase the infimum. The gaps in $x$ may thus be arbitrarily large. In the second family take one column per stage with $x$ running through all sufficiently large integers, without the infimum requirement. The lengths in this family need not double. Here $b^{-D}\asymp 1/N$ and $b^\ell\asymp b^x F(x)$, so $b^{a_i}|E_j|\lesssim b^{-x}/d_{ij}$. The sum in a fixed row is bounded by a geometric series over distinct integers $x$. This gives the same stopping and mass bounds without a bound on $\ell/x$ in the stopping argument.

For the common column use $F(x)$ in place of $\ell^\beta$ in \eqref{rank} and split the slots at $k=x/2$ in place of $\ell/2$. Prune the sum $H$ with $K_1=C N F(x)b^{-\ell}$ by balance. The large-$k$ factor is bounded by $C b^{\ell-x/2}\av_J f_T$. After pruning this costs at most $C N F(x)b^{-x/2}\lesssim F(x)$. For $k<x/2$ the representative scalar $b^{a_i+k-\ell}$ is at most $N b^{-x/2}\le b^{-x/3}$. The preceding moment proof therefore gives a bound
\[
 C\big(n+F(x)+n F(x)/x\big)|U|^{1/n}
\]
by maximizing $b^{-xR/(3n)}(n+(1+R)F(x))$.

For $L=1+\log_b t$ discard columns with $x>L+C_0$, using their summable relative mass bound $C b^{-x}$ and a sufficiently large fixed $C_0$. Take $a=\lfloor\log_b F(L+C_0)\rfloor$. Stages with $B\le C_2 F(L+C_0)$ are controlled by interval comparison, with $C_2\ge b$ large enough to ensure the remaining stages admit order $n=\lceil L\rceil+2$. At most one column of the first family still requires the column estimate by the gap condition, and none of the second family does. For this column $F(x)\le F(L+C_0)\lesssim F(L)$. If $n\ge x$, the infimum condition gives $nF(x)/x\le2F(n)\lesssim F(L)$ because $n\le L+3$. If $n<x$, use $nF(x)/x\le F(x)$. Thus both moment bounds suffice. The factor $(tF(L))^{1/(n-1)}$ is bounded by iterating the unit-step bound on $F$.

The second family gives $\Phi(C_3 b^x)\gtrsim b^\ell\asymp b^x F(x)$. The unit-step bound and monotonicity give comparison at every sufficiently large argument. In the first family use heights $(N F(x)|E_j|)^{-1}\asymp b^x$. They may be taken successively at least twice as large. Each costs $O(1/N)$ by doubling, and \eqref{harmonicrows} holds unchanged. The scaling and maximum argument works for discontinuous $A$ as well. Indeed $A(\theta t)\le\theta A(t)$ for $0\le\theta\le1$. If $u_q$ denotes the maximum used at stage $q$, summability of $\int A(u_q)$ and $A(t)\ge t$ imply $u_q\to0$ almost everywhere. Thus every positive supremum there is an attained maximum and $A(\sup_q u_q)\le\sum_q A(u_q)$ almost everywhere. For dimensional lifting apply the proof of Corollary~\ref{loglift} with the same changes to the column estimate. For the displayed example the three hypotheses follow from monotonicity, subadditivity of $u^\gamma$ on $u\ge0$ and $\exp(u^\gamma)/(1+u)\to\infty$.
\end{proof}

\section{A sharp logarithmic lower bound on the line}\label{sharpboundary}
Proposition~\ref{poisson} already distinguishes the fixed logarithmic powers. We now remove the loss of $\log\log t$. The main point is to control local concentration at many radii using only finiteness of the halo at fixed arguments.

\begin{theorem}[The logarithmic alternative]
Let\label{treebound} $\B$ be an invariant density basis on the line. If $\sup_{G\in\B}\diam(G)/|G|=\infty$, then for an absolute constant $c>0$,
\[
 \Phi_\B(t)\ge c\,\frac{t\log t}{\log(2+\Phi_\B(64))}\qquad(t\ge2).
\]
In particular an invariant density basis on the line has either a linear halo up to equivalence or this lower bound. No upper growth assumption is required.
\end{theorem}
\begin{proof}
Write $\Phi=\Phi_\B$. Invariance and density imply that $\Phi$ is finite at each finite argument by Section~\ref{dual}. For bounded ratios of diameter to measure, comparison with intervals gives the linear alternative.

We use two applications of a family of random affine maps. First, an estimate for the number of covering copies rules out excessive concentration on too many scales at once. Second, we count pairs of distinct children at each generation to double the gain in the average on a chosen terminal copy. Put
\[
 K=\lceil 10^6\Phi(64)\rceil,\qquad \mu=(2K)^{-1}.
\]
Unsubscripted constants in this proof are absolute. The smallness required of the length of a normalized region may depend on the basis and on the depth.

\smallskip\noindent\emph{Scales.}
Fix an integer $d\ge1$. Normalize a region $G\subset(0,1)$ to have diameter one and take $\delta=|G|\to0$ for this fixed $d$. Write $D_r=D+[-r,r]$ for a parallel set. Number the levels starting at the leaves. Put
\[
 w_i=\delta^{1-i/d}\quad(0\le i\le d),\qquad v=\delta^{1/d},\qquad
 r_0=0,\quad r_d=1/16,\quad |G_{r_i}|=w_i\quad(0<i<d).
\]
These radii exist for small $\delta$. All sufficiently small translates of $G$ have average of $\ind_G$ above $1/2$ and together cover $\overline G$, so $|\overline G|\le\Phi(2)\delta$. The parallel length is continuous for positive radii and tends to $|\overline G|$ at zero. Indeed if $g$ runs through the lengths of the complementary gaps of $\overline G$ in its convex hull, the length for $r>0$ is $|\overline G|+2r+\sum_g\min(g,2r)$. In particular $|G_r|/r$ is nonincreasing. At the root, the two endpoints of the hull give $|G_{r_d}|\ge 4r_d=1/4$. Thus $r_{i-1}/r_i\le4v$ and $|G_{10r_i}|\le12w_i$, including the end levels. Require $v\le1/1000$ and $2Kdv\le1/2$.

For $i\ge1$ put $\epsilon_i=10^{-4}/(i+1)^2$. We will prove that, for this fixed $K$, there is a Borel $A\subset G$ of length at least $9\delta/10$ satisfying, for $y\in A$ and $1\le i<d$,
\begin{equation}\label{regtree}
 \epsilon_i\,r_i/w_i
 \le \frac{|G\cap[y-r_i,y+r_i]|}{\delta}
 \le \frac{|G\cap[y-100r_i,y+100r_i]|}{\delta}
 \le K^i\,r_i/w_i.
\end{equation}
The upper estimate at the root $i=d$ is automatic. We will also use the uniform nonconcentration from the proof of Proposition~\ref{poisson},
\begin{equation}\label{treecon}
 \omega(u):=\sup_{G,z}\frac{|G\cap[z-u,z+u]|}{|G|}\ \longrightarrow 0
 \qquad(u\downarrow0),
\end{equation}
where $G$ ranges over normalized regions of diameter one. Indeed, if an interval of radius $u$ captures a fraction $\eta>0$, dilations by factors in $(1/2,1)$ about its midpoint keep this fraction in the interval. Points near a far endpoint of $G$ sweep lengths tending to at least $1/4$. Thus $2u\Phi(2/\eta)\ge1/4$.

\smallskip\noindent\emph{An estimate valid on every sublist of scales.}
Keep any increasing sublist of the intermediate levels, always retaining the leaf and root. Temporarily relabel the resulting pairs $(w_i,r_i)$ by $0\le i\le h$ in increasing order, so $h\le d$. In particular $w_0=\delta$, $w_h=1$. Put
\[
 q_i=w_{i-1}/w_i\le v,\quad
 m_i=\lfloor\mu/q_i\rfloor,\quad
 P_i=\prod_{a=1}^i m_a,\quad P_0=1,\quad J=\mu^{-h} .
\]
Use $J$ independent trees with a root at level $h$ and $m_i$ children at level $i-1$ for each vertex at level $i$. Each edge out of level $i$ has independent map
\[
 F_i(x)=u+s x,\qquad u,\ s-1\ \text{independent uniform on }[-r_i,r_i].
\]
At a vertex of map $T$ a child has map $T\circ F_i$, starting with the identity at each root. Every partial composition has scale in $[1/2,2]$. A composition starting at level $i$ moves points of $(0,1)$ by at most $10r_i$. Both facts follow by summing the geometric bound on the radii, which persists on sublists. There are $JP_h$ terminal maps counted with multiplicity. The elementary bounds
\[
 P_i\delta\le\mu^i w_i,\qquad
 1\ge JP_h\delta=\prod_{i=1}^h(m_i q_i/\mu)\ge1-2Kdv\ge1/2,\qquad
 J P_h/P_i\le \mu^{-i}/w_i
\]
control the leaves and the number of level-$i$ vertices. The middle estimate follows by multiplying $m_iq_i/\mu\ge1-2Kq_i$. The last follows by multiplying $m_a\le\mu/q_a$ over $i<a\le h$.

Suppose $B\subset G$ is Borel and satisfies the upper estimate in \eqref{regtree} on this sublist, with $i$ its \emph{new} index. Let $N_i$ count terminal copies of $B$ at a point in one subtree rooted at level $i$, using its own coordinates. Put $n_i=\E N_i$. Then
\[
 \int n_i=P_i|B|\le \mu^i w_i,\qquad
 \sup n_i\le 2K^i\mu^i\quad(i\ge1),\qquad
 \sup n_h\le32\cdot\mu^h.
\]
The integral uses $\E s=1$. For the supremum, fix a path and condition on all variables except the translation of its first edge. If a point $x$ can be hit, the relevant preimages in $B$ lie within $10r_i$ of $x$. If there are no such preimages the probability is zero. Otherwise their measure is at most $\delta K^i r_i/w_i$ by applying the upper estimate at one of them. The preimage is affine in the first translation with absolute slope equal to the reciprocal of the total scale. The scale is at most two and the translation interval has length $2r_i$. Multiply the resulting probability bound by $P_i$. At the root use $|B|\le\delta$ directly.

Condition on the incoming maps for the diagonal terms and use $\E s=1$. For distinct children the expected cross terms sum pointwise to $(1-1/m_i)n_i^2$ by independence. Consequently
\[
 T_i:=\int\E N_i^2\le m_i T_{i-1}+\int n_i^2,\qquad T_0=|B|.
\]
For the sum $N$ over the forest, the first moment is
\[
 \int\E N=JP_h|B|.
\]
Iteration and the root bound give
\[
 \int\E N^2
 \le JP_h|B|+\sum_{i=1}^h\frac{JP_h}{P_i}\int n_i^2
        +J^2\int n_h^2
 \le 1+2\sum_{i=1}^h2^{-i}+32\le35 .
\]
In particular, for $|B|\ge9\delta/10$, Cauchy--Schwarz on space times probability gives
\[
 \E\left|\bigcup_{T\ {\rm terminal}} TB\right|
 \ge \frac{(\int\E N)^2}{\int\E N^2}\ge\frac{1}{200}.
\]
This estimate used only the upper concentration bound on $B$. Its constants are independent of the number and locations of the retained scales.

\smallskip\noindent\emph{Simultaneous regularity by a shortest sublist.}
For an intermediate pair $(w,r)$ of the original list and $H>0$ write
\[
 D(w,r;H)=\{y\in G: |G\cap[y-100r,y+100r]|>H\delta r/w\}.
\]
If $D=D(w,r;H)$ then $|D_{10r}|\le420w/H$. Indeed a maximal disjoint collection of witnessing intervals contains at most $w/(Hr)$ intervals and the concentric intervals of radius $210r$ cover $D_{10r}$. If $|D|>\delta/64$, every translate $G+u$, $|u|\le r$, has average of $\ind_{D_{10r}}$ above $1/64$. Hence $w\le\Phi(64)\,420w/H$. In particular $|D(w,r;K)|\le\delta/64$ for every intermediate pair.

Write $(w_j,r_j)$ for the original intermediate levels. For \emph{every} list $I=(j_1<\cdots<j_m)$ of such levels define
\[
 \mathcal D(I)=\bigcup_{a=1}^m D(w_{j_a},r_{j_a};K^a).
\]
The exponent is the position in $I$. Suppose $|\mathcal D(I)|>0.08\delta$ for some $I$, and choose a list of minimum cardinality with this property. The first entry accounts for at most $\delta/64$. Temporarily keep the old thresholds on the remaining entries. By subadditivity, the even positions $2i$ or the odd positions $2i+1$, $i\ge1$, carry a union of length greater than
\[
 \tfrac12(0.08-1/64)\delta>0.032\delta>\delta/64.
\]
Take the corresponding nonempty shorter list $I'$. Write its pairs as $(\widetilde w_i,\widetilde r_i)$ for $1\le i<h$, in order. The following two tests use this \emph{same} list.
\[
 \begin{aligned}
 D_i&=D(\widetilde w_i,\widetilde r_i;K^{2i}),&
 D_*&=\bigcup_{i=1}^{h-1}D_i,\\
 B&=G\setminus\mathcal D(I'),&
 \mathcal D(I')&=\bigcup_{i=1}^{h-1}D(\widetilde w_i,\widetilde r_i;K^i).
 \end{aligned}
\]
The old position for entry $i$ was $2i$ or $2i+1$. Reducing the threshold to $K^{2i}$ can only enlarge the old event. Hence $|D_*|>\delta/64$. Minimality applies with the newly assigned thresholds $K^i$, giving $|B|\ge0.92\delta$. Thus $B$ meets the upper bound needed for the forest estimate, without assuming \eqref{regtree} on the original list.

Adjoin the leaf and the root to $I'$ and suppress the tildes. Run the forest on this shorter list. Although $B$ and $D_*$ are disjoint, a terminal copy of $G$ contains both of their images. Use the input $E=\bigcup_{T\ {\rm terminal}}T D_*$. Every terminal $TG$ is active at level $1/64$ and the expected length of the union of these regions is at least $1/200$. Below any level-$i$ vertex all copies of $D_i$ lie in the image of $(D_i)_{10r_i}$ by the map of that vertex, of scale at most two. Thus a count at the level of the vertices gives the deterministic bound
\[
 |E|\le \sum_{i=1}^{h-1}\frac{\mu^{-i}}{w_i}
              \frac{840w_i}{K^{2i}}
 \le 840\sum_{i\ge1}(2/K)^i\le\frac{3360}{K} .
\]
Every realization therefore satisfies
\[
 \left|\bigcup_{T\ {\rm terminal}} TB\right|
 \le \left|\bigcup_{T\ {\rm terminal}} TG\right|
 \le \Phi(64)|E|.
\]
Taking expectations gives $1/200\le3360\Phi(64)/K\le0.00336$, a contradiction. The two unions were evaluated on the same forest. No independence between the input and output is used.

Consequently on the full list the upper exceptions have total union length at most $0.08\delta$. For the lower estimate in \eqref{regtree}, at most $w_i/r_i$ grid intervals of length $r_i$ meet $G$ since their union lies in $G_{r_i}$. A failure belongs to one with mass below $\epsilon_i\delta r_i/w_i$. Discarding these points over all levels costs at most $\delta\sum_i\epsilon_i$. Take $A$ to be the subset of $G$ satisfying all of \eqref{regtree}. The discarded length is below $0.1\delta$. Each local mass is continuous in the center by translation continuity, so $A$ is relatively closed in $G$ and is a countable union of compact sets. The same measurability holds for its closed-interval enlargements.

\smallskip\noindent\emph{One and two points on an edge.}
Return to the full list, with $h=d$, $q_i=v$, $m_i=m=\lfloor\mu/v\rfloor$ and $J=\mu^{-d}$. In particular $m\ge2$ and $\mu/2\le mv\le\mu$. For an edge from level $i$ to $i-1$ put $\mathcal P_i f(x)=\E f(F_i^{-1}x)$. With $L_i=C K^i(i+1)^2$ for a sufficiently large absolute $C$ we have
\begin{align}
 \Prob(F_i^{-1}x\in A_{10r_{i-1}})&\le L_i v,\label{edgeone}\\
 \Prob(F_i^{-1}x,F_i^{-1}y\in A_{10r_{i-1}})&\le C L_i^2 v^2/|x-y|
 \qquad(x\ne y).\label{edgetwo}
\end{align}
Indeed a relevant inverse point in $A_{10r_{i-1}}$ lies within $4r_i$ of $x$ by the edge formula. This part of the set has length at most $C K^i(i+1)^2 v r_i$. For $i>1$ choose a maximal $3r_{i-1}$-separated family in $A\cap[x-5r_i,x+5r_i]$. The intervals about its points of radius $r_{i-1}$ are disjoint and by \eqref{regtree} have $G$-mass at least $\delta\epsilon_{i-1}r_{i-1}/w_{i-1}$ each. Their total $G$-mass is at most $\delta K^i r_i/w_i$ by applying the upper bound at one of the points. Enlargements to radius $14r_{i-1}$ cover the relevant set. For $i=1$ use the upper bound alone with $w_0=\delta$. Now the one-point density is bounded by $C/r_i$ by varying $u$. The two-point density is at most $C/(r_i^2|x-y|)$ since for $x\ne y$ the map $(u,s)\mapsto ((x-u)/s,(y-u)/s)$ is injective with absolute Jacobian $|x-y|/s^3$. This proves both estimates.

\smallskip\noindent\emph{Pair counts.}
At the leaves take $Z_0=\ind_A$. At a vertex of level $i$ put $a_i=\E Z_i$ and use independent child functions $Z_{i-1}^{(u)}$ with their incoming maps $F_{i,u}$. Define
\[
 V_u(x)=Z_{i-1}^{(u)}(F_{i,u}^{-1}x),\qquad
 B_i=v^{-1}\mathcal P_i a_{i-1},\qquad
 Z_i=\frac{\sum_{1\le u<u'\le m}V_u V_{u'}}{\binom m2 v^2(B_i+\epsilon_i)} .
\]
The denominator is deterministic. Independence gives
\[
 a_i=\frac{B_i^2}{B_i+\epsilon_i}=\theta_i B_i,\qquad
 \theta_i=\frac{B_i}{B_i+\epsilon_i}.
\]
Each of $Z_i,a_i,B_i$ vanishes off $A_{10r_i}$ by the displacement bound. Since $\int\mathcal P_i f=\int f$ and $0\le B_i-a_i\le\epsilon_i$, we obtain
\[
 0\le\frac{\int a_{i-1}}{w_{i-1}}-\frac{\int a_i}{w_i}
 \le12\epsilon_i,\qquad \frac12\le\int a_d\le1 .
\]

For $M_i=\max(1,\sup_x\E Z_i(x)^4)$ one has
\[
 M_0=1,\qquad M_i\le C\mu^{-8}\epsilon_i^{-4}(1+L_i)^8 M_{i-1}^2 .
\]
In the fourth power between two and eight distinct children occur. By conditioning on its map and using \eqref{edgeone}, a child with exponent $1\le a\le4$ contributes at most $L_i v M_{i-1}^{a/4}$. The exponents sum to eight. A pattern of $q$ distinct children has at most $m^q$ assignments, $(mv)^q\le1$, and $\binom m2 v^2\ge\mu^2/16$. This proves the recurrence. With $k=2^d$, taking logarithms and using $\sum_{i\ge1}2^{-i}(i+1)<\infty$ gives
\begin{equation}\label{fourtree}
 M_d\le K^{C_1 k}
\end{equation}
for an absolute $C_1$. Here $\log(1+L_i)\le C(i+1)\log K$ suffices. Let $N$ count the terminal copies of $A$ over the forest and put $Y=J^{-1}\sum_{j=1}^J Z_d^{(j)}$ using its independent roots. The estimate for $B=A$ above, Jensen's inequality and bounded support give
\begin{equation}\label{treebounds}
 \int\E N^2\le35,\qquad \int\E Y\le1,\qquad \int\E Y^4\le12 K^{C_1 k}.
\end{equation}

\smallskip\noindent\emph{Marking one path.}
Fix a terminal vertex before sampling, denote its random map by $T$ and condition on its path of edge maps, denoted by $\mathcal Q$. Let $x_d=x$ and $x_{i-1}=F_i^{-1}x_i$ along this path. At each ancestor keep only pairs involving its marked child. Averaging the other child gives the factor
\[
 \frac{(m-1)v B_i(x_i)}{\binom m2 v^2(B_i(x_i)+\epsilon_i)}
 =\frac{2\theta_i(x_i)}{mv}.
\]
Iterating and using nonnegativity of the other trees gives
\[
 \E(Y(x)\mid\mathcal Q)\ge
 \frac{k}{J(mv)^d}\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i)
 \ge k\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i).
\]
The last inequality uses $J(mv)^d\le1$. Averaging the path from the leaf upward uses exactly $v a_i=\theta_i\mathcal P_i a_{i-1}$ at each step. Hence for fixed $x$,
\[
 \E\left[\ind_{TA}(x)\prod_{i=1}^d\theta_i(x_i)\right]=v^d a_d(x).
\]
The integral of the expression in brackets has expectation $v^d\int a_d\ge\delta/2$ and is at most $2\delta$. It therefore exceeds $\delta/4$ with probability at least $1/7$, giving a conditional mean of $\int_{TA}Y$ greater than $k\delta/4$ on those paths.

Put $R=K^{C_2 k}$ for an absolute $C_2\ge1$ sufficiently large and $Y_R=\min(Y,R)$. By \eqref{treebounds} the total expected loss over the copies is
\[
 \int\E[N(Y-Y_R)]\le R^{-1}
 \left(\int\E N^2\int\E Y^4\right)^{1/2}\le10^{-3}.
\]
Permutations of the roots and permutations of siblings act transitively on the leaves and preserve the joint law of the labeled forest with its statistic $Y$. The expected loss is therefore the same for each vertex. For the fixed vertex,
\[
 \E\int_{TA}(Y-Y_R)
  =\frac1{Jm^d}\int\E[N(Y-Y_R)]\le0.002\delta
\]
since $Jm^d\delta\ge1/2$. Markov's inequality for the conditional expected loss, at threshold $k\delta/8$, shows that the conditional mean of $\int_{TA}Y_R$ exceeds $k\delta/8$ with probability at least $1/10$.

\smallskip\noindent\emph{Concentration on a marked copy.}
We prove that the conditional variance of $\delta^{-1}\int_{TA}Y_R$ tends to zero uniformly in the marked path. For $|x-y|\ge u>0$ all inverse separations on that path are at least $u/2$. Given the path, the two values of $Y_R$ are coordinatewise functions of independent pairs, one from each sibling subtree along the path and one from each child of the other roots. Each pair consists of the two evaluations of its child function after the incoming edge. The marked leaf and all path coordinates are deterministic under the conditioning. The functions $B_i$ in the denominators are defined by unconditional expectations, so they introduce no common randomness. By \eqref{edgeone}--\eqref{edgetwo} each coordinate is nonzero with probability $O_{d,K}(v)$ and both are nonzero with probability $O_{d,K}(v^2/u)$.

Here is a total variation estimate allowing real-valued child statistics. Let $\sigma$ be the joint law of $(V,W)$ minus the product of its marginal laws, and put $D=(\R\setminus\{0\})^2$. For the total variation norm,
\[
 \|\sigma\|_{\rm TV}\le4\|\sigma|_D\|_{\rm TV}
 \le4\{\Prob(V\ne0,W\ne0)+\Prob(V\ne0)\Prob(W\ne0)\}.
\]
Indeed the two punctured axis restrictions are the negatives of projections of $\sigma|_D$, since the marginals of $\sigma$ vanish. The mass at the origin is $\sigma(D)$. For independent pairs a telescoping of product measures bounds the variation by the sum of the individual bounds. Replacing all pairs by their product laws keeps the two output marginals and makes the outputs independent, since each uses only its own coordinate. There are $d(m-1)+(J-1)m=O_{d,K}(v^{-1})$ pairs. Testing the difference against the product of the clipped values gives conditional covariance at most $C_{d,K,u}R^2v$ in absolute value.

For $x\in TA$, the part of $TA$ within distance $u$ of $x$ has length at most $2\delta\,\omega(2u)$. One can realize the conditioning by fixing the path coordinates in the product of edge parameter boxes and integrating over the remaining factors. Thus the set $TA$ is fixed, and clipping permits conditional Fubini without choosing exceptional sets separately for each pair of points. On the near pairs bound the covariance by $R^2$ and use $|TA|\le2\delta$. Integrating over $TA\times TA$ gives
\[
 \Var\left(\delta^{-1}\int_{TA}Y_R\,\middle|\,\mathcal Q\right)
 \le C_{d,K,u} R^2 v+4R^2\omega(2u).
\]
First let $\delta\to0$ for fixed $d,K,u$, so $R$ is fixed, and then let $u\downarrow0$ by \eqref{treecon}. No rate of nonconcentration is needed.

\smallskip\noindent\emph{Recovering an indicator.}
Choose $\delta$ so the normalized conditional variance is at most $k^2/512$. On paths with normalized conditional mean above $k/8$, Chebyshev bounds the conditional probability of a value at most $k/16$ by $(k^2/512)/(k/16)^2=1/2$. Thus a terminal copy is good, meaning $\int_{TA}Y_R>k\delta/16$, with probability at least $1/20$. Write $U$ for the union of these good copies of $A$. Since $|TA|\ge9\delta/20$ and $Jm^d\delta\ge1/2$, Cauchy--Schwarz gives
\[
 9/800\le \E\sum_{\rm good}|TA|
 \le \E\int_U N\le (\E|U|)^{1/2}\left(\int\E N^2\right)^{1/2}.
\]
Thus $\E|U|\ge (9/800)^2/35$. Each corresponding region $TG$ has length at most $2\delta$ and average of $Y_R/R$ above $k/(32R)$. For every realization reproduce these averages by an indicator of measure at most $\int Y_R/R$, taking the appropriate proportions on the incidence atoms of the finite list of regions. Only the resulting inequality is averaged, so no measurable choice of indicators across realizations is needed. It follows pointwise that $|U|\le\Phi(32R/k)\int Y_R/R$. Taking expectations yields
\[
 \Phi(t_d)\gtrsim R,\qquad t_d=32K^{C_2 2^d}/2^d,\qquad
 \Phi(t_d)/t_d\gtrsim 2^d .
\]
For $t_d\le t<t_{d+1}$ use monotonicity of $\Phi(t)/t$ by thinning on the incidence atoms as in Section~\ref{near} and $\log t_{d+1}\lesssim 2^d\log K$. For $2\le t<t_1$ use $\Phi(t)\ge t$. Since $\log K\lesssim\log(2+\Phi(64))$, the assertion follows.
\end{proof}

\begin{corollary}[Doubling halo orders on the line]\label{doublingorders}
Let $A$ be finite, $A(t)=t$ on $[0,1]$, with $A(t)/t$ nondecreasing for $t>0$ and $A(2t)\lesssim A(t)$. There exists an invariant density basis on the line with $\Phi\asymp A$ if and only if either $A(t)\asymp t$ or $A(t)\gtrsim t(1+\log t)$ on $[1,\infty)$. In the first case every such basis is positive. In the second case a negative example exists.
\end{corollary}
\begin{proof}
Unbounded ratios of diameter to measure imply the second alternative by Theorem~\ref{treebound}. Bounded ratios imply the first by comparison with intervals. The interval basis itself realizes the linear order. Use \eqref{linear} for positivity and Corollary~\ref{generalF} for the remaining assertion.
\end{proof}

\section{The logarithmic gap in Euclidean space}\label{euclidean}

Theorem~\ref{treebound} gives the logarithmic alternative on the line. To recover the same growth in higher dimensions, we must control both the directions and the spatial distribution of the mass of a region. Widths in different directions and sparse regions with comparable widths require different arguments. In the plane a logarithmic lower bound for convex bases with unbounded eccentricities is also given by Solyanik \cite{solyanik}. The proof here allows arbitrary bounded open regions.

\begin{theorem}[Euclidean logarithmic gap]\label{eugap}
Let $\B$ be an invariant Busemann--Feller density basis in $\R^n$, $1\le n<\infty$, with halo $\Phi$. Put
\[
 \mathcal R=\sup_{G\in\B}\frac{(\diam G)^n}{|G|}.
\]
If $\mathcal R<\infty$, then $M_\B$ has weak type $(1,1)$ and $\Phi(t)\asymp_\B t$. If $\mathcal R=\infty$, then
\[
 \Phi(t)\ge c_n\,\frac{t\log t}{\log(2+\Phi(64))}\qquad(t\ge2)
\]
with $c_n>0$ depending only on $n$.
\end{theorem}

The first assertion follows by enclosing each region in a ball, and Theorem~\ref{treebound} covers the line. For $n\ge2$ set
\[
 W_e(G)=\sup_{y\in G} e\cdot y-\inf_{y\in G} e\cdot y,\qquad
 W_{\min}(G)=\min_{|e|=1} W_e(G)
\]
for unit vectors $e$. The symbol $|\cdot|$ on vectors denotes Euclidean length. Write $\nu_G$ for normalized volume on $G$.

\begin{lemma}[Uniform control of slabs]\label{slabmass}
For every such basis,
\[
 \Omega(\eta)=\sup_{G\in\B,\ |e|=1,\ a\in\R}
 \nu_G\{y:|e\cdot y-a|\le\eta W_e(G)\}\longrightarrow0
 \qquad(\eta\downarrow0).
\]
\end{lemma}
\begin{proof}
Use coordinates along $e$ and its orthogonal complement. Let $W=W_e(G)$ and $D=\diam G$. Translate $G$ so that the slab is centered at zero in the first coordinate and the transverse projection lies in $[-D,D]^{n-1}$. If the slab has relative mass above $\alpha>0$, the indicator of
\[
 [-2\eta W,2\eta W]\times[-3D,3D]^{n-1}
\]
has average above $\alpha$ on $sG+(0,z)$ for $1<s<2$, $z\in[-D,D]^{n-1}$. A point of $G$ with absolute first coordinate above $W/3$ sweeps a first-coordinate interval of length above $W/3$. At every such coordinate the transverse shifts cover a box of volume $(2D)^{n-1}$. Thus $\Phi(1/\alpha)\ge 1/(4\cdot3^n\eta)$ for $0<\alpha<1$. Finiteness at fixed arguments proves the lemma. The coordinates merely describe the test and require no rotation invariance.
\end{proof}

\begin{lemma}[Unbounded ratios of widths]\label{widecase}
If $\sup_G\diam(G)/W_{\min}(G)=\infty$, then $\Phi(t)\ge t(1+\log t)$ for every $t>1$.
\end{lemma}
\begin{proof}
We use two lists of bits at separated scales, as in the planar convex estimate of \cite[Theorem~6]{solyanik}. Independent grid labels and Lemma~\ref{slabmass} will replace the use of convexity.

Take a sequence normalized to diameter one with minimum widths tending to zero. Pass to convergent subsequences of minimizing directions and of directions of differences of points with lengths tending to one. Their limits $f,e$ are perpendicular. Since $|W_u(G)-W_{u'}(G)|\le |u-u'|\diam G$, the $f$-width tends to zero and the $e$-width tends to one.

Fix $t>1$, an integer $k\ge1$ and $t^{-1/k}<p<1$. Given $0<\eta<1/4$, select and rescale $k+1$ shapes $G_j$ containing the origin, $0\le j\le k$, with
\[
 A_j=W_e(G_j)=\eta^{2(k-j)},\quad
 \diam G_j\le2A_j,\quad B_j=W_f(G_j),\quad B_j\le\eta^2 B_{j-1}\quad(j\ge1).
\]
This is possible successively since $W_f/W_e$ tends to zero.

For $1\le i\le k$ use a grid of intervals of length $\eta A_i$ on the $e$ coordinate and another of length $\eta B_{i-1}$ on the $f$ coordinate. Shift each grid uniformly over one period. Assign independent bits to its half-open cells with probability $p$ of a one, with all shifts and bits independent. Let $E\subset(0,L)^n$, $L>4$, consist of points with all $2k$ bits equal to one. Then $\E|E|=L^n p^{2k}$.

Fix $x\in(2,L-2)^n$, so all $x+G_j$ lie in $(0,L)^n$. At index $j$ call the $e$ grids with $i>j$ and the $f$ grids with $i\le j$ coarse. The other $k$ grids are fine. Let $C_j$ require the $k$ coarse bits at $x$ to be one. We have
\[
 \Prob\Big(\bigcup_{j=0}^k C_j\Big)=p^k\big(1+k(1-p)\big).
\]
Indeed, for $j\ge1$, $C_j$ adds exactly those outcomes in $C_j$ for which the $j$th $e$ bit at $x$ is zero. If it is one then $C_{j-1}$ holds, and if it is zero every earlier event fails.

Each coarse projected width is at most $\eta$ times the mesh. The probability that a boundary of a coarse grid cuts the corresponding projected interval of $x+G_j$ is at most $k\eta$ after summing over these grids. Each fine mesh is at most $\eta$ times the corresponding width. Conditional on the shifts, the fraction $Z_j$ of $x+G_j$ passing all the fine tests has mean $p^k$ and variance at most $k\Omega(\eta)$. Indeed, two independent uniform points of this translate share a fine cell in a given grid with probability at most $\Omega(\eta)$. Off these collisions their products use disjoint lists of random bits.

Except for the boundary and small-average events just described, $C_j$ makes $x+G_j$ active at level $1/t$. By Chebyshev and a union bound, the probability that some translate in the list is active is at least
\[
 p^k\big(1+k(1-p)\big)
 -(k+1)\left(k\eta+\frac{k\Omega(\eta)}{(p^k-1/t)^2}\right).
\]
Integrate over $x$ and apply the halo inequality in each realization. Let $L\to\infty$ and then $\eta\downarrow0$, with $t,k,p$ fixed. We get $\Phi(t)\ge p^{-k}(1+k(1-p))$. First let $p\downarrow t^{-1/k}$ and then $k\to\infty$ to obtain the claim.
\end{proof}

\subsection{The remaining case and the two-point estimate}

It remains to consider $\mathcal R=\infty$ with $W_{\min}(G)\ge c_*\diam G$ throughout the basis for some $c_*>0$. We give the details of the changes to the proof of Theorem~\ref{treebound}. The count of copies and the pair means still work. The pointwise two-point density used in \eqref{edgetwo} need not exist in higher dimensions. The required substitute is an estimate integrated over the marked copy.

\begin{proof}[Completion of the proof of Theorem~\ref{eugap}]
Use $n$ for the ambient dimension and $d$ for the depth. Normalize by translations and scalar dilations to $G\subset(0,1)^n$ of diameter one and take $\delta=|G|\to0$ at fixed $d$. Such containment follows by translating the coordinate infima to zero, since $G$ is open. The normalized measures on these regions have uniformly vanishing masses on slabs of thickness tending to zero, by Lemma~\ref{slabmass} and the lower bound for the widths.

\smallskip\noindent\emph{Parallel volumes and the shortened lists.}
Use $D_r=D+[-r,r]^n$, and keep $w_i,v,r_0,r_d$ and $|G_{r_i}|=w_i$ for $0<i<d$ as in Section~\ref{sharpboundary}. For $s\ge r>0$ one has $|G_s|\le (s/r)^n|G_r|$. Increase the half-side in one coordinate at a time and apply the one-dimensional gap formula on each fiber to the set before enlargement in that coordinate. This also gives continuity for positive radii. As before $|\overline G|\le\Phi(2)\delta$. Since $|G_{r_d}|\ge(2r_d)^n$, the intermediate radii exist for small $\delta$, and
\[
 r_{i-1}/r_i\le 8v^{1/n},\qquad |G_{10r_i}|\le10^n w_i .
\]
The root upper bound follows from the enclosing cube. For consecutive positive radii the volume comparison gives $(r_{i-1}/r_i)^n\le |G_{r_{i-1}}|/|G_{r_i}|$, at most $v$ below the root and $8^n v$ at the root. Choose
\[
 K=\lceil10^{6n}\Phi(64)\rceil,\quad \mu=(2K)^{-1},\quad
 \epsilon_i=10^{-4n}/(i+1)^2,\qquad
 8v^{1/n}\le1/100,\quad 2Kdv\le1/2.
\]
On every sublist use the same reindexing, branching numbers and root count as in Section~\ref{sharpboundary}. On an edge out of level $i$ take independent $u$ uniform on $[-r_i,r_i]^n$ and $s^n$ uniform on $[1-r_i,1+r_i]$. The edge is $F(x)=u+sx$. Thus $\E s^n=1$, $|s-1|\le r_i$, each partial determinant lies in $[1/2,2]$ and the displacement in maximum norm from level $i$ is at most $10r_i$. The determinant bound follows by multiplying the factors $1\pm r_i$ and using $\sum r_i\le (1/16)/(1-1/100)$.

In \eqref{regtree} use cubes centered at $y$ of radii $r_i,100r_i$ in the maximum norm and replace $r_i/w_i$ by $r_i^n/w_i$. For any $B$ satisfying the upper bound on the retained levels, the same calculation conditional on the first translation gives
\[
 \int n_i=P_i|B|,\qquad
 \sup n_i\le 2^{1-n} K^i\mu^i\quad(i\ge1),\qquad
 \sup n_h\le2\cdot 8^n\mu^h .
\]
Indeed, for each path the relevant preimages in $B$ have volume at most $\delta K^i r_i^n/w_i$, the determinant is at most two and the translation box has volume $(2r_i)^n$. At the root use $\delta$ for the preimage volume. The second moment calculation gives
\[
 \int\E N^2\le1+2^{1-n}\sum_{i=1}^h2^{-i}+2\cdot8^n
 \le 2+2\cdot8^n .
\]
Thus the expected union has volume at least $1/(16\cdot8^n)$ when $|B|\ge0.9\delta$.

For $D(w,r;H)$ use mass above $H\delta r^n/w$ on the cube of radius $100r$. Disjoint packing as before yields $|D_{10r}|\le420^n w/H$. The individual exception at $K$ therefore has volume at most $\delta/64$. The same shortest-sublist and parity argument gives, in case of failure, $|D_*|>\delta/64$ and $|B|\ge0.92\delta$. The vertex count bounds the input by
\[
 2\cdot420^n\sum_{i\ge1}(2/K)^i\le8\cdot420^n/K.
\]
Multiplication by $\Phi(64)$ gives less than $1/(16\cdot8^n)$ because $128\cdot3360^n<10^{6n}$. This contradicts the output bound. The lower exclusions use at most $w_i/r_i^n$ grid cubes of side $r_i$. They cost at most $\delta\sum_i\epsilon_i$, giving the required $A$. All exceptional sets defined by strict local mass inequalities are relatively open in $G$ by translation continuity. Thus $A$ is a countable union of compact sets, as are its closed-cube enlargements.

\smallskip\noindent\emph{One-point estimates and the marked mean.}
Restore the full list. For $r=r_i$, $D=A_{10r_{i-1}}$ we have
\[
 \sup_X |D\cap(X+[-8r,8r]^n)|\le C_n K^i(i+1)^2 v r^n .
\]
For $i>1$ pack disjoint cubes of radius $r_{i-1}$ with centers in $A$ within $9r$ of $X$, separated by $3r_{i-1}$. Each has $G$-mass at least $\delta\epsilon_{i-1}r_{i-1}^n/w_{i-1}$. Their total mass is bounded by $\delta K^i r^n/w_i$, and enlargements to radius $14r_{i-1}$ cover the set in question for a maximal packing. For $i=1$ the upper bound at level one suffices. The inverse image of a point has density at most $C_n/r^n$ and any hit has inverse displacement at most $8r$. This proves \eqref{edgeone} with $L_i=C_n K^i(i+1)^2$.

Use exactly the pair recursion of Section~\ref{sharpboundary}. The mean loss at level $i$ is at most $10^n\epsilon_i$ since the expected determinant is one. The fourth moment argument uses only the one-point estimate. Hence, with $k=2^d$,
\[
 \tfrac12\le\int a_d\le1,\qquad
 \int\E Y^4\le 10^n K^{C_n k},\qquad
 \int\E N^2\le 2+2\cdot 8^n .
\]
The marked-child factor $2\theta_i/(mv)$ and the mean identity with $v^d=\delta$ are unchanged. Choose $R=K^{C'_n k}$ so that the total expected clipping loss is at most $10^{-3}$. As on the line, with probability at least $1/10$ the conditional mean of $\int_{TA}Y_R$ exceeds $k\delta/8$.

\smallskip\noindent\emph{Averaging the two-point probability.}
Fix the marked path before any selection by the size of its average. Take two independent auxiliary points, independent of all remaining edge randomness, with normalized volume on $TA$. At any one sibling edge, in the coordinates of its parent their images $X,Y'$ have a common probability law $\nu$ obtained from normalized volume on $A$ by a remaining composition of the path. For an edge at another root use the original marked points. These laws have support in $[-2,2]^n$ and a common slab bound
\[
 \sup_{\nu,\,|\theta|=1,\,a\in\R}
 \nu\{X:|\theta\cdot X-a|\le z\}\le
 \Lambda(z):=\min\{1,(10/9)\Omega(2z/c_*)\}\ \longrightarrow0.
\]
Indeed the scale is at least $1/2$ and $|A|\ge0.9\delta$. The modulus can depend on the basis. We use only its limit at zero.

Write $q(X,Y')=\Prob(F^{-1}X,F^{-1}Y'\in D)$ for the incoming edge just considered. We claim, uniformly over the realized marked path,
\[
 \iint q(X,Y')\,d\nu(X)d\nu(Y')=o(v)
 \quad\text{as }\delta\to0\text{ for fixed }n,d,K.
\]
Let $g_X(z)=\ind_{[-8,8]^n}(z)\ind_D(X+rz)$. Then $\|g_X\|_1=\|g_X\|_2^2\le C_{n,d,K}v$ by the local volume estimate. Change variables on the edge to
\[
 z=(F^{-1}X-X)/r,\qquad \tau=(s^{-1}-1)/r.
\]
The second displacement divided by $r$ is $z+\tau(Y'-X)$. At fixed $X$ the inverse change is
\[
 s=(1+r\tau)^{-1},\qquad u=rs(\tau X-z),\qquad
 \left|\frac{\partial(u,s)}{\partial(z,\tau)}\right|=r^{n+1}s^{n+2}.
\]
Indeed the translation block is $-rs$ times the identity and $\partial_\tau s=-rs^2$. As $s^n$ is uniform, the original density on its parameter box is $n s^{n-1}/(2r)^{n+1}$. The transformed density there is $n s^{2n+1}/2^{n+1}\le C_n$. Also $|\tau|\le2$ and both displacements in the new units have maximum norm at most eight by $X,Y'\in[-2,2]^n$ and $\|u\|_\infty\le r$.

To make the frequency localization exact, use the nonnegative function
\[
 W(\tau)=\left(\frac{\sin(\pi\tau/4)}{\pi\tau/4}\right)^2,\qquad
 W(0)=1,\qquad \widehat W(a)=4(1-4|a|)_+.
\]
We use the phase $e^{-2\pi i x\cdot\xi}$. The transform follows by convolving two copies of $4\ind_{[-1/8,1/8]}$. Since $W\ge4/\pi^2$ on $[-2,2]$, positivity gives
\[
 q(X,Y')\le C_n\int_\R W(\tau)\int_{\R^n}
        g_X(z)g_{Y'}(z+\tau(Y'-X))\,dz\,d\tau .
\]
First apply Plancherel in $z$, then integrate the phase in $\tau$ before taking absolute values. Fubini is valid since $W\in L^1$ and the product of the transforms has integral of its absolute value at most $\|g_X\|_2\|g_{Y'}\|_2$. We obtain
\[
 q(X,Y')\le C_n\int_{\R^n}
       |\widehat g_X(\xi)\widehat g_{Y'}(\xi)|
       \ind_{\{|\xi\cdot(Y'-X)|\le1/4\}}\,d\xi .
\]
For $|\xi|\le H$, $H>1$, the two $L^1$ bounds give $C_{n,d,K}H^n v^2$. Above $H$ majorize the product by half the sum of the squares. For the term with $|\widehat g_X|^2$ integrate first in $Y'$. Its only remaining occurrence is in a slab of half-width $1/(4|\xi|)$ about the hyperplane through $X$ normal to $\xi$. The slab costs at most $\Lambda(1/(4H))$. For the other square integrate first in $X$. A second use of Plancherel gives
\begin{equation*}\tag{14.a}\label{twopointavg}
 \iint q\,d\nu\,d\nu\le C_{n,d,K}
   \left[H^n v^2+v\Lambda(1/(4H))\right].
\end{equation*}
For instance the term containing $|\widehat g_X|^2$ above $H$ is bounded, before the final application of Plancherel, by
\[
 C_n\int\!\int_{|\xi|>H}|\widehat g_X(\xi)|^2
   \nu\{Y':|\xi\cdot(Y'-X)|\le1/4\}\,d\xi\,d\nu(X).
\]
In particular no transform depending on a center has been factored out of the integration in that center. Take $H=v^{-1/(2n)}$ to obtain the claim. The same argument gives a version uniform over restrictions of the integration domain. For any fixed measurable $D$ satisfying
\[
 \sup_{X\in[-2,2]^n}|D\cap(X+[-8r,8r]^n)|\le C_0\zeta r^n ,
\]
the same proof of \eqref{twopointavg} gives $C_{n,C_0}(H^n\zeta^2+\zeta\Lambda(1/(4H)))$ for the average, with $D$ used in $q$. For instance, for $0<\zeta<1$ take $H=\zeta^{-1/(2n)}$. After division by $\zeta$ the bound becomes $C_{n,C_0}(\sqrt\zeta+\Lambda(\zeta^{1/(2n)}/4))$. Only the local volume bound, the common slab modulus and the specified edge law enter this calculation. In particular one may first condition on independent inner maps that determine $D$, provided these bounds hold uniformly and the law of the outer edge is unchanged.

\smallskip\noindent\emph{Conditional concentration and conclusion.}
To make the passage to an average precise, let $\mathcal Q$ denote the marked path and let $d\sigma$ be normalized volume on $TA$ given that path. Conditional Fubini gives
\[
 \Var\left(\delta^{-1}\int_{TA}Y_R\,\middle|\,\mathcal Q\right)
 =\frac{|TA|^2}{\delta^2}\iint
 \operatorname{Cov}(Y_R(x),Y_R(y)\mid\mathcal Q)\,d\sigma(x)d\sigma(y).
\]
For each sibling edge, the two coordinate maps send the product measure in this formula to $\nu\otimes\nu$ for that edge. The auxiliary points are used for the two integrations only. For each independent piece in the conditional argument, the joint nonzero probability is at most $q(X,Y')$ and the product of the marginal nonzero probabilities is $O_{n,d,K}(v^2)$. Apply the total variation estimate from Section~\ref{sharpboundary} at fixed points and then integrate it on the normalized marked copy. With $d(m-1)+(J-1)m=O_{d,K}(v^{-1})$ pieces, the conditional variance of $\delta^{-1}\int_{TA}Y_R$ is at most
\[
 C_{n,d,K}R^2\left[\sqrt v+\Lambda(v^{1/(2n)}/4)+v\right]=o(1).
\]
Here we used \eqref{twopointavg}, $|TA|/\delta\le2$ and the depth is fixed. The good-copy probability is thus at least $1/20$ for sufficiently small $\delta$. The second moment bound gives expected good union volume bounded below by a positive dimensional constant. The incidence-atom argument gives $\Phi(32R/k)\gtrsim_n R$. Thinning between consecutive heights and $\log K\lesssim_n\log(2+\Phi(64))$ prove the theorem. The slab modulus and $c_*$ affect only how small $\delta$ must be.
\end{proof}

\begin{corollary}[Exclusion under full invariance]\label{impossible}
In every finite dimension an invariant density basis with
$\liminf_{t\to\infty}\Phi(t)/(t\log t)=0$ has a linear halo and differentiates $L^1$. In particular the simultaneous conditions
\[
 \Phi(t)/t\longrightarrow\infty,\qquad \Phi(t)=o(t\log t)
\]
are impossible for such a basis. The classification in Corollary~\ref{doublingorders} holds in every finite dimension.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{eugap} and continuous approximation using weak type $(1,1)$. For the classification use balls in the linear case and Corollary~\ref{generalF} in the other case.
\end{proof}

The last exclusion concerns growth below the logarithmic boundary. A different question is whether a negative Euclidean basis can have growth inequivalent to every fixed logarithmic power. Corollary~\ref{generalF} already supplies such examples, including $t\exp((\log t)^\gamma)$ for $0<\gamma<1$.

\subsection{Regular growth at and above the boundary}

Corollaries~\ref{loglift} and \ref{generalF} include the orders
\[
 t(1+\log t)^\beta\quad(\beta\ge1),\qquad
 t(1+\log t)\big(1+\log(1+\log t)\big)^\gamma\quad(\gamma>0).
\]
These are orders up to multiplicative constants. Each of the displayed functions divided by $t$ is slowly varying, that is, its ratio at $ct$ and $t$ tends to one for every fixed $c>0$. Strictly above the boundary we can also prescribe the leading constant.

\begin{theorem}[An asymptotic equivalent above the boundary]\label{asymptotic}
Suppose $L$ is positive, nondecreasing and slowly varying on $[1,\infty)$, with $L(t)/\log t\to\infty$. In every finite dimension there is an invariant density basis of finite unions of open boxes with
\[
                    \lim_{t\to\infty}\frac{\Phi_\B(t)}{tL(t)}=1 .
\]
For this basis there exists a nonnegative compactly supported function of finite native integral with infinite upper derivative throughout the unit cube.
\end{theorem}
\begin{proof}
We construct two families. Choose $t_0>1$ with $L(t_0)\ge1$, setting $L=1$ on $[1,t_0)$ for the construction. This preserves the asymptotic equivalent and changes the cost by at most fixed factors. Write $A(t)=tL(\max(1,t))$. The hypotheses imply doubling by the limit at $c=2$ and monotonicity on bounded intervals. As usual the halo of a family denotes its indicator constant, even before adjoining the other family.

\smallskip\noindent\emph{Obtaining divergence at negligible halo cost.}
Use only the first family of Corollary~\ref{generalF}, with $F(x)=L(b^{x-1})$ and the same lower-tail condition on $F(x)/x$. In stage $N$ put $r_N=\sqrt{1+\log N}$ and replace the value $F(x)$ in the length and rank formulas by $G(x)=F(x)/r_N$. Require $G(x)\ge b^{D+2}$, $N\le b^{x/12}$ and $F(x_{\rm next})>N F(x)$ as before. Since $F(m)/m\to\infty$, every integer tail has an actual minimizer of this ratio. Start each tail sufficiently far out to ensure the required inequalities and the height gaps below, then choose its minimizer. The values $G(x)$ are defined separately in each stage. With $\ell=x+\lceil\log_b G(x)\rceil$ we have $b^{a_i}|E_j|\lesssim b^{-x}$. As in that proof the representative costs at most $N b^{-x/2}$ and the large-crossing contribution at most $C N G(x)b^{-x/2}$. The one-column norm is thus at most
\[
 C\big(n+G(x)+n G(x)/x\big)|U|^{1/n}
\]
with a constant independent of $N$.

For clarity fix a tail $N\ge N_0$ and put $r=r_{N_0}$, $y=1+\log_b t$. Ignore $x>y+C_0$ as before and take the private cutoff $a=\lfloor\log_b(F(y+C_0)/r)\rfloor$. For fixed $r$ and sufficiently large $t$ this cutoff gives $b^a\gg y$ since $F(y)/y\to\infty$. Stages with $B\le C_2F(y+C_0)/r$ are controlled by cube comparison. The others admit order $n=\lceil y\rceil+2$. At most one remaining column exceeds the cutoff, since for each earlier one $N G(x)<F(x_{\rm next})/r$. The tail condition on $F$ gives
$G(x)+nG(x)/x\lesssim F(y)/r$ for the exceptional column, using $F(y+O(1))\lesssim F(y)$. Indeed for $n\ge x$ compare $F(x)/x$ with $F(n)/n$, and for $n<x$ use $n/x<1$. Also $\log F(y)=o(y)$ by summing the successive log increments, which tend to zero by slow variation, and using monotonicity between integers. Thus $(tF(y)/r)^{1/(n-1)}\le b\exp(o(1))$ uniformly for $r\ge1$. Lemma~\ref{private}, the common selection, H\"older and the dimensional lifting in Corollary~\ref{loglift} therefore give a halo at most $C t F(y)/r$ on this tail. The constant is independent of $r$, though the starting $t$ may depend on it. Finitely many omitted stages cost $O_{N_0}(t)$. Letting $N_0\to\infty$ gives halo $o(A(t))$.

For the input retain the heights $(N F(x)|E_j|)^{-1}\asymp b^x/r_N$, with gaps chosen to double them. Each term costs $O(1/N)$ in the $A$-integral since $L(Cb^x)\lesssim F(x)$. The sum in \eqref{harmonicrows} gains $\sum_{j\le N}1/(j r_N)\to\infty$. In the tiling argument use the multiplier $Cq r_N/\log N\le1$, making the cost $O(q(q+1)r_N/\log N)$ summable along sufficiently large stages. Positive suprema are attained almost everywhere since $A(t)\ge L(1)t$ and the costs are summable. This also covers discontinuous $L$. Dimensional lifting gives the required witness.

\smallskip\noindent\emph{A family with small prescribed intervals.}
Let $\mathcal C$ consist of axis-parallel cubes in $\R^d$ and set
\[
 C_d=\sup_{u>1}\Phi_{\mathcal C}(u)/u,\qquad B_j=L(e^j)/C_d .
\]
Here $1\le C_d<\infty$ by the cube maximal inequality. Enumerate the rationals in $(0,1)$ as $q_m$. For each sufficiently large integer $j$ fix
\[
 D_j=(0,1)\cap\bigcup_{m=1}^j
 (q_m-2^{-m-2}e^{-j}/B_j,\ q_m+2^{-m-2}e^{-j}/B_j).
\]
Index blocks by $j$ even when depths repeat. Use one row of $M_j=\lfloor\log_b B_j\rfloor$ private paired masks as in Section~\ref{stage}, with no common masks. Let $P_j^0$ be their intersection. Use the same balance, stopped process and product tests in their own global order, with allowed order $\lceil10 b^{M_j}\rceil$ and first mesh $\rho_{j,1}<e^{-2j}/B_j$.

Keep the tested masks unchanged for the estimates on $P_j^0$. For the actual prototype retain a fraction $\gamma_j=b^{M_j}/B_j\in[2/3,1]$ of the first mask winning cells up to integer rounding. Reserve one winner in each aligned block of four first cells before filling the quota. This is possible since every pair has a winner and the mesh can be taken dyadic and arbitrarily small. Intersect with the remaining masks to get $P_j$. Balance in each first cell and the summable balance errors beyond the starting step give $|P_j|=(1+o(1))/B_j$. Every point of $(0,1)$ is within $4\rho_{j,1}$ of $P_j$. Take the full orbits of
\[
 H_j=(P_j\cup D_j)\times(0,1)^{d-1},\qquad |H_j|=(1+o(1))/B_j .
\]

We record the estimate needed when the private part activates a region. The output is the union of the \emph{whole} copies, including $D_j$. For any fixed $c>0$, the union of copies under maps $T$ satisfying
\[
 b^{M_j} L_T^{-d}\int_{T(P_j^0\times(0,1)^{d-1})}\ind_E>c/t
\]
has measure $O_{c,d}(t(1+\log t)|E|)$. To check this, compute the block weights on the enlarged prototypes $(P_j^0\cup D_j)\times(0,1)^{d-1}$. The input test uses only $P_j^0\times(0,1)^{d-1}$. In addition to the ordinary private process, put initial weight $A_0 b^{M_j}\tau$ on each added copy of $D_j$ in normalized coordinates, with $\tau=(\sum_{h=0}^{M_j} b^h)^{-1}$ as in Section~\ref{rowweights}. No later masks are used in this extra test. Its total integral is $O(s b^{M_j}|D_j|)=O(s)$ for total added mass $s$. Before choosing the meshes further require $\lambda\le\tau/(100\lceil1/\tau\rceil(M_j+2j+3))$. The strips of inverse width $5\lambda$ about the at most $2j+2$ endpoints of $D_j$ for all additions, together with the usual private grid strips, then cost at most $\tau$ in normalized length. This still permits all product tests. Off these strips, a target point in $D_j$ is shared by the added maps counted in $s_1$ since the inverse displacements are at most $2\lambda\rho_{j,1}$. If $s<1/2$ then $3 b^{M_j}s_1\ge1/2$ by the stopping rule, so the initial weight there already exceeds one. This gives the block union estimate and \eqref{rowcharge} for the enlarged outputs. Only the private factors occur in the moment expansion. For $b^{M_j}\lesssim1+\log t$ use cubes directly. For larger values apply Lemma~\ref{private} with $a=0$, order $\lceil 1+\log t\rceil+2$, and the transverse argument of Corollary~\ref{loglift}. H\"older yields the claimed estimate.

\smallskip\noindent\emph{The upper limit.}
For $j>\log t+C$ the proportion from $D_j$ is below $1/(2t)$ for large fixed $C$. Since $b^{M_j}|H_j|\ge1/2$ for large $j$, the preceding estimate with $c=1/4$ makes this contribution $o(tL(t)|E|)$. For the other $j$ put $B_*=\max_{j\le\log t+C}|H_j|^{-1}$ over the chosen stages. Every active copy has an enclosing cube active at $1/(tB_*)$, so the union costs at most $C_d t B_*|E|$. Monotonicity and slow variation give $\limsup C_d B_*/L(t)\le1$, by excluding a fixed finite prefix first. This proves the upper limit, also after adjoining the first family.

\smallskip\noindent\emph{The lower limit.}
Fix $\eps>0$. Choose $u>1$, a finite list of cubes $Q_i$ active on $E$ at $1/u$, with
\[
 |\textstyle\bigcup_i Q_i|>(C_d-\eps)u|E|.
\]
We may use rational cubes and a finite union of rational open boxes for $E$, by finite exhaustion, approximation in measure and the strict inequalities. Indeed the changes in any one intersection measure are bounded by the sum of the two symmetric differences, and the change in the union measure by the sum for the cubes. Cutting along the coordinate hyperplanes of all box and cube faces gives disjoint rational boxes partitioning $E$ up to a null set. Each such box lies either inside or outside each cube. Shrink each box only in the first coordinate, about its midpoint, by the factor $\theta=u(1+\eps)/(tB_j)$ with $j=\lfloor\log t-C'\rfloor$ as chosen below, calling the resulting input $E'$. For large $t$ this is a contraction, so
$|E'|=\theta |E|$ and $|E'\cap Q_i|=\theta |E\cap Q_i|$.

Under the homothety from $Q_i$ to the unit cube every relevant first-coordinate midpoint is one of finitely many $q_m$. Take $j=\lfloor\log t-C'\rfloor$, with $C'$ fixed so large that each normalized shrunken interval fits inside its prescribed interval in $D_j$ with margin at least $\kappa e^{-j}/B_j$ for some $\kappa>0$. Indeed if $m_*$ is the largest midpoint index, take $u(1+\eps)e^{-C'}\le 2^{-m_*-3}$. The length is then at most $\theta\le 2^{-m_*-3}e^{-j}/B_j$, and eventually $j\ge m_*$ and none of the finitely many relevant intervals is clipped. Thus the copy of $H_j$ in $Q_i$, and all its horizontal shifts of normalized size below this margin, contain $E'\cap Q_i$ up to null sets. Their averages exceed $1/t$ since $B_j|H_j|\to1$. They cover $Q_i$ because $4\rho_{j,1}=o(e^{-j}/B_j)$. Hence the halo is at least $(C_d-\eps)tB_j/(1+\eps)$. By slow variation and monotonicity, $C_d B_j/L(t)\to1$. Let $\eps\downarrow0$. The combined family has finite halo at every height and thus is a density basis. Its native class contains the witness constructed above.
\end{proof}

\subsection*{Concluding observations}
The lower bound in Theorem~\ref{eugap} concerns the geometry of the basis, while the construction of Corollary~\ref{generalF} controls the cost of a divergent function. Together they classify the doubling orders above. For slowly varying $L$ as in Theorem~\ref{asymptotic}, the last construction also fixes the leading term. A distinct question is how much of the local differentiation error can be recovered from exact values of a halo when its order is fixed. The finite mixtures in Theorem~\ref{gap} give a way to study this question by keeping track of the common input to several averages.

\appendix
\linespread{0.965}\selectfont
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{A finite deterministic example}\label{deterministic}
Fix $p>1$, $q=p/(p-1)$, integer $J\ge1$, $N=2^J$. Partition $(0,1)$ into bands of lengths $b_j=c_J2^{-qj}$ for $0\le j\le J$, normalized to sum to one. On band $j$ subdivide into intervals in the proportions of all binary strings of length $N$ with product Bernoulli law of mean $2^j/N$, omitting zero-probability strings. Let $R_i$ consist of the intervals where bit $i$ is one. This is a finite family with no added transformations.

Put $1\le S=\sum b_j2^j\lesssim_p 1$. Each region has length $S/N$. For any $k$ of them with union volume $u$, their uniform mixture relative to normalized union measure has density $g=X/a$, where $a=kS/(Nu)\ge1$. Extend $g$ by zero outside the union. Under normalized length on each \emph{whole} band $j$ the multiplicity $X$ is binomial with parameters $k$ and $2^j/N$. We first estimate its tail in ambient length, before normalizing on the union. For an integer $l>q$ and $H\ge2l$, on $\{g>H\}$ the falling factorial $(X)_l$ exceeds $(Ha/2)^l$. Its conditional mean on band $j$ is $(k)_l(2^j/N)^l\le(k2^j/N)^l$. Thus
\[
 |\{g>H\}|\le\sum_j b_j\min\{1,(2u2^j/H)^l\}\lesssim_p (u/H)^q
\]
by splitting at $2^j=H/u$, taking $l=\lfloor q\rfloor+1$. Dividing by $u$ gives a uniform weak $L^q$ bound. Applying this to the active sublist gives the restricted estimate $C_p t^p$. For the full list $u\ge1-e^{-1}$ and every mixture has mass $b_j2^j/S$ on band $j$. Indeed every region places the same fraction there. Since the $\nu$-measure of band $j$ is at most $b_j/u$, Jensen yields
\[
 \int g_\pi^q\,d\nu\ge
 \sum_{j=0}^J (b_j2^j/S)^q (b_j/u)^{1-q}
 = c_J u^{q-1}(J+1)/S^q\gtrsim_p J+1 .
\] The function with heights $2^{1+(q-1)j}/((J+1)c_J)$ multiplied by $S$ on these bands has average two on every region and $p$th power integral $\asymp_p(J+1)^{1-p}$. The separation agrees with Proposition~\ref{quant}. Here the finite calculation by itself gives no control over a full invariant orbit.

\section{Prescribed finite dilation lists}
The following construction uses a single grid per stage. It illustrates how the choice of dilation parameters affects both the halo estimate and the set of divergent inputs.
\begin{theorem}\label{one}
Let $S_m$ be arbitrary nonempty finite sets of positive scales, normalized to $\max S_m=1$. There are grid sizes $1/N_m$, finite unions $G_m$ of open grid cells in $(0,1)$, and $D_m\downarrow0$ such that
\[
 \mathcal V=\{u+D_msG_m:m\ge1,\ s\in S_m,\ u\in\R\}
\]
is a translation-invariant density basis with $\Phi_\mathcal V(t)\asymp t^2$ uniformly for $t>1$. A residual set in $L^2_+([-2,3])$ has infinite upper shrinking averages almost everywhere in $(0,1)$ after zero extension. Each list may be prescribed after all previous stages.
\end{theorem}

\begin{proof}
Fix $m$, write $S=S_m$, $r=2^{-m}$, $I_a=(4^{-a}/2,4^{-a})$ for $0\le a\le m$, and
\[
 B=r\sum_{a=0}^m2^a\ind_{I_a}.
\]
Then $0\le B\le1$, $r/2\le\int B\le r$ and $\int_E B\lesssim r\sqrt{|E|}$ by summing the distribution bound $\min(1,Ct^{-2})$ for $B/r$. Choose $N=N_m$ arbitrarily large and divisible by $2\cdot4^m$, with $2^m/N\le4^{-m}/8$. Keep grid cells independently with probabilities given by $B$. Write $G$ for the union of their interiors and $Z=\ind_G-B$.

\smallskip\noindent\emph{Choice of the grid.}
For $T(y)=u+sy$ put $Z^T=Z\circ T^{-1}$. We can ensure
\begin{align}
 \tfrac12 r2^a|I_a|&\le |G\cap I_a|\le2r2^a|I_a|,\label{size}\\
 |\langle Z^T,Z^{T'}\rangle|&\le\eta r^2ss',\qquad \eta=1/1024,\label{off}
\end{align}
for all translations and $s,s'\in S$ with $s\ne s'$ or $|u-u'|\ge s/N$, and also \eqref{off} with $Z\ind_{I_0}$. The finitely many band counts concentrate by the binomial variance bound. For the second estimate put $u=0$, $u'=v$ by translation. Only $|v|\le1$ matters. For equal scales the two inverse points are in distinct cells almost everywhere under the separation condition. For unequal scales sharing a cell requires $|x/s-(x-v)/s'|\le1/N$, of length at most $2ss'/(N|s-s'|)$. Thus the bias is uniformly small for the fixed list. Each decision changes the integral by at most $2(s+s')/N$, so bounded differences gives a deviation probability at most $2e^{-cN}$ at tolerance $\eta r^2(\min S)^2/2$. The integral is continuous piecewise linear in $v$ with at most $(N+1)^2$ possible breakpoints at differences of grid endpoints. Test these and the endpoints of the permitted ranges. A union bound proves simultaneous existence.

\smallskip\noindent\emph{One level.}
Before multiplying by $D_m$, take a finite list of active copies with indicator averages above $\alpha\in(0,1)$. Put $L=|G|\in[r/4,2r]$. If $\int_E B^T>\alpha Ls/2$, then
$|E\cap T(0,1)|\gtrsim\alpha^2s$ by the distribution estimate. The interval maximal inequality bounds the union of these copies by $C\alpha^{-2}|E|$. The rest have $\int_E Z^T>\alpha rs/8$. Group them by $k\le u<k+1$ and put $e=|E\cap[k,k+2]|$. If $e\ge\alpha^2$ the group output has length at most $2e/\alpha^2$. Otherwise at each scale retain a maximal list with translations separated by at least $s/N$. The omitted copies are covered, up to endpoints, by the triples of the retained cells. Let $X$ be the sum of the retained scales. By Cauchy--Schwarz, $\int Z^2\le6r$ and \eqref{off},
\[
 \alpha^2r^2 X^2/64\le e\int\Big(\sum_T Z^T\Big)^2
 \le e(6rX+\eta r^2 X^2).
\]
Absorb the last term. The group has output at most $3LX\lesssim e/\alpha^2$. Summing over $k$ proves the uniform one-level bound.

\smallskip\noindent\emph{A fixed output.}
Use $K=2^m$ translations by $i/N$, $0\le i<K$, at scale one. Their union $U\subset(0,2)$ has length at least an absolute constant even using only band zero. Indeed the sum $Y$ of these band-zero indicators has integral at least $Kr/4=1/4$, deterministic part bounded by $Kr=1$ and centered part of squared norm at most $6Kr+\eta r^2K^2$. Apply Cauchy--Schwarz. Every translated band lies inside $J_a=(4^{-a}/2,9\cdot4^{-a}/8)$, with relative mass at least $2^{-a}/8$. The disjoint windows give
\[
 g_m=\frac{16}{m+1}\sum_{a=0}^m 2^a\ind_{J_a},\qquad
 \int g_m^2\lesssim1/(m+1),\qquad
 \min_i\av_{i/N+G}g_m\ge2 .
\]
Testing $J_a$ also gives a halo ratio $\gtrsim4^a$ whenever $t>8\cdot2^a$.

\smallskip\noindent\emph{All levels.}
Take $D_1=1$ and $0<D_{m+1}<D_m\min S_m/(4N_m)$. In any finite active list process levels in increasing order and retain all copies disjoint from earlier retained levels. The retained level unions $V_m$ are disjoint. Applying the one-level estimate to $E\cap V_m$ gives $|V_m|\lesssim\alpha^{-2}|E\cap V_m|$. Every discarded region meets an earlier retained cell of length greater than its diameter, so lies in the triple of the component of that earlier union containing the intersection point. This proves the upper bound by finite exhaustion. For $t>8$ take the largest $a\ge0$ with $8\cdot2^a<t$, and a stage $m\ge\max(1,a)$. The rescaled window test gives a ratio $\gtrsim4^a\gtrsim t^2$. For $1<t\le8$ use $\Phi_\mathcal V(t)\ge t$. Approximation of indicators by finite interval unions, with the halo applied to the symmetric difference, proves density.

For fixed $j$, take $D_m<1/j$ and repeat $D_m U$ periodically with period $2D_m$. Each point is covered with probability $|U|/2$ under a uniform offset. Some $O(j+1)$ offsets miss measure less than $2^{-j}$ of $(0,1)$. Keep the full periods meeting $(0,1)$ and take the maximum of the corresponding scaled copies of $jg_m$. This input is supported in $[-2,3]$, has squared norm $O((j+1)j^2/(m+1))$ and yields averages above $j$ with diameters below $1/j$ on more than $1-2^{-j}$ of the interval. Adding it to any nonnegative input proves density of this last condition as $m\to\infty$. The condition is open by a finite subunion and strict inequalities. Intersecting over $j$ and using summability of missed measures finishes the proof.
\end{proof}

\section{A sharp restriction on dilation intervals}
For $h>0$ let $p_h(D)$ denote the maximum number of $h$-separated points in a bounded $D\subset\R$. For the sets used here a maximal separated set gives
\begin{equation}\label{pack}
 h p_h(D)\le |D+[0,h]|\le3h p_h(D).
\end{equation}
The next cut-and-shift argument is related to the Besicovitch--Perron construction in the form studied by Schoenberg~\cite{schoenberg}. For an illustration see Peres~\cite[PDF pp.~4--11]{peres}.

\begin{lemma}\label{comp}
Let $G\subset(0,1)$ be open, $A=G\cap I$ for a closed subinterval $I\subset[0,1]$, and $|A|\ge\eta|G|>0$. Let $B\subset G$ lie on one side of $I$ at distance at least $\delta>0$. Write $L=2^k$, $k\ge2$, $Lh\le1$. Suppose all translates of $sG$ are allowed for at least one scale in each of $M$ distinct bins $[1+jh,1+(j+1)h)$, $0\le j<L$. Then
\begin{equation}\label{projection}
 \Phi(2/\eta)\gtrsim \delta k\,\frac{M}{L}\,
                          \frac{p_{Lh}(B)}{p_h(A)} .
\end{equation}
\end{lemma}
\begin{proof}
Let $q=\lfloor k/2\rfloor$. Take the midpoints $t_1,\ldots,t_q$ of the equal $q$ subdivisions of $I$ in order toward $B$ and repeat $t_q$ up to index $k$. For the binary digits $j=\sum_{i=1}^k e_i2^{k-i}$ put
\[
 F_j(x)=\sum_i e_i2^{k-i}(x-t_i),\qquad
 T_{j,v}(x)=x+hF_j(x)+h\theta_jx+v,\qquad 0<v<h,
\]
where $j$ ranges over the $M$ occupied bins and $1+(j+\theta_j)h$ is the chosen scale in bin $j$.

For $x\in I$ choose a nearest $t_i$, $i\le q$. Fixing the digits before $i$ leaves a range of length at most $4\cdot2^{k-i}/q$ for $F_j(x)$, since $|x-t_l|\le(1+l-i)/q$ for $l\ge i$. The perturbations and motion of $x$ by at most $h$ add at most $6h$ to each image range. Hence the union of images of $(x-h,x+h)$ has length at most
$2^{i-1}h(4\cdot2^{k-i}/q+6)\lesssim hL/k$.
Covering $A$ at this scale gives an open set $E=\bigcup_{j,v}T_{j,v}(A)$ of measure at most $ChLp_h(A)/k$.

For $x\in B$, the $x-t_i$ have the same sign and nonincreasing magnitudes $a_i\ge\delta$. A binary carry at digit $i$ changes the signed sum in that direction by
$2^{k-i}a_i-\sum_{l>i}2^{k-l}a_l\ge\delta$.
The ideal points $x+hF_j(x)$ are thus at least $\delta h$ apart. The actual images sweep intervals of length $h$ within $2h$ to the right of these points. A point lies in at most $1+2/\delta\le3/\delta$ such intervals, so their union has length at least $\delta Mh/3$. For $Lh$-separated choices of $x\in B$ these groups overlap only a bounded number of times, since their displacements are at most $(L+2)h$. All copies average $\ind_E$ to at least $\eta$, proving \eqref{projection}.
\end{proof}

\begin{theorem}\label{width}
In Theorem~\ref{one} enlarge each scale $s$ at level $m$ to $[s,s(1+\eps_m)]$, $\eps_m\ge0$. If $\sup_m N_m\eps_m<\infty$, the quadratic halo and the divergence conclusion persist. If the supremum is infinite then $\Phi(32)=\infty$ and the family fails density. In particular the full invariant closure fails density.
\end{theorem}
\begin{proof}
For $G_m$ put $h=1/N_m$, $K=2^m$, $r=2^{-m}$, $A=G_m\cap[1/8,1/4]$ and $B=G_m\cap(1/2,1)$. By \eqref{size}, $|A|\ge r/8\ge |G_m|/16$ and $p_h(A)\le2r/h$ by counting grid cells. By the band-zero union bound from below and \eqref{pack}, $p_{Kh}(B)\gtrsim1/(Kh)$. Hence for $L=2^k$, $2\le k\le m$, we have $p_{Lh}(B)\ge p_{Kh}(B)\gtrsim 1/(Kh)=r/h$. Thus the packing ratio in Lemma~\ref{comp} is bounded below and one may take $\delta=1/4$. Occupying $M$ bins gives $\Phi(32)\gtrsim kM/L$, unchanged by common rescaling. In the unbounded case use $s=1$ and all $L$ bins with
$k=\min(m,\lfloor\log_2(N_m\eps_m)\rfloor)$ along a subsequence with $k\to\infty$. Even the $2^m$ rational factors $1+j/N_m$, $0\le j<2^m$, suffice in the full closure.

For clarity, density also fails at shrinking scales in the unbounded case. Before rescaling, the proof of Lemma~\ref{comp} gives input $E$ and covered output $V$, all witnessing copies in $[-2,4]$, with $|E|/|V|\lesssim1/k$ and averages at least $1/16$. At stage $j$ repeat the rescaled picture with period $6D_m$ and take $O((j+1)/|V|)$ offsets to miss measure below $2^{-j}$ in $(0,1)$ as in Theorem~\ref{one}. The union of the inputs in the periods meeting $(0,1)$ has length $O((j+1)/k)$. Choose $m$ increasing so these lengths sum to less than $1/2$. Almost every point of $(0,1)$ has upper shrinking average at least $1/16$ for the indicator of the total union, contradicting density.

In the bounded case take $b=1+\lceil\sup_m N_m\eps_m\rceil$. In normalized coordinates each enlarged copy is covered up to endpoints by $2b+1$ copies at the original scale shifted by $is/N_m$, $|i|\le b$. An average above $\alpha$ forces one shifted average above $\alpha/(2b+1)$. The original requested output lies within $2b$ cell lengths of that active copy. In a finite list at this level enlarge each component of the shifted active union by a factor $1+4b$, which suffices since each active cell lies in a component at least as long. Apply the one-level estimate of Theorem~\ref{one}. All late $\eps_m$ are at most one, so the disjoint level argument still applies as earlier cells only grow. Each exceptional level has a finite linear bound by interval comparison. The original output and divergence tests remain available.
\end{proof}

\begin{corollary}[Necessary growth at every scale]
Let $H=\Phi(8)<\infty$ for an invariant family on the line. Normalize every member $G$ to infimum zero and supremum one. For some $C<\infty$ and $\gamma>0$ depending only on $H$,
\[
 p_R(G)\le C(h/R)^\gamma p_h(G),\qquad
 \frac{|G+[0,R]|}{|G+[0,h]|}\le C(R/h)^{1-\gamma}
 \qquad(0<h\le R\le1).
\]
\end{corollary}
\begin{proof}
Any interval carrying a quarter of $|G|$ has length at least $1/(4H)$. Dilate about its midpoint by factors in $(1/2,1)$ and test on the interval. A point of $G$ at distance approaching at least $1/2$ sweeps length approaching at least $1/4$. The lower and upper quartiles $a,b$ of $G$ therefore satisfy $b-a\ge1/(4H)$. Split the output at their midpoint. For the right half use $I=[0,a]$ and for the left use $I=[b,1]$. In both cases $\delta\ge1/(8H)$ and $\eta=1/4$. Apply Lemma~\ref{comp} with all $L$ bins occupied and add to get $p_{Lh}(G)\le C_0H^2p_h(G)/k$. Fix $k$ making the coefficient at most $1/2$. Iteration and monotonicity give the first assertion with $\gamma=1/k$. Use \eqref{pack} for the second.
\end{proof}

\section{The finite field comparison}
On $\mathbb F_p$ we use all images of a fixed nonempty set $G$ under $x\mapsto ax+b$ with $a\ne0$. At each point take the supremum of the averages of the absolute value over images containing it. The halo uses the same strict superlevels as on the line, with normalized counting measure and all nonempty input sets. The finite comparison concerns these averages and involves no limit of diameters.
\begin{proposition}
For each $m\ge1$ and all sufficiently large primes $p$, some $G\subset\mathbb F_p$ has halo at most $Ct^2$ for all affine permutations, with normalized counting measure. A finite list with union of measure at least $c$ has all its averages at least one on a nonnegative function of squared norm at most $C/(m+1)$. The constants are absolute.
\end{proposition}
\begin{proof}
Use the bands and probabilities of Theorem~\ref{one} at points $i/p$, $0\le i<p$. For fixed $m$, all band proportions approach their lengths. Write $\mu_p$ for normalized counting measure and use $B_p$ for the sampled function $B$. Taking $p$ large enough in terms of $m$, each band proportion is between half and twice its Euclidean length. In particular $\mu_p\{B_p/r>z\}\lesssim\min(1,z^{-2})$ for $z>0$, with an absolute constant. Distinct affine permutations have inverse images agreeing at at most one site. The bias of a centered inner product is thus at most $1/p$, and changing one bit changes it by at most $4/p$. Bounded differences and a union bound over at most $p^4$ pairs give simultaneous off-diagonal bounds $\eta r^2$ for any fixed small $\eta$, including band zero. Band counts are within a factor two of their means with probability tending to one. Fix a realization satisfying all these tests. Then $\mu_p(G)\asymp r$, $\mu_p(G\cap I_a)\asymp r2^{-a}$ in the sampled bands and $\|\ind_G-B_p\|_2^2\lesssim r$.

For an indicator of mass $e$, the deterministic pairing is at most $Cr\sqrt e$ by the same band distribution estimate. If $e\ge c_0\alpha^2$ the desired bound is immediate. Otherwise choose $c_0$ small so each active centered pairing exceeds $c_1\alpha r$. For $k$ distinct active permutations the squared sum estimate gives $c_1^2\alpha^2r^2k^2\le e(Crk+\eta r^2 k^2)$. Absorb the last term to obtain output at most $Crk\lesssim e/\alpha^2$. Finally translate by residues $0,\ldots,2^m-1$ with $2^m/p<4^{-m}/8$. The band-zero second moment as in Theorem~\ref{one} gives a fixed output fraction. Use the windows $J_a$ for $a\ge1$ and the whole field for band zero to accommodate wraparound. Writing $W_0=\mathbb F_p$ and $W_a$ for the sampled $J_a$ when $a\ge1$, the windows with $a\ge1$ are disjoint and $\mu_p(W_a)\lesssim4^{-a}$. Every chosen translate has relative mass $\gtrsim 2^{-a}$ in each $W_a$ by the band counts and the bound on the shifts. Hence
\[
 f=\frac{C_2}{m+1}\sum_{a=0}^m 2^a\ind_{W_a},
 \qquad
 \|f\|_2^2\le\frac{2C_2^2}{(m+1)^2}
 \left(1+\sum_{a=1}^m4^a\mu_p(W_a)\right)
 \lesssim\frac{C_2^2}{m+1}
\]
has the required averages for a sufficiently large absolute $C_2$.
\end{proof}

\section*{Acknowledgments}
The author conceived the research programme. AI tools assisted with mathematical deductions and manuscript preparation.

\end{document}